\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Exact 4/3 Upper-Tail Law and Fractal Peak Directions Proven in Planar Last-Passage Percolation},
  pdfauthor={Dave Goel}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newtheorem{mainthm}{Theorem}

\title[Exact 4/3 Upper-Tail Law and Fractal Peak Directions in Planar LPP]{Exact 4/3 Upper-Tail Law and Fractal Peak Directions Proven in Planar Last-Passage Percolation}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25450421}{First version: December 20, 2026}.\footnotemark[1]\quad This version: January 3, 2027. \textperiodcentered{} \href{https://mathpreprints.org/KCPEP.KLMVJ}{mathpreprints.org/KCPEP.KLMVJ}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Consider directed last-passage percolation on $\mathbb{Z}^2$ with independent, identically distributed continuous nonnegative vertex weights having a finite exponential moment. Recent manuscripts establish the directed landscape limit in a fixed interior direction and local H\"older curvature under an additional upper-tail condition. We prove strictly positive locally H\"older continuous curvature without that condition and give an independent directed landscape limit uniform on compact intervals of interior directions, including convergence of all one-point moments, geodesics, and KPZ fixed point evolutions. From these uniform estimates we establish the sharp $4/3$ right-tail moderate-deviation rate: in GUE Tracy--Widom units, $\log \mathbb{P}(X_n(\theta) > t) \sim -(4/3)t^{3/2}$ uniformly for $t \to \infty$ with $t = o(n^{2/3})$ and uniformly over compact interior direction intervals. In a common environment, on every nontrivial compact interval of interior directions the angular maximum scales as $4^{-2/3}(\log n)^{2/3}$, the set of directions where $\limsup_{n\to\infty} X_n(\theta)/(\log n)^{2/3} \ge x$ has almost sure Hausdorff dimension $1 - 4x^{3/2}$ for $0 < x \le 4^{-2/3}$ (containing a dense $G_\delta$ subset of dimension zero at $x = 4^{-2/3}$, and empty above it), whereas in each fixed direction $\limsup_{n\to\infty} X_n(\theta)/(\log\log n)^{2/3} = (3/4)^{2/3}$ almost surely.\footnotemark[2]\textsuperscript{,}\footnotemark[3]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (all times UTC; \href{https://mathpreprints.org/KCPEP.KLMVJ}{mathpreprints.org/KCPEP.KLMVJ} and \href{https://github.com/david44hello/paper_planar-lpp-sharp-upper-deviations/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-20, 12:18 UTC} --- v1 (GitHub): Full PDF and \LaTeX{} source posted publicly (\url{https://github.com/david44hello/paper_planar-lpp-sharp-upper-deviations/tree/v1}).
\item \textbf{2026-12-20, 12:21 UTC} --- v1 (Zenodo / DataCite DOI): Registered \href{https://doi.org/10.5281/zenodo.25450421}{doi:10.5281/zenodo.25450421} (latest version at \href{https://doi.org/10.5281/zenodo.25450420}{doi:10.5281/zenodo.25450420}).
\item \textbf{2027-01-03, 21:15 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25933975}{doi:10.5281/zenodo.25933975} (latest \href{https://doi.org/10.5281/zenodo.25450420}{25450420}) \textperiodcentered{} \href{https://github.com/david44hello/paper_planar-lpp-sharp-upper-deviations/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright\urlstyle{same}Lean source link (when available): \url{https://github.com/david44hello/paper_planar-lpp-sharp-upper-deviations/tree/main/lean}}
\footnotetext[3]{Polished version of paper forthcoming.}
\setcounter{footnote}{3}

\section*{Introduction and main results}
Give each vertex of $\mathbb Z^2$ an independent copy of a
nonnegative random variable $W_0$ with continuous distribution
function and $\mathbb E e^{cW_0}<\infty$ for some $c>0$.
A path moves right or up by one unit at a time. We study the
largest total reward $G(u,v)$ on a path from $u$ to $v$, counting
the vertices it enters. Write $(l,j)$ for the time and height of
the vertex $(l-j,j)$, and $[\,\cdot\,]$ for nearest integer with
ties rounded down. Put
\[
 g(\theta)=-\lim_{n\to\infty}n^{-1}\mathbb E G(0,(n,[n\theta])).
\]
The sign makes $g$ convex. Our results concern the following
three aspects of the same field.
\begin{itemize}[leftmargin=*]
\item The coefficient in the right moderate-deviation rate is
$4/3$ in every interior direction, all the way to deviations
of size $o(n)$ in original units (Theorem~\ref{md:tail}).
\item The largest fluctuations on a whole interval of directions
grow on a logarithmic scale. Each individual deterministic
direction has the smaller iterated logarithm scale
(Theorem~\ref{pe:result}).
\item The next theorem gives the regularity and convergence
estimates from which we derive both assertions.
\end{itemize}

\begin{mainthm}\label{intro:main}
The function $g$ has a strictly positive locally H\"older continuous
second derivative on $(0,1)$. There exist positive locally H\"older
functions $a_\theta,b_\theta$ there, with
$b_\theta=g''(\theta)a_\theta^2/2$, such that the following holds
for every deterministic sequence of directions $\theta=\theta_n$
in any fixed compact subinterval of $(0,1)$.

Give $(l,j)$ coordinates
$(x,s)=((j-\theta l)/(a_\theta n^{2/3}),l/n)$, put
$\ell_\theta(l,j)=lg(\theta)+g'(\theta)(j-\theta l)$, and for
vertices $u,v$ with coordinates $(x,s),(y,t)$ set
\[
 K_n(x,s;y,t)=\frac{G(u,v)+\ell_\theta(v-u)}{b_\theta n^{1/3}} .
\]
With the interpolation of Section~\ref{dl:section}, $K_n$ converges
in law locally uniformly on $s<t$ to the directed landscape.
In particular
\[
 X_n(\theta)=
 \frac{G(0,(n,[n\theta]))+n g(\theta)}{b_\theta n^{1/3}}
 \ \Longrightarrow\ \chi_{\rm GUE}
\]
with convergence of all moments. For finitely many deterministic
endpoint pairs converging in these coordinates to pairs with increasing
times, the rescaled geodesics converge jointly with the field in
the uniform topology. The same holds for paths losing $o(n^{1/3})$.
The evolutions of upper semicontinuous initial data with a common
subquadratic upper bound converge at positive times to the KPZ fixed
point under the hypograph convergence specified in
Section~\ref{dl:section}.
\end{mainthm}

\paragraph{Related results.}

Two recent manuscripts overlap substantially with this problem.
Theorem 1.1 of \cite{GL} includes local H\"older regularity of
curvature, allows atoms away from saturation and requires a
shifted submultiplicative upper tail. For instance the survival
function $e^{-x}/(1+x)$ on $x\ge0$ has an exponential moment,
but the ratio of survival at $2x+a$ to its square at $x$ grows
linearly for every fixed shift, also after translating the law.
Theorems 1.1, 1.5 and 5.8 and Corollary 40.2 of \cite{KZ} include
the field, profile, moment and path conclusions at a prescribed
velocity for every law considered here. In particular their
moment assumption (M) for field convergence is weaker than ours.
Their expansion (1.13) concerns curvature at the chosen velocity.
We prove estimates uniform in velocity, including a local H\"older
modulus for the second derivative. Neither directed manuscript is an
input. Ganguly and Hegde \cite{GH} study tail exponents for general
last-passage models under curvature and fluctuation assumptions.
For exponential rewards the upper iterated logarithm constant in
\eqref{pe:lil} appears in \cite[Theorem 1.7]{BBBK}.

\paragraph{Proof structure.}
The argument uses the method developed for undirected passage
times in \cite{P} and the continuum criterion of \cite{L}.
The proof for directed vertex rewards has to address the absence
of paths along a time face. Translating two competing families
towards each other can lose an arrival reward. The path that loses
it may take many steps parallel to an axis before the competing
path can reach it. The number of possible losses is itself random.

Sections~\ref{ct:inputs}--\ref{up:section} first bound the integrated
loss by every positive power of the duration. This gives a preliminary
modulus of the derivative. Sections~\ref{low:separation}--\ref{dual:section}
then work locally in the supporting price $g'(\theta)$.
The contraction in Theorem~\ref{dual:open} uses the deterministic
calculation of Section~\ref{low:width} with only two local estimates
on chords, supplied before the contraction. The result provides
two open intervals of regular prices on opposite sides of the
terminal range. A path that turns from an axis to that range must
traverse one of the intervals.

Sections~\ref{rr:sec}--\ref{turn:section} control this turn by
shortening some parts of a path and lengthening others. Each
modified arrival can reach an old vertex by moving forward.
This permits comparisons with arbitrary competing starts.
Theorem~\ref{turn:conclusion} yields bounded integrated loss and
therefore the sharp estimate in Proposition~\ref{up:sharp}.
We can now apply Section~\ref{low:width} globally.

Sections~\ref{low:intrinsic}--\ref{h:sec} relate fluctuations
to second differences of the shape and reduce curvature to a
response estimate \eqref{R}. Sections~\ref{i:sec}--\ref{x:sec}
prove that estimate by exchanging two independent samples near
an encounter of paths. Section~\ref{dl:section} completes
Theorem~\ref{intro:main}. Sections~\ref{md:sec} and \ref{pe:sec}
give the tail and directional results.

\section{Finite directed passages}\label{ct:inputs}

Write $(t,j)=(x+y,y)$, so time increases by one and the height increment
is either zero or one. The cost at a site $u$ is $-W_u$, with $W_u$
nonnegative. A path pays for each arrival, excluding the starting site.
Use $T(u,v)$ for the minimum cost, with value $+\infty$ off the forward
cone and zero for the empty path. Thus passage matrices in disjoint
successive strips are independent and compose exactly by minimization.
In the order of the heights these matrices are Monge. Indeed two paths
whose endpoint orders are opposite have to meet, and exchanging their
suffixes preserves their combined cost.

For a displacement $z=(r,j)$ with $0\le j\le r$, let
$A(z)=\mathbb E T(0,z)$ and $\mu(z)=\lim_{k\to\infty} A(kz)/k$.
The limit exists by subadditivity. In fact the exponential moment and
a union bound over the $2^r$ words give
\begin{equation}\label{ct:total}
 \mathbb P\left(\max_{\pi:\,0\to\{t=r\}}\sum_{u\in\pi\setminus\{0\}} W_u
                 > C r+v\right)\le C e^{-c(r+v)},\qquad v\ge0.
\end{equation}
The homogeneous extension on rational directions is convex by concatenation.
Write $\mu(r,j)=r g(j/r)$ for $r>0$. The bounded convex function $g$
extends continuously in the open interval. It is continuous also at
the endpoints. For example at slope $a$ close to zero the number of
words is at most $\exp(r[-a\log a-(1-a)\log(1-a)])$ when $ra$ is integral.
The exponential moment and a Chernoff bound on each word give
$0\le -\mathbb E W_0-g(a)\le C\sqrt{a\log(2/a)}$,
and reflection gives the other endpoint. Monotonicity of secant slopes
therefore gives
\begin{equation}\label{ct:shape}
 |\mu(z)-\mu(z')|\le C\sqrt{r d}\log(2r/d)
\end{equation}
when the two lengths are at most $r$ and $0<d=|z-z'|_\infty\le r$.
Indeed split off the length difference using boundedness, and apply the
endpoint modulus to the slope difference, at most twice $d$ divided by
the larger length. Zero length is immediate.

\begin{proposition}\label{ct:tail}
Uniformly in the direction, for $r\ge1$,
\begin{equation}\label{ct:mean}
 0\le A(z)-\mu(z)\le C\sqrt r\,\log^2(2r).
\end{equation}
For $1\le u\le r$,
\begin{equation}\label{ct:ordinary}
 \mathbb P\big(|T(0,z)-\mu(z)|>
 C[\sqrt{r u}\log(2r/u)+\sqrt r\,\log^2(2r)]\big)\le C e^{-u}.
\end{equation}
The second term can be omitted if $u\ge\log^4(2r)$.
For $u>r$ one may take the threshold $Cu$.
\end{proposition}

\begin{proof}
Truncate the rewards at $B\ge1$ and write $Y_B$ for the maximum sum of
$W_v{\bf1}_{W_v>B}$ on paths of length $r$ from zero. Choose $\lambda>0$
so that $\mathbb E e^{2\lambda W_0}<\infty$. Expand the exponential of
each path sum as the product of $1+(e^{\lambda W_v}-1){\bf1}_{W_v>B}$.
Bound the maximum by summing the resulting nonnegative terms once for
each possible ordered sublist of sites. In physical coordinates the two
lists are nondecreasing in $[0,r]$ and the sites are distinct. Hence
\[
 \mathbb E e^{\lambda Y_B}\le
 \sum_{k=0}^r \binom{r+k}{k}^2(Ce^{-\lambda B})^k
 \le \exp(C r e^{-\lambda B/2}),
\]
using $\binom{r+k}{k}\le(2r)^k/k!$ and squaring the exponential series.
With $B=C_0\log(2r/u)$, $C_0$ sufficiently large, both $\mathbb E Y_B$
and, except with probability $e^{-u}$, $Y_B$ itself are at most $Cu$.
The truncated passage time changes by at most $B$ on resampling one
time row. Bounded differences on the $r$ independent rows proves
\eqref{ct:ordinary} about $A(z)$ without its second term.
For $u>r$ use \eqref{ct:total}.

To pass from the mean to the shape we use the chord argument of
\cite[Proposition~2.1]{P}. On any path to $2z$ the height gained in
$r$ consecutive steps changes by at most one as the first row advances.
The first and last such gains add to $2j$. Thus some chord is exactly $z$.
For fixed cuts at its two ends the sum of the three mean costs is
at least $2A(z)$, by subadditivity on the two outside pieces.
There are $O((r+1)^2)$ possibilities for the cuts. The expected maximum
of their individual absolute errors about the means is
$O(\sqrt r\log^2(2r))$, by the preceding tails, taking
$u=C\log(2r)+s$ and integrating in $s\ge0$.
Apply this to an optimum to get $A(2z)\ge2A(z)-C\sqrt r\log^2(2r)$.
Iteration gives \eqref{ct:mean} and then \eqref{ct:ordinary}.
\end{proof}

In particular, for deviations $\delta r$ with $r^{-1/5}\le\delta\le1$
the exceptional probability is at most
$C\exp(-c\delta^2 r/\log^2(2/\delta))$. This also holds simultaneously
for all admissible pairs in any specified box of side $O(r)$ with
lengths at most $O(r)$, by reducing $c$.

Choose $b_0<b_1$ with $\mathbb P(W_0\ge b_1)>0$ and
$\mathbb P(W_0>b_0)$ sufficiently small. This is possible by continuity
of the law. Except with probability $Ce^{-cr}$ every path of length
$r$ from zero visits at least $r/2$ paying sites with $W_u\le b_0$,
by the binomial bound and a union over words. Consequently
$\max_{[0,1]}(-g)<\operatorname{ess\,sup}W_0$, by \eqref{ct:total}
if the right hand side is infinite, and by the uniform deficit on these
sites otherwise. Increasing all rewards at most $b_0$ by one changes the
optimum reward by at least $r/2$ on this same event. The mean and tail
proofs apply to the changed law too, since they did not use continuity.
\section{Straight runs and comparison across time scales}\label{jumps:section}

Write $m_0=\mathbb E W_0$ and $\sigma^2=\operatorname{Var}W_0>0$ for the
mean and variance of the site reward. We use the cost convention $-W$.
In time--height coordinates a run has all its height increments equal
to zero, or all equal to one. Reflection $j\mapsto t-j$ interchanges the
two cases, so it suffices to discuss runs of zeros.

\begin{lemma}\label{jumps:shape}
As $a\downarrow0$,
\[
 g(a)=-m_0-2\sigma\sqrt a+O(a\log(2/a)).
\]
The same formula holds at $1-a$.
\end{lemma}
\begin{proof}
Work in the original up-right coordinates. For fixed $0<a<1/2$ divide
each horizontal row into independent blocks of $b=\lceil1/a\rceil$ sites.
Couple the rewards on each block to another iid sequence with law
$m_0+\sigma(E-1)$ for a mean-one exponential variable $E$.
Indeed, apply the strong approximation of \cite[Theorem~1]{KMT}
to both standardized laws, which have moment generating functions in a
neighborhood of zero, and join the couplings over their common Gaussian
sequence. The maximum $Z$ of the absolute discrepancies of sums over
all subintervals of one block satisfies
\[
 \mathbb P(Z>C\log(2b)+x)\le C e^{-c x},\qquad x\ge0.
\]
Here one takes differences of two partial sums. Use independent copies
of this coupling on different blocks.

A path to $(N-\lfloor aN\rfloor,\lfloor aN\rfloor)$ uses an interval
in each visited block and visits an up-right path of at most
$M=3+\lfloor N/b\rfloor+\lfloor aN\rfloor$ blocks. For each possible
block path, the sum of its $Z$'s has exponential moment of order $c/2$
at most $\exp(CM\log(2b))$. There are at most $2^{M+1}$ such paths.
Hence the expected maximum of these sums is at most $CM\log(2b)$.
This bounds the expected absolute difference of the optimal rewards,
also with the initial site omitted. Divide by $N$ and take the limit.
The exponential shape formula of \cite[p.~43, Remark~1; p.~51, eqs.~(14)--(15)]{Rost}, with the affine change
of weights on paths of fixed length, gives a reward per step of
$m_0+2\sigma\sqrt{a(1-a)}$ in the comparison model. This proves the claim.
\end{proof}

In the next lemma $n$ is an external size parameter. We allow any
polynomially bounded box of sites and paths ending by time $n^B$ for a
fixed $B$. Terminal heights are free, with a price function of Lipschitz
constant bounded by a fixed $P$. All conclusions are simultaneous over
the prices, path choices and starting sites. In particular, they apply
to every suffix of an optimizer, including one with an initial offer.

\begin{lemma}\label{jumps:run}
Put $U=\log n$, $L=\log U$. Outside probability $O_D(n^{-D})$ for every
fixed $D$, the following hold for all paths minimizing cost plus terminal
price up to additive error $3$.
\begin{enumerate}
\item No run has length at least $\lceil U L^{32}\rceil$.
\item Suppose a suffix starts with $k\ge U L^{1/100}$ zeros.
For each $k\le s\le k^2$ within the suffix,
its first $s$ steps have average height increment at most
\[
 v_k=(U/k)(\log L)^{10}.
\]
For a run of ones use the proportion of zeros.
\item The reward sums on any two parallel adjacent runs of the same
length $k$, with the same time interval, differ by at most
$C_D(\sqrt{kU}+U)$.
\end{enumerate}
\end{lemma}
\begin{proof}
The last assertion follows by the exponential moment, Bernstein's
inequality applied to each sum separately, and a polynomial union.
For the first two use Proposition~\ref{ct:tail} over all admissible pairs
in a polynomially enlarged box. Taking the tail parameter a sufficiently
large multiple of $U$ gives simultaneous errors
\[
 E(s)=C_D\sqrt{sU}\log^2(2s/U)
\]
for lengths $s\ge C_D' U$. A smaller length is immaterial in the
comparisons below. For $s\ge U^2$ use $\log s\le 2\log(s/U)$,
while below this cutoff $\log^2(2s)=o(\sqrt U)$. In particular we use no concentration at random
endpoints without a simultaneous test.

For a suffix let $a_r$ be the mean increment over its first $r$ steps.
If $2r\le s$ are test lengths, splitting at $r$ and using the error
bound on the three segments gives
\begin{equation}\label{jumps:excess}
 r g(a_r)+(s-r) g\left(\frac{sa_s-ra_r}{s-r}\right)-s g(a_s)
      \le 3E(s)+3.
\end{equation}
This uses only the fact that a subpath cannot improve by more than
three with endpoints fixed. For $0<z<1/4$ put $u_r=\min(a_r,z)$.
If $a_s>a_r$ and $a_r<z$, the left side divided by $r$ is at least
\[
 g(a_r)+g(u_s)-2g((a_r+u_s)/2).
\]
Indeed subtract a supporting line at $a_s$ and use the nonnegative
remainder at $a_r$, together with monotonicity of the secant slopes
to the left of $a_s$. Explicitly,
$g(u_s)-g((a_r+u_s)/2)$ is bounded above by the supporting slope
times $(u_s-a_r)/2$, and the line at $a_s$ lies below $g$ at $u_s$.
If $a_s=1$, feasibility already forces $a_r=1$.
By Lemma~\ref{jumps:shape} and the lower bound
$\sigma/(2z^{3/2})$ on the second derivative of $-2\sigma\sqrt a$
on $(0,z]$, we conclude, also when $u_s\le u_r$, that
\begin{equation}\label{jumps:step}
 \frac{(u_s-u_r)_+}{z}
 \le C_D\left[z^{1/4}\sqrt{\log(2/z)}
        +z^{-1/4}\left(\frac{\sqrt{sU}}{r}\log^2(2s/U)\right)^{1/2}\right].
\end{equation}
The midpoint estimate extends to $a_r=0$ by continuity.

Write $x=r/U$. A step to $s=\lfloor r x^{3/10}\rfloor$,
or any shorter step of ratio at least two, has second term at most
$C z^{-1/4}x^{-7/40}\log(2x)$. For doubling the exponent
$-7/40$ improves to $-1/4$. Rounding does not change these bounds.
For an arbitrary final length $s_*$ use the following
convention.
Whenever the proposed length exceeds
$s_*/2$ and $r\le s_*/2$, jump directly to $s_*$, at most doubling
the proposed length. If $s_*<2r$ at the initial step of a zero run,
apply the construction starting instead at $\lfloor r/2\rfloor$.
Thus all ratios used are at least two and the displayed estimates
hold with fixed factors. For the doubling stage in a mixed sequence
we use the same final-step convention.

For the first assertion take a run of length $\lceil U L^{32}\rceil$,
begin the suffix there and start the comparisons halfway through that
run, with $z=L^{-8}$. Use the power steps up to the terminal length.
There are $O_B(L)$ steps since $\log x$ grows by a factor at least
$5/4$ except for the final step. The sum of the first terms in
\eqref{jumps:step} is $O(L^{-1}\sqrt{\log L})$ and the sum of the
second terms is $O(L^{1+2-32(7/40)}\log L)=o(1)$.
Thus the terminal slope is smaller than $z$. This is impossible:
by Lemma~\ref{jumps:shape} there is a fixed small $a_0>0$ with
$g(a_0)+P a_0<g(0)$. The endpoint nearest to the slope $a_0$ gives
a strict improvement of order the terminal length, since its rounding
is negligible and $E(s)/s=o(1)$ uniformly for $s\ge U L^{32}$.

For the second assertion we may now assume $k\le 2U L^{32}$.
Take $z=v_k$, so $z=o(1)$ uniformly. Start at $\lfloor k/2\rfloor$.
Double until $r/U\ge L^{160}$ and then use the power steps. Up to
$k^2$ the number of steps is $O(\log L)$, because
$\log(k^2/U)=O(L)$. The first terms in \eqref{jumps:step} sum to
$o(1)$ by $z\le L^{-1/100}(\log L)^{10}$. During the doubling stage
the second terms are bounded by
\[
 C_D(k/r)^{1/4}(\log L)^{-5/2}\log L,
\]
whose sum tends to zero. In the power stage their sum is at most
$C_D L^{8-160(7/40)}(\log L)^{2}=o(1)$.
The same bounds apply up to each prescribed $s$ without any additional
probability cost. This proves the claim.
\end{proof}
\section{A saving in a prescribed direction}\label{ct:rate}

We adapt the fast crossing and redraw arguments of \cite[Sections 4--5]{P}.
There are two changes specific to directionality. A thinner tube clipped to
the order interval handles crossings arbitrarily close to an axis.
When the slope is small, we measure transverse distances in larger units
before covering the path. This improves the cost of a rare saving by a
factor comparable to the square root of the slope bound.

Write $z=(\ell,j)$ and $a=j/\ell$ with $0\le j\le\ell$. For $x$ near zero define
\[
 I_a(x)=\lim_{m\to\infty} -\frac{1}{m\ell}
 \log\mathbb P\{T(0,mz)\le m\mu(z)-m\ell x\}.
\]
The limit exists by concatenation in independent time rows and depends only
on $a$. It is bounded uniformly on a fixed interval $[-x_0,x_0]$, $x_0>0$,
by taking every reward on a prescribed path above $\max(-g)+2x_0$.
It is convex there by concatenating in rational proportions, then using
local boundedness and midpoint convexity on the open interval. It vanishes
for negative arguments, hence also at zero. By Proposition~\ref{ct:tail},
for $0<x<x_0$ with $x_0$ small,
\begin{equation}\label{ct:ratefloor}
 I_a(x)\ge c x^2/\log^2(2/x).
\end{equation}

\begin{lemma}\label{ct:thinrate}
For all sufficiently large $s$, all $(\log s)^{-50}\le v\le1$ and all
rational $a$ with $\min(a,1-a)\le v$, we have
\[
 I_a(y)-I_a(x)\le \sqrt v\,(\log s)^{-1/20}(y-x)
 \qquad (0\le x\le y\le1/s).
\]
\end{lemma}
\begin{proof}
Reflect to have $a\le v$. Put $N=\lceil s^4\rceil$ and take displacement
$w$ obtained by rounding \emph{both} physical coordinates
$N(1-a),Na$ down. The duration $N'$ is $N$ or $N-1$.
In the plane $(t,j/v)$ a directed path to $w$ has length at most $2N$.
Parametrize it on $[0,N]$ at constant Euclidean speed. This controls
the speed even when some pieces are vertical in the original lattice.

Here is the covering calculation, following \cite[Lemma 4.2]{P}.
Let $\eta=(\log s)^{-1/5}$. On a dyadic interval $H$ let $e_H$ be the
maximum deviation from the chord divided by $|H|$, and $\delta_H$ the
corresponding midpoint deviation. Orthogonality of the dyadic differences
of the velocity gives $\sum_H |H|\delta_H^2\le C N$.
Successive interpolation gives
\[
 e_H\le\sum_{i\ge0}2^{-i}\max_{\substack{H'\subseteq H\\|H'|=2^{-i}|H|}}\delta_{H'}.
\]
Square by Cauchy--Schwarz with summable weights $2^{-i/2}$, bound each
squared maximum by a sum of squares, and sum with weights $|H|$.
The resulting loss at depth $i$ is $2^{-i/2}$, so
$\sum_H |H|e_H^2\le CN$. Some dyadic mesh $m\in[N^{1/10},N^{1/5}]$
has average $e_H\le\eta$, since there are order $\log N$ choices.
Round the chord endpoints to the grid of spacing $\eta m$ and record
$k_H=\lceil e_H/\eta\rceil$. Their sum is at most $2N/m$. Thus the number
of lists is at most $\exp(C(N/m)\log(2/\eta))$, by counting compositions
and the $O(\eta^{-2})$ possible next grid points. Each list covers the
path by tubes of radii $(k_H+3)\eta m$ about the rounded chords.
Since $e_H$ is bounded and $v\eta m\to\infty$ uniformly, a tube contains
at most $C v (1+k_H)\eta m^2$ lattice sites. Indeed thicken by the tiles
of area $1/v$ in the rescaled plane. Thus the whole list uses at most
$C N v\eta m$ sites.

With probability at least $1/2$ there is a path of cost at most
$\mu(w)+N^{3/5}$ with at least $N'/2$ rewards at most $b_0$.
This follows from Section~\ref{ct:inputs}. For some scale and a
deterministic covering list the event of such a path inside that list
has probability at least $\exp(-C(N/m)\log\log s)$.
At each covered site independently, with probability
$\alpha=(\log s)^{1/10}/(m\sqrt v)$, replace the reward by the maximum
of itself and an independent copy. The density of the maximum with
respect to the original law is at most two, so the product likelihood
has second moment at most $\exp(C N v\eta m\alpha^2)=\exp(CN/m)$.
This is the directed change of measure of \cite[Lemma 5.1]{JRS}.
Conditionally on the original event, select one witnessing path. With
probability at least $1/2$ it gains $c\alpha N$ by upgrades to at least
$b_1$, by the binomial bound. Here $\alpha N\gg N^{3/5}$.
Cauchy--Schwarz transfers the improved event to the original measure
with probability at least $\exp(-C(N/m)\log\log s)$.
Concatenate many independent copies, taking a multiple of the denominator
of $a$. Pad the final displacement to the corresponding multiple of
$N(1-a,a)$ by directed steps, which have nonpositive cost.
The shape rounding error per copy is $O(\sqrt N\log N)$ by
\eqref{ct:shape}. This gives $I_a(c'\alpha)\le C(\log\log s)/m$ for
some fixed $c'>0$. Since $c'\alpha\ge2/s$, convexity bounds all the
required secants by $C\sqrt v\,\log\log s/(\log s)^{1/10}$.
\end{proof}

Write $u\preceq w$ if there is a directed path from $u$ to $w$. Put
\[
 \mathcal T(z,H)=
 \{u:\ 0\preceq u\preceq z,\
             \operatorname{dist}_\infty(u,[0,z])\le H\},
\]
where $[0,z]$ in the distance denotes the straight segment.
\begin{lemma}\label{ct:tube}
For $0<\delta<1/10$, $\ell\ge H\ge C\delta^{-5}$,
$0<x<x_0$, $I_a(x)\le1$, the probability of a path in $\mathcal T(z,H)$
from zero to $z$ with cost at most $\mu(z)-\ell x+C(I_a(x)+\delta)\ell$ is at least
$\exp(-\ell(I_a(x)+\delta))$.
\end{lemma}
\begin{proof}
We detail the rounding in the argument of \cite[Lemma 4.4]{P}.
Take $m=\lceil C_0\delta^{-3}\rceil$, and consider the event in the
definition of the rate at a duration $N$ divisible by both $m$ and $\ell$.
For sufficiently large $N$ it has probability at least
$\exp(-N(I_a(x)+\delta/10))$. Discard paths of total reward above $C_1N$,
costing at most $e^{-3N}$ by \eqref{ct:total}. Cut at all multiples of $m$,
record each displacement $u$ and round its reward down to the integer $d$.
The number of lists is at most $\exp(C(N/m)\log(2m))$ by counting the
possible displacements and compositions of total reward.
Let $r(u,d)=-\log\mathbb P\{T(0,u)\le-d\}$. Independence of the time
rows gives a list with
\[
 \sum u=N(1,a),\quad \sum d\ge N(-g(a)+x-\delta/4),
 \qquad\sum r(u,d)\le N(I_a(x)+\delta/3)
\]
for $C_0$ sufficiently large.
Carath\'eodory's theorem applied to the normalized averages gives the same
sums with at most five triples with multiplicities $N\lambda_i\ge0$,
$\sum\lambda_i=1/m$. In particular
$\sum_i\lambda_i d_i\le C_1$. For $d_i>C_2m$,
\eqref{ct:total} gives $r(u_i,d_i)\ge c d_i$. Thus these triples have
total normalized reward $O(I_a(x)+\delta)$. Drop their reward requirements,
retaining their displacements. This step is needed for unbounded rewards.

For $s=0,m,2m,\ldots$ up to $\ell$, including $\ell$ as a last step,
require cumulative multiplicities $\lfloor s\lambda_i\rfloor$.
Concatenate in a fixed order within each batch. Each batch has bounded
size, and at batch boundaries the position differs from $s(1,a)$ by
$O(m)$, also in time. The final deficit in each physical coordinate is
nonnegative and $O(m)$, so a short directed path completes the displacement.
All sites are in $\mathcal T(z,H)$, since $H\gg m$. Independent row
blocks give the claimed probability and the rounding loses only $O(m)$
more reward. Since $m\le C\delta\ell$, the stated cost bound follows.
\end{proof}

Fix $\xi=10^{-4}$. We give the estimates with room in the constants
so they can be used at a second choice of parameters. Below $k$ is a
large integer and
\begin{equation}\label{ct:pars}
 \ell=\lceil k^{1+\xi}\rceil,\quad
 k(\log k)^{-40}\le h\le C_0 k,\quad
 \min(a,1-a)\le v\in[(\log k)^{-40},1],\qquad
 b=\sqrt v\,(\log k)^{-1/40}.
\end{equation}
In this display $C_0$ is fixed and $a$ is the slope of the displacement
of length $\ell$. Write $\mathcal A=\mathcal T(z,\lfloor k^{1/4}\rfloor)
\setminus\{0\}$. A subpath between two sites of $\mathcal A$ need
not stay in the tube.

\begin{lemma}\label{ct:one}
For each fixed $M\ge1$ there is a deterministic $S=S(z,h,b)$ with
$S/h\to\infty$ and $S=o(\ell)$, uniformly, such that the following hold.
\begin{enumerate}
\item With probability at least $e^{-1.1bh}$ a path from zero to $z$
paying only at sites of $\mathcal A$ has cost at most $\mu(z)-S+h$.
\item The probability of two vertex-disjoint subpaths from $u_i$ to
$w_i$ with $u_i,w_i\in\mathcal A$ and respective costs at most
$\mu(w_i-u_i)-S+Mh$, $i=1,2$, is at most $e^{-1.7bh}$.
The two endpoint pairs are allowed to vary independently.
\end{enumerate}
The same conclusions hold with $b$ replaced by any positive $o(1)$
bounded below by a fixed inverse power of $\log k$ if every rate secant
on $[0,k^{-\xi/4}]$ is $o(b)$ in the directions used.
\end{lemma}
\begin{proof}
The secant hypothesis holds in \eqref{ct:pars} by Lemma~\ref{ct:thinrate}
with $s=k^{\xi/4}$. Choose $\tau$ with $I_a(\tau)=bh/\ell$,
$0<\tau\le k^{-\xi/4}$, using \eqref{ct:ratefloor}.
The secant from zero gives $S=\tau\ell\gg h$ with diverging ratio.
Use Lemma~\ref{ct:tube} with $\delta=bh/(100\ell)$.
The required width is $O(\delta^{-5})\le k^{5\xi+o(1)}$ and
the reward loss is $O(bh)=o(h)$.

For $u\preceq w$ in $\mathcal A$, $q=w-u$ and $z-q$ are both admissible
by the order-interval restriction. Each differs by $O(k^{1/4})$ from the
corresponding proportional part of $z$. Thus
\[
 \mu(q)+\mu(z-q)\le\mu(z)+o(h)
\]
by \eqref{ct:shape}. Concatenate $m$ independent copies of the single
fast subpath event and a connection of displacement $m(z-q)$ costing
at most $m(\mu(z-q)+h/2)$, whose probability tends to one by
Proposition~\ref{ct:tail}. Taking $m$-th roots bounds the event probability by
\[
 \exp\!\left[-\ell I_a\!\left(\frac{S-(M+1)h}{\ell}\right)\right]
 \le e^{-0.98bh}.
\]
For two disjoint witnesses multiply the bounds by the van den Berg--Kesten
inequality and sum over the polynomially many endpoints. For this use of
BK one can encode each reward by the binary expansion of a uniform variable
followed by the quantile map. Round up the uniforms to dyadic precision
and clip the quantile at a finite bound first, or allow the largest
dyadic value to give infinite reward. In the latter construction the
upper approximations decrease to the actual rewards almost surely.
The increasing events on finitely many bits admit disjoint certificates
when the two paths are vertex-disjoint. Taking limits gives the required
bound, since the set of paths under consideration is finite.
\end{proof}

\section{Two families of starting points}\label{ct:comp}

The first family has offers $G_1(i)$ at time zero, the second
$G_2(i)+c$, with lag $c\in\mathbb R$. Use either one starting point per
family in strictly increasing height order or a common finite integer
interval with $G_1-G_2$ strictly increasing. Terminal height $j$ at
time $N$ costs $f_0(j)$, with $\operatorname{Lip} f_0\le P_0$ fixed.
Write $u_1,u_2$ for the two optimal costs separately without the lag
and $U_*=\min(u_1,u_2+c)$ for the overall optimum. At each reachable
site assign the type of its best incoming offer, including passage to
that site. At fixed field there are only finitely many exceptional
lags at which types tie. We omit them when integrating. The type is
known before the arrival reward is exposed. All sites on a best
prefix are of its own type. In any row the reachable sites of type
one lie below those of type two, by the ordering at the initial row
and the fact that paths exchanging order must meet.

\subsection{Contacts, replacement and counting}

For integers $h\ge1$, $m\ge h$ define $E_p(h,m)$ at $p=(t,j)$ as
follows. There are two routes through $p$ of cost at most $U_*+m$,
with a common optimal continuation from $p$, whose prefixes through
row $(t-h)_+$ are best incoming paths of opposite strict types there.
Write $E_p(h)=E_p(h,h)$ and
\[
 J(h)=\int_{\mathbb R}\mathbb E\sum_p{\bf1}_{E_p(h)}\,dc.
\]
Both witnesses have to be within height $h$ of $j$ at the specified row.
Consequently for each lag there are at most $2h+1$ possible heights
per time row. Also $|u_1-u_2-c|\le m$. In particular
$J(h)\le C(N+1)h^2$ and $J$ is nondecreasing, since strict prefixes
can be shortened. Constants below do not depend on the offers or $N$.

\begin{lemma}\label{ct:erase}
Fix $B\ge1$. About each $p$ choose a deterministic region in its
time--height box of radius $Br$. Suppose $F_p$ is an event of its
rewards alone with probability at most $\epsilon$, where $r\ge h$.
If the total reward collected in that region by any one path is at
most $C_1r$ in the old field, then
\[
 \int_{\mathbb R}\sum_p
 \mathbb P\{E_p(h),\,F_p,\,\text{old bound holds}\}\,dc
 \le 2\epsilon J(\lceil C_2 r\rceil).
\]
Here $C_2$ depends on $C_1,B$ and the law.
\end{lemma}
\begin{proof}
Redraw the region at fixed $p,c$. With probability at least $1/2$
every path has total new reward at most $C_3 r$ there, by \eqref{ct:total}
and a union over possible entrances. This holds also for regions with
gaps, by nonnegativity. For any such redraw the two old routes are
within $(1+C_1+C_3)r$ of optimal. Choose $C_2>1+C_1+C_3+B$.
Their prefixes through $(t-\lceil C_2r\rceil)_+$ are unchanged best
prefixes of opposite strict types, since this row precedes the altered
sites or is the initial row. Pay no initial reward. Optimize the common
continuation if necessary. Thus conditionally on the exterior, whenever
the original event is possible, the enlarged contact has probability
at least $1/2$ while the original event has probability at most
$\epsilon$. Integrate and sum.
\end{proof}

Here and below the bound on old path sums can be removed as follows.
Impose the same bound with a sufficiently large constant on the whole
box at dyadic radii $r,2r,\ldots$. Each failure at radius $s$ has
probability at most $C e^{-c_0 s}$ by \eqref{ct:total}. If the first
bound fails, group by the largest failing radius, finite almost surely.
Use Lemma~\ref{ct:erase} there with the path bound supplied by the
next larger box. This adds at most
\begin{equation}\label{ct:err}
 C\sum_{s=r,2r,\ldots}e^{-c_0s} J(\lceil C s\rceil).
\end{equation}

We describe the counting argument in a form also used below.
Take a time interval $(d,d+\ell]$ strictly after $p$ and along its
common continuation, with $d+\ell\le t+R\le N$.
Let $x,y$ be its initial and final sites on that path. The finite
region to redraw consists of the times in this interval and heights
within $3\ell$ of the height of $x$. Call it $B_x$. Assume that
all passage costs between admissible sites in this box, allowing the
initial time $d$ and using full paths, agree with their shapes to
within $h$. Here the $h$ used in Lemma~\ref{ct:one} may be real.
Suppose also the two witness costs at $p$ are within $C_*h$ of $U_*$,
and their required prefix row is $(t-k_*)_+$ with $k_*\le R$.

\begin{lemma}\label{ct:mark}
Under \eqref{ct:pars} and the assumptions just stated, suppose that the
slope from $x$ to $y$ meets Lemma~\ref{ct:one}, allowing also its last
variant. The integral in $c$ of the expected number of such $p$,
allowing any of the indicated choices of the continuation and interval,
is at most $C R^C \exp(1.2bh)$ for $R\ge\ell$, $k_*,b,h,\ell$ fixed.
The constant can depend on $C_*$. The same polynomial bound without
the exponential suffices for the final $R$ rows, without a redraw.
\end{lemma}
\begin{proof}
Translate the tube $\mathcal A$ to start at $x$.
For fixed old data redraw all of $B_x$. Require the fast crossing of
Lemma~\ref{ct:one}, and also that for every subpath inside $B_x$
paying at no tube site the new cost is at least its shape minus $h$.
Here one may also start on row $d$ in the height window of $B_x$,
since that site contributes no reward.
The second event is independent of the tube and has probability
$1-o(1)$ by Proposition~\ref{ct:tail} and the choice of $h/\ell$.
Require also that every new reward in $B_x$ is at most $h$ and
that the two disjoint crossings of Lemma~\ref{ct:one} do not occur.
The additional failure probabilities are $O(\ell^2 e^{-c_0 h})$
and $e^{-1.7bh}$, respectively. Thus success has probability at least
$e^{-1.2bh}$, taking $M$ sufficiently large in terms of $C_*$.

Both old routes can use the fast crossing, hence have new cost at most
$U_*-S+(C_*+2)h$. Every new route at least this good, even with another
unit of slack, has a fast subpath between its first and last paying
visits to the tube. Indeed, outside the tube replace any portion in
the redraw region by an old optimal connection. The possible increase
is at most $2h$ per portion by the two tests. For precision, take the
entire interval from the row preceding the first altered arrival through
the last one in each of the portions before and after the tube.
If the preceding site is outside the height box, include that one
boundary step separately at cost increase at most $h$. The intermediate
path need not stay in the box after replacement. If there is no tube
visit the comparison already contradicts $S/h\to\infty$. With tube
visits $u,w$, the first reward at $u$ costs at most another $h$ in the
comparison, and every path between $u,w$ stays inside the height box.
Using the old upper test between them shows that the new cost from
$u$ to $w$ must be at most $\mu(w-u)-S+(C_*+12)h$. Take
$M>C_*+12$. In particular $u\ne w$.

Let $U_*'$ be the new optimum. In the new field consider the contact
criterion with prefix distance $k_*$ and integer allowance
$m=\lceil U_*-S+(C_*+2)h-U_*'\rceil$, allowing any nonnegative
allowance independently of the prefix distance. This integer is at most
$C R^2$ by the new site bound and nonpositive old costs.
The contact at $p$ qualifies. No qualifying point can have its prefix
row at or after $d+\ell$, as its two strict prefixes would contain
the two forbidden disjoint crossings. Thus $p$ is within $R+k_*$
rows of the last qualifying point. For each fixed $m$, the integrated
expected number of points with this property is polynomial in $R$,
by the row and lag bounds above (use lag width $2(m+1)$).
Sum over $m$. For each $p$ there are only polynomially many choices of
$x,y$ relative to $p$. The redraw for each such fixed choice preserves
the original product law. Summing the resulting inequalities proves
the estimate. In the final rows use the row and lag bounds directly.
\end{proof}

\subsection{The integrated count}

We record the probability of finding no usable redraw interval. With
parameters as in \eqref{ct:pars}, take $R\ge 10\ell$.
Place $\lfloor R/(2\ell)\rfloor$ consecutive disjoint intervals of
length $\ell$ in the first $R$ steps following the specified site,
starting at a prescribed offset at most $R/2$.
Except on an event local to the box of radius $5R$ and with probability
at most
\begin{equation}\label{ct:many}
 C\exp(-c_0 R/k^{3\xi}),
\end{equation}
every path of these $R$ steps has at least $9/10$ of its intervals
satisfying the old box test of Lemma~\ref{ct:mark}. Indeed a fixed test
fails with probability at most
$C\exp(-c_0 h^2/(\ell\log^2 k))$ by Proposition~\ref{ct:tail},
including all admissible pairs from the box, whose connecting paths
are confined to the same time interval and to heights in the box.
Tests with specified starting positions are independent between intervals.
The cost in the logarithm of summing over the interval positions and
the bad indices is $O(\log(2R)+(R/\ell)\log(2\ell))$,
since the first height has at most $R+1$ choices and each successive
increment has at most $\ell+1$. This proves \eqref{ct:many}, using
$h^2/(\ell^2\log^2 k)\ge k^{-3\xi}$ with room to absorb constants for
large $k$. One can replace $1/10$ by any fixed positive fraction.

\begin{proposition}\label{ct:contact}
For all positive integers $k$,
\[
 J(k)\le C\exp\big(C k/(\log(2+k))^{1/50}\big).
\]
\end{proposition}
\begin{proof}
For large $k$ take $h=k_*=k$, $v=1$ and
$R=\lceil\exp(bk)\rceil$.
Apply Lemma~\ref{ct:mark} and \eqref{ct:many} to the common optimal
continuation. Use Lemma~\ref{ct:erase} and \eqref{ct:err} at radius
$R$ for the exceptional cases. This gives
\[
 J(k)\le C\exp(Cbk)+ C e^{-c_0R/k^{3\xi}}J(\lceil CR\rceil)
   + C\sum_{s=R,2R,\ldots}e^{-c_0 s}J(\lceil Cs\rceil).
\]
For $F(k)=\exp(k/(\log(2+k))^{1/50})$ the same right side with $F$
in place of $J$ is at most $F(k)/2$ for all sufficiently large $k$.
Indeed $1/40>1/50$ and $(\log R)^{1/50}\gg k^{3\xi}$ with diverging
ratio. At fixed strip and offers the supremum of $J(k)/F(k)$ above
this fixed cutoff is finite by the row and lag bounds. Substitution,
or division by $F(k)$ and taking that supremum, gives a uniform bound.
Use monotonicity below the cutoff.
\end{proof}

\begin{corollary}\label{ct:local}
For contacts $E_p(h_0)$ of any fixed allowance $h_0$, the integrated
expected count failing any local test in the box of radius $B S$
with failure probability $C e^{-c_0 S}$ tends to zero as $S\to\infty$.
In particular, simultaneously in any fixed multiple of $S$, all
admissible passage costs differ from shape by $o(S)$ in this sense.
\end{corollary}
\begin{proof}
Use Lemma~\ref{ct:erase}, \eqref{ct:err} and Proposition~\ref{ct:contact}.
For the last assertion use fixed error tolerance times $S$ first and
diagonalize. One may likewise impose the bound $W_u\le C S$ throughout
the box by the single-site exponential tail.
\end{proof}

\subsection{Moving the lower family inward}

For fixed lag, send every reachable site of type one to its translate up
one, leaving type two in place. Retain at a doubly requested destination
the reward of the site with smaller incoming cost \emph{before} the site
reward, breaking ties deterministically. Fill unused destinations with
independent fresh values. This gives the product law by successive time
rows, since each row's assignment uses only preceding rows. Unreachable
sites need not request any destination. For displacement down one instead
there are no collisions. Initial offers of the first family may be changed
when moved. Let $U_*'$ denote the new optimum.

\begin{proposition}\label{ct:shift}
For either displacement $e=\pm1$ and new first offers $\widetilde G_1$,
if $i,j$ are the start and end of a winning old route and $A_*$ denotes
a first-family win, then
\[
 U_*'\le U_*+
 {\bf1}_{A_*}\big(\widetilde G_1(i+e)-G_1(i)+f_0(j+e)-f_0(j)\big)
 +L(c).
\]
Here $L(c)\ge0$ satisfies for every $\epsilon>0$
\[
 \int_{\mathbb R}\mathbb E L(c)\,dc\le C_\epsilon (1+N)^\epsilon .
\]
It is zero for $e=-1$. Constants are uniform over the two singletons
and over common intervals of length at most $(1+N)^B$ with $B$ fixed.
\end{proposition}
\begin{proof}
Translate the winning route if it is of type one. Take $L$ to be
the sum of the lost old rewards on this route. It suffices to bound
this sum as new rewards are nonnegative. Write $n=N+2$, $U=\log n$
and $L_0=\log U$, taking $N$ large. Separated singletons farther than
$N+1$ apart cannot collide. Thus we can work in a polynomial box after
a translation.

Consider a lost reward at time $t$. By reflection and, if necessary,
interchanging the roles, let the losing site be $(t,i)$ and the retained
one $(t,i+1)$. The latter site has a prefix of the opposite type with
no greater pre-site cost. If the winning path first takes $k$ zero
steps after $t$ and then a step of one, the other prefix can continue
with $k$ zero steps, take a zero step in place of that one and thus
join the winning path. The two routes share the optimal tail at this
merge. If the run reaches the terminal row, use adjacent terminal
points with price difference at most $P_0$. In either case the extra
cost is bounded by the absolute difference of two parallel reward sums
of length $k+1$ plus $P_0$. This also covers $k=0$.

Outside an event of probability $O_D(n^{-D})$ the maximum reward is
at most $C_D U$ in the box and Lemma~\ref{jumps:run} holds throughout.
Thus $k\le U L_0^{32}+1$. The excluded event contributes $o(1)$
to the integral if $D$ is large. Indeed at any charged lag
$|u_1-u_2-c|\le P_0+2N\max W$ by the preceding construction, and
$L(c)\le N\max W$. The maximum has polynomial moments of each fixed
order. This argument does not require any bound on the offers themselves.

Group $k<k_0=\lceil U L_0^{1/100}\rceil$ together, with parameters
$K=k_0$, $h=K$, $v=1$. For each $k\ge k_0$ separately use
\[
 K=k,\qquad h=\sqrt{kU},\qquad v=10(U/k)(\log L_0)^{10}.
\]
In either case take \eqref{ct:pars} with parameter $K$ in place of $k$,
and $R=\lceil K^{1+4\xi}\rceil$. The extra cost above is at most $C_Dh$.
For a merge $p$ the prefix distance $k_*=k+1$ works, also in the
first group where one can sum separately over $k$. The last $R$ rows
of merges contribute at most a polynomial in $R,U$ by the row and
lag counts. This is also true for terminal pairs without a merge:
their opposite strict prefixes occurred at time $N-k$ on adjacent
sites, so there is at most one such pair per lag and $k$.
At each merge, specifying $k$ and the orientation fixes the lost site.

For earlier merges apply \eqref{ct:many} after $p$, with offset zero,
simultaneously throughout the polynomial box. Its failure probability
is smaller than any inverse power of $n$ because $R/K^{3\xi}\ge U^{1+\xi}$.
For $k\ge k_0$ the whole path from the lost site through $p$ and the next
$R$ steps has length at most $k^2$. By Lemma~\ref{jumps:run} its total
rise is at most $(v/10)(R+k+1)$. Consequently some good interval
of the first $\lfloor R/(2\ell)\rfloor$ has slope at most $v$.
In the reflected case use the opposite axis. For the first group
every slope is allowed. Lemma~\ref{ct:mark} now bounds the integrated
count by $C R^C e^{1.2 b h}$. In the first group
$bh=O(U L_0^{1/100-1/40})$, and in the other groups
$bh=O(U(\log L_0)^5/L_0^{1/40})$. Both are $o(U)$.
The choices of $k$ and the reward bound cost only powers of $U$.
This proves the proposition, with the elementary polynomial bound
covering bounded $N$.
\end{proof}

\begin{corollary}\label{ct:flat}
Let $F_{N,q}(i)=\min_j\{T((0,i),(N,j))-q(j-i)\}$ with $|q|\le P_0$.
Then
\[
 \mathbb E[(F_{N,q}(i)-F_{N,q}(j))^2]
 \le C_\epsilon (1+N)^\epsilon |i-j| .
\]
\end{corollary}
\begin{proof}
For $i<j$ take the two offers $qi,qj+c$, terminal price $-qy$
and move the first start to $i+1$ with offer $q(i+1)$. Endpoint
terms cancel. For any $a,d$,
\[
 \int_{-M}^M\min(a,d+c)\,dc
 = M(a+d)-M^2/2-(a-d)^2/2+(|a-d|-M)_+^2/2 .
\]
Subtract the old expectation from the new one. The terms linear in
$M$ cancel by stationarity, and the last terms vanish as $M\to\infty$
by square integrability. Proposition~\ref{ct:shift} therefore bounds
half the decrease of the second moment. Telescope to $j$.
\end{proof}
\section{An upper bound from moving the starts}\label{up:section}

Here we give the directed version of the argument of \cite[Sections 6--9]{P}.
Three features of the strip matter. The times of all crossings are fixed.
Its profile can take infinite values. Finally one cannot change the
starting height while staying on the first face by a short walk.
We use forward connectors and the differentiability theorem of
\cite[Theorem~2.1 and Appendix~B]{JRS} to address the last two points. Its moment
conditions follow from the hypotheses on $W$. In particular $g$ is
$C^1$ in the open interval, by convexity. We do not assume a modulus
for $g'$.

\subsection{The two bounds and the choice of a record}

Fix a closed interval $I$ in $(0,1)$ and $0<\rho<1/2$.
On a larger closed interval in $(0,1)$ keep $g$, and continue it by
its two tangent lines to a convex Lipschitz function on $\mathbb R$.
Denote this continuation by $\bar g$. Choose the two points of tangency
so far out that their derivatives strictly bracket all derivatives
on $I$. This is possible by Lemma~\ref{jumps:shape}. Write
\[
\begin{gathered}
 d_t(u)=\tfrac12(\bar g(t+u)+\bar g(t-u))-\bar g(t),\\
 s\,d_t(R_z(s,t)^2/(z^2 s))=R_z(s,t)>0,
 \quad B_z(s,t)=\sup_{1\le b\le s}(s/b)^\rho R_z(b,t).
\end{gathered}
\]
Here $s,z\ge1$, $0\le t\le1$, and $B=B_1$. All such choices of
continuation give comparable scales on $I$. Indeed the functions
$d_t$ agree for small $u$ and are comparable to $u$ for large $u$.
On the intermediate interval, dilation of the argument by a single
fixed factor compares them in both directions by the same bounds.
The equation has one positive root by convexity and the linear
bounds at infinity.

\begin{proposition}\label{up:rough}
For each $\epsilon>0$, $t\in I$, $nt$ integral and $x\ge1$,
\[
 \mathbb P\{|T(0,(n,nt))-ng(t)|> C_\epsilon n^\epsilon x^2 B(n,t)\}
 \le e^{-x}.
\]
\end{proposition}

\begin{proposition}\label{up:sharp}
If the integrated loss in the one-step comparison of
Proposition~\ref{ct:shift} is bounded by a constant for offers of
each fixed Lipschitz bound, Proposition~\ref{up:rough} holds with
$\epsilon=0$.
\end{proposition}

In the proof take $\delta>0$ arbitrarily small, $2\delta\le\epsilon$,
or $\delta=0$ in the second assertion. Require $\delta<1/4-\rho/2$.
We use only the following
form of the comparison. For a strip of length $N$, the expected
loss integrated in the lag is $o(N^{2\delta})$ if $\delta>0$,
and $O(1)$ otherwise. It suffices to have this for starts in an
interval of length $O(N^2)$ and the two convex penalties used below.

We recall some elementary scale bounds. For $b\ge1$,
\begin{align}
 c z^2\le R_z(s,t)&\le C(z^2+z\sqrt{s}),&
 b B_z(s,t)\le B_{bz}(s,t)&\le b^2 B_z(s,t),\label{up:scale}\\
 b^\rho B_z(s,t)\le B_z(bs,t)&\le \sqrt b B_z(s,t),&
 B_z(s,t')&\le C(B_z(s,t)+z\sqrt{s|t'-t|}).\label{up:change}
\end{align}
For the time comparison, $R_z$ increases and $R_z/\sqrt s$
decreases since $d_t(u)/u$ increases with $u$. The bounds in $z$
follow by substituting the two trial radii in the defining equation.
For $u\ge5D$, $D=|t'-t|$, subtract a tangent at $t$. The sum of the
two remainders at $t'\pm u$ is at least $2d_t(u-D)$, and the one
on the side of $t'$ is at least six times the remainder at $t'$.
Thus $d_{t'}(u)\ge(2/3)d_t(u-D)$. Test a sufficiently large multiple
of $R_z(s,t)+z\sqrt{sD}$ and then take the supremum. We also have
$B_z(s,t)\le C(z^2s^\rho+z\sqrt s)$ by taking the supremum.

Let $\phi$ vanish on $I$ and equal the difference of $g$ and the
tangent at the nearer endpoint outside $I$. Both $\phi$ and
$g-\phi$ are convex on $[0,1]$. Its zero set lies in the interior
of the interval of tangency used to define $\bar g$.
Put
\[
 D_z(s,t)=B_z(s,t)+z\sqrt{s\phi(t)}\log^3(2s).
\]
Let $A_s$ be the smallest $a\ge1$ such that the one-point tail
with threshold $D_{a s^\delta x}(s,t)$ is at most $e^{-x}$
for every lattice slope in $[0,1]$ and every $x\ge1$.
This minimum exists by continuity from above in the threshold.
By \eqref{ct:ordinary} and the length-one term,
$A_s s^\delta\le C s^{1/4-\rho/2}\log^2(2s)$ for $\delta$
small enough. Suppose $A_s$ is unbounded. Choose
$\alpha=(1-\rho)/4$. There are running records $n$ with $A_n\to\infty$
such that
\[
 A_s s^\delta\le A_n n^\delta\max(1,(s/n)^\alpha).
\]
Indeed maximize $A_s/s^{\alpha-\delta}$ from a running record
onwards. At $n$ choose a failure with $a=A_n/2$, writing
$Z=A_n n^\delta x$ and $Q=D_Z(n,t)$. By \eqref{up:scale},
\begin{equation}\label{up:failure}
 \mathbb P\{|T(0,(n,nt))-ng(t)|>Q/4\}>e^{-x}.
\end{equation}
We have $Q\ge cZ^2n^\rho$ and
$Q\le C(\sqrt{nx}\log^2(2n)+x)$ by Proposition~\ref{ct:tail}.
Thus $x=o(n)$, $Q=o(n)$ and $\phi(t)=o(1)$.
Use this record sequence throughout.

Choose $u>0$ with $n d_t(u)=Q$, and put
\[
 w=nu,\quad p=\frac{\bar g(t+u)-\bar g(t-u)}{2u},\quad p_0=g'(t).
\]
Both $t\pm u$ stay inside the interval of tangency, uniformly away
from its endpoints. Otherwise a limiting zero of $\phi$ belongs to
an affine segment extending to a point of tangency, impossible by
the strict bracket. The bounds
\begin{equation}\label{up:width}
 Q/w\longrightarrow0,\qquad w\le Q^2/Z^2,\qquad
 |p-p_0|\le Q/w
\end{equation}
follow respectively from uniform differentiability if $u\to0$
(and $Q/n\to0$ otherwise), $Q\ge R_Z(n,t)$, and convexity.

\subsection{Uniform estimates at a record}

In the coordinates $(r,y)$ corresponding to $(nr,nrt+wy)$
subtract $nr g(t)+pwy$ from a cost and divide by $Q$. Denote
the resulting cost by $K$ and use $K_0$ for the subtraction with
$p_0$. Denote the deterministic shapes in these units by $F,F_0$,
using the actual $g$. For an admissible chord,
\[
 F_0\ge0,\quad |F-F_0|\le |y|,\quad F\ge |y|-2r,\quad
 |F|\le |y|\quad (|y|\le r).
\]
These follow from the two secants of respective slopes $p\pm Q/w$.

Here are details of the estimates including the price of localization
in direction. Put $\Psi(b)=\max(b,b^2)$ and let
$P(r,y)=r^\rho+\sqrt{|y|}$ for $r\le1$. For $1\le r\le H$ use
$P(r,y)=C_H(1+\sqrt{|y|})$. For either subtraction the individual
chord error, outside probability $e^{-v}$, $v\ge1$, is at most
\begin{equation}\label{up:pair}
 C\Psi(v/x)\left(P(r,y)+o_H(1)\sqrt{F_0(r,y)}\right).
\end{equation}
Indeed for $s=nr\ge1$, $t'=t+uy/r$ use the record bound at
$Z'=Z\max(1,r^\alpha)$ and \eqref{up:scale}--\eqref{up:change}.
The shift contributes $Z\sqrt{w|y|}/Q\le\sqrt{|y|}$ at $r\le1$.
The convexity of $g-\phi$ gives
\[
 s\phi(t')\le s\phi(t)+s|\phi'(t)|\,|t'-t|+Q F_0(r,y).
\]
Since $\phi(t\pm u)\ge0$ and their sum is at most
$2\phi(t)+2Q/n$, we have $u|\phi'(t)|\le \phi(t)+2Q/n$.
This proves \eqref{up:pair} since
$Z\log^3(2Hn)/\sqrt Q=o_H(1)$.
On the central chord $y=0$, the constant in place of $P(r,0)$
for $r\ge1$ can be taken as $C r^\gamma$, where
$1/2+2\alpha<\gamma<1$, by \eqref{up:change} and the logarithm
ratio. When rounding endpoints in a fixed interior slope range,
keep $Z\sqrt{w|y|}/Q$ before dropping its coefficient.
The bounded physical displacement error then adds $O_H(Z/Q)$
to this term and $O(1/Q)$ in shape. It changes $s\phi(t')$ by
$O(1)$, so also allow $O_H(Z\log^3(2s)/Q)$ in the error factor.
This is absorbed by $C_H(s/n)^\rho$ because $Q\ge cZ^2 n^\rho$.

Use cells of side $\theta a$ for fixed $0<a\le1$ and sufficiently
small $\theta>0$. The cost in either subtraction from an anchor
$a$ earlier than the center at the center height in scaled coordinates
to every site in the cell is at most
\begin{equation}\label{up:cap}
 C\theta a+C a^\rho\Psi(v/x)+o(1)
\end{equation}
except with probability $Ce^{-v}$. This holds also going to a later
anchor. Subdivide the cells dyadically, placing anchors a time
$a2^{-j}$ earlier at depth $j$. The steps to child anchors have
$|y|\le C\theta a2^{-j}$ before rounding. All are admissible
until $na2^{-j}$ reaches a sufficiently large fixed constant, because
$t$ stays in a compact interior interval. The last bounded connections
are admissible by the same margin. Apply \eqref{up:pair} at
$v+C_1(j+1)$ and sum over the levels, using
$\sum (j+1)^2 2^{-\rho j}<\infty$. The bounded final paths have
nonpositive cost. The rounding error is $O(\log n/Q)$.
The same proof for fixed larger $a$ permits constants depending on $a$.

For two cells which admit a forward path, extend its endpoints
to the two outside anchors. Their chord is admissible by construction.
Apply \eqref{up:pair}, \eqref{up:cap} and
$uv\le u^2/8+2v^2$ to the term containing $\sqrt{F_0}$.
If $r,y$ now refer to the anchor displacement, then simultaneously
for every such crossing one has
\begin{align}
 K_0&\ge -C\theta a-E,\nonumber\\
 K&\ge \tfrac34 |y|-2r-C\theta a-E,\label{up:extend}\\
 E&=C\Psi(v/x)(P(r,y)+a^\rho)+o_H(1)(1+\Psi(v/x)^2)\nonumber
\end{align}
except with probability $Ce^{-v}$. Indeed $F-F_0\ge-|y|$, so
$F-F_0/8\ge (3/4)|y|-2r$. Use the actual rounded anchor
displacement in this calculation. This avoids any use of a
Lipschitz bound at the boundary of the cone. Constants may depend
on fixed $H$ for times up to $H$. For $0<r,a\le1$ they are absolute
for our chosen interval and $\rho$.

We first show $x$ in \eqref{up:failure} stays bounded.
Suppose $x\to\infty$. Fix a large integer $k$. Join $k$ successive
rounded pieces of the central chord. Their costs are independent.
For the opposite bound cut an optimum each time either scaled
coordinate has changed by $1/k$ in absolute value since the last
cut. Stop at the end, including a possible short last piece, or
after $M k$ full pieces, for fixed large $M$. The overshoot is
$O(1/n+1/w)$. Use cells as above with
$a=1/(20k)$. At fixed $M,\theta,k$ the number of possible lists
of cells is bounded independently of $n$. On a complete piece
of duration $r_i$, \eqref{up:extend} gives
\[
 K\ge 1/(5k)-6r_i-E
\]
for small enough $\theta$ and all large $n$. Indeed if $r_i<1/(4k)$
then the height displacement is at least $1/k$, the anchor height
difference is at least $(1-C\theta)/k-o(1)$ and the anchor duration
at most $r_i+2a+C\theta a+o(1)$. Otherwise nonnegativity of the
duration and the second inequality of \eqref{up:extend} suffice.

For every fixed positive deficit $b$, on all these short pieces
the probability of exceeding it in the error is bounded by
\[
 C\exp\{-c x\min(k^\rho b,\sqrt{k^\rho b})\}
\]
for large $n$. Here $v/x$ can be fixed at a sufficiently small
multiple of the minimum in the exponent, so the little-oh terms
vanish. Use this estimate on the upper side for the deterministic
pieces by \eqref{up:pair} and on the lower side for the events of
existence of cheap crossings between the specified cells.
For the latter, joint occurrence along a path has the product
bound by the disjoint occurrence inequality \cite[Appendix A]{JRS},
since the sets of paying sites in successive pieces are disjoint,
even for repeated cells. In particular the events used in the product
bound concern the pieces themselves, independently of the anchors.
As in \cite[Section 7]{P}, the cost of a fixed total deficit $b_*>0$
is at most $C_{k,M,b_*}\exp(-c_{b_*}k^{\rho/2}x)$.
Indeed truncate at $b_*$ and round down in units $b_* /(4Mk+4)$.
Either the thresholds in the linear range sum to at least $b_*/4$
or those in the square-root range do so.

For fewer than $Mk$ full pieces use $K_0$ throughout, including
the possible short last piece, choosing $\theta$
so small that the deterministic errors sum to less than $1/16$.
In the stopped case sum the complete-piece bound. The remainder has
cost $K\ge-C-C\sqrt{M+2}$ except with probability $C_{k,M,\theta}e^{-4x}$
by \eqref{up:extend} with $a=1$, $v=4x$, since the remaining duration
is at most one and the remaining height displacement at most $M+2$.
Choose $M$ first so the linear gain dominates this cost, then
$\theta$ and finally $k$ so the deficit exponent exceeds $2x$.
The central chord has the same subtraction for $p$ and $p_0$.
Both deviations are now $o(e^{-x})$, a contradiction.

\subsection{Balance of the two endpoint costs}

With $x$ bounded, fix $H<\infty$. On a time interval of scaled
length $H$ every admissible pair of heights $y_1,y_2$ has
\begin{equation}\label{up:global}
 K\ge \tfrac12 |y_2-y_1|-\eta(|y_1|+|y_2|)-J
\end{equation}
where $\eta>0$ is arbitrary and $J$ has all fixed moments bounded
uniformly in the records. Cover the two integer height bands by
a bounded number of cells each with $a=1$. In \eqref{up:extend}
use $v=v_0+C_1\log(2+|[y_1]|+|[y_2]|)$ and sum. The errors involving
$\sqrt{|y_2-y_1|}$ and the logarithms are absorbed by the two linear
allowances and a fixed polynomial in $v_0$. No test outside the
forward cone is needed.

For $N/n\to h>0$, on the strip $[0,N]$ define
\[
 U_N(a,b)=\min_{X,Y}\{K((0,X),(N/n,Y))+
             \varphi(X-a)+\varphi(Y-b)\},\qquad
 \varphi(z)=M\sqrt{\lambda^2+z^2},
\]
using the scaled grids, $M\ge1$ and $0<\lambda\le1$.
The functions are equi-Lipschitz. By \eqref{up:pair} on a central
chord and \eqref{up:global}, they are tight locally uniformly,
and minimizing endpoints and the whole minimizing paths are tight
in scaled height on compact sets of centers. For the path assertion
apply \eqref{up:global} twice at each visit. In particular for the
center pair $(0,0)$,
\begin{equation}\label{up:collapse}
 (M-1/4)(|X|+|Y|)\le 2M\lambda+O(M/w)+O_{\mathbb P}(1)
\end{equation}
with the last term independent of the penalty parameters.

We establish that any limiting law is concentrated on one convex
function of $b-a$. For clarity we give the endpoint argument of
\cite[Section 8]{P} with the directed conventions. Truncating the
physical starts to $[-N^2,N^2]$ costs less than every inverse power
of $n$ in expectation on compact sets of centers, also for the
bounded perturbations below. Indeed $w=O(n)$, so such an excluded
start has $|X|\ge c n$. Use \eqref{up:global} with $\eta=1/4$ and
the central trial, both with moment bounds of every order.
The same applies to changing either end of this truncation by one.
Reversing both coordinates and the direction of travel on a finite
strip changes the arrival convention to departure. The difference
of the two costs is an endpoint reward difference, uniformly
$O_{\mathbb P}(\log n)$ in the truncated problem. Since $Q\ge c n^\rho$,
in the limit reversal sends $(a,b)$ to $(-b,-a)$, up to the common
grid shift of size $O(1/w)$.

Let $U$ be any subsequential limit. At almost every $(a,b)$ it is
almost surely differentiable. Put $P_1=-U_a,P_2=-U_b$. Choose
$\xi\downarrow0$ sufficiently slowly that
\[
  w(1+\textstyle\int \mathbb E L(c)\,dc)/(\xi Q^2)\to0
\]
uniformly for the offers of this fixed Lipschitz bound, using
\eqref{up:width} and the assumed comparison. Replace the initial
penalty by the smaller of $\varphi(X-a+\xi)$ and
$\varphi(X-a-\xi)+2\xi r$, with $r$ independent and uniform on
$[-M-1,M+1]$. At the selected endpoints the two original penalty
derivatives converge jointly in law with $r$ to $(P_1,P_2)$ and $r$.
Indeed the perturbed minimizer has original excess $O_M(\xi)$.
Testing at all rational shifts of the two centers, Taylor's formula
identifies every subsequential limit of its two derivatives at
a differentiability point. The first offer wins in the limit
precisely for $P_1<r$ by the difference quotient and independence.

Apply Proposition~\ref{ct:shift} with lag $2\xi Qr$, offers
$p i+Q\varphi(i/w-a\pm\xi)$ and terminal cost
$-p j+Q\varphi((j-tN)/w-b)$. The Lipschitz constants are bounded
by \eqref{up:width}. Evaluate the displaced first offer at the new
height with its original formula. The optimum has the same expectation
up to the truncation error. For each sign $e$ the endpoint change
on a first win is
\[
 e(Q/w)\big(\varphi'(X-a+\xi)+\varphi'(Y-b)\big)+O(Q/w^2).
\]
Divide by $Q/w$ and average in $r$. Both signs together give
$\mathbb E[(P_1+P_2)(M+1-P_1)]=0$. Reversal gives the corresponding
identity with $(-P_2,-P_1)$, so $\mathbb E(P_1+P_2)^2=0$.
Integrating on lines and using continuity gives pathwise invariance
under common translation. For fixed centers restrict paths to
scaled heights of absolute value at most $D$ and compare to centers
translated by $\lceil4Dw\rceil/w$ with the analogous translated restriction.
These truncated experiments are independent. Tightness and then
$D\to\infty$ show that the variance of the arctangent of the limiting
value is zero. Use countably many centers and continuity. Composition
of the Monge crossing matrix with the two convex penalties is Monge
by uncrossing the two pairs of indices. Hence the deterministic
limit $H_0(b-a)$ is convex by the midpoint test.

For fixed large integer $k$ take an optimum over $k$ strips of
length $N$, from zero to height nearest $tkN$. Its mean reduced
cost is at most $C(kh)^\gamma+o(1)$ by the central estimate, with
uniform integrability at each fixed $k$. The heights at the cuts
are tight by \eqref{up:global}. Each strip has the same limiting
penalized cost in probability, by translation and rounding.
Test it with centers equal to its two cut heights. Summation and
convexity give a lower bound $k(H_0(0)-2M\lambda)-o_{\mathbb P}(1)$.
Taking expectations and then $k\to\infty$ yields $H_0(0)\le2M\lambda$.

Use the penalized strip in the middle of the original chord, removing
$\lfloor\tau n\rfloor$ steps at each end. By \eqref{up:collapse}
we may place the minimizing endpoints within scaled height
$\theta\tau/4$ with arbitrarily high probability by choosing $M$
large and then $\lambda$ small. Apply \eqref{up:cap} from the two
original endpoints. Sending $\tau$ to zero gives
$(T(0,(n,nt))-ng(t))_+/Q\to0$ in probability. This argument works
on every subsequence by extracting a further penalized limit at
the fixed parameters. The signed variables are uniformly integrable
by the record bound, and have nonnegative means. This contradicts
\eqref{up:failure} for bounded $x$, proving both propositions.

\subsection{A preliminary modulus of the derivative}

\begin{theorem}\label{up:holder}
On compact interior intervals $g$ is $C^{1,\alpha}$ for each
$0<\alpha<1/2$. In particular we may use $\alpha=1/4$.
\end{theorem}
\begin{proof}
Take $0<\rho=\epsilon\le1/100$ and $Q=n^\epsilon B(n,t)$.
Uniformly on an interior compact set, $Q=o(n)$ by \eqref{up:scale}
and the bound following \eqref{up:change}. Use $w,p$ defined as
before by $nd_t(w/n)=Q$. Convexity and $R=R_1(n,t)\le Q$
give $w\le QR\le Q^2$. For each fixed bounded scaled duration the
point estimate \eqref{up:pair} without its $F_0$ term holds with
$x=1$ on any fixed larger compact interior slope interval. Indeed
use Proposition~\ref{up:rough} at exponent
$\epsilon/2$, since $\sqrt{w}/Q\le\sqrt{R/Q}\le n^{-\epsilon/2}$.
In the anchor argument for \eqref{up:global} the duration added on
both sides can be taken to be a sufficiently large constant instead
of one. For admissible pairs in the time window $[0,1]$ the enlarged
chords then all have interior slopes in a fixed compact interval.
The connector estimates use only interior directions too. Thus
\eqref{up:global} holds and with probability at least $3/4$ an optimum
from zero to $(n,nt)$ stays within $Cw$ of the chord. This follows by
splitting at a visit and using the central cost bound.

Let $Z_0$ count the sites with $W\ge b_1$ in this tube, with
$b_0,b_1$ chosen after Proposition~\ref{ct:tail}. Conditional on
all other rewards, increasing a used site with $W\le b_0$ to an
independent value at least $b_1$ improves the optimum reward by
at least $b_1-b_0$. The two-sample formula for the covariance
against the indicator, with monotonicity on all other outcomes,
therefore gives
\[
 cn\le \operatorname{Cov}(-T(0,(n,nt)),Z_0)
     \le C Q\sqrt{nw}.
\]
Indeed with probability at least $1/2$ the selected path stays in
the tube and uses at least $n/2$ such low sites, and the count has
variance $O(nw)$ by independence. Hence $n\le C Q^3 R$.
The inequalities $R_1(b,t)\le\min(R,C\sqrt b)$ for $1\le b\le n$
give $B(n,t)\le C n^\rho R^{1-2\rho}$. Consequently
$R\ge c n^\beta$ with $\beta=(1-3\rho-3\epsilon)/(4-6\rho)$.
Rounding $nt$ and then $n$ preserves this last estimate by
\eqref{up:change} for $R$ and its time comparison.
For small $u>0$ with $d=d_t(u)>0$ take $s=u/d^2$.
Then $R_1(s,t)=u/d$, so $d\le C u^{(1-\beta)/(1-2\beta)}$.
This includes $d=0$. The exponent tends to $3/2$ as $\rho\downarrow0$.
The bounds on the difference of the left and right secants, applied
at both ends of a common secant, give the claimed modulus.
\end{proof}
\section{Separating the starting points}\label{low:separation}

We give the replacements for the outward comparison in
\cite[Sections~10--13]{P}. The directed geometry removes all transfer
losses. The price for this simplification is that a path cannot move
between two heights on one time face. We allow two fixed displacements
to handle a switch whose incoming pieces approach an axis.

\subsection{A saving at a switch}
Use two families of starting prices $G_A,G_B$ and a common terminal price
$f_0(j)=-p j+f_1(j)$ with $p$ bounded and $\operatorname{Lip} f_1=o(1)$
as $n\to\infty$. Starts are either two ordered singletons or the same
finite interval with $G_A-G_B$ strictly increasing. As in the contact
comparison, add a lag $c$ to family $B$. Write $U$ for the optimum.
All lags below may exclude ties, a null set for each sample.

At a switch $z=(T,j)$ there are two routes of lagged cost at most $U+3$
with a common continuation from $z$. Their prefixes up to time $T-1$
are optimal to their respective vertices and have opposite strict
labels. We require label $A$ at $z$ and throughout the continuation.
For testing contact alone replace the tail by an optimal one from $z$.
For transfer retain the strict continuation.
Such a switch results when a family-$B$ optimal prefix along a route
within three of $U$ starts strictly $B$ and changes to $A$: use an
optimal $A$ prefix to the first $A$ site. Once the $B$ prefix has been
strictly beaten there, it stays beaten along an optimal $B$ route by
substitution. The two parents therefore have heights $j-1,j$, in this
order by planarity, and give a contact with bounded allowance.
We consider only switches where the two starts are separated by a
distance tending uniformly to infinity, so $T$ tends to infinity too.

For an integer $m>0$, move the $A$ starts down $m$ and keep $B$ fixed.
In each row send the costs at sites of type $A$ down $m$ and those of
type $B$ to their original sites. Ignore sites of neither type.
The labels are known before revealing that row, and this assignment is
injective since $A$ lies below $B$. Complete the row with independent
fresh costs. Conditional on the past it has the product law. Thus the
new environment is ordinary, and an old strict winning route transfers
exactly apart from the changes of its endpoint prices.

\begin{lemma}\label{low:switch}
Given $\epsilon>0$, there is a finite list $\mathcal M$ of at most two
fixed positive displacements and a number $p_*>0$, uniform for all
large $n$, with the following property. Excluding switches of integrated
expected count at most $\epsilon$, one of the displacements gives,
conditionally on the old environment, probability at least $p_*$
of a route of cost at most $U-2+e_m$. Here $e_m\ge0$ bounds the total
endpoint expense on the ordinary transferred paths. For a $B$ path
starting in place but ending $m$ lower, the total endpoint expense
may instead be at most $e_m+C_0m$ for a fixed $C_0$.
\end{lemma}
\begin{proof}
By Corollary~\ref{ct:local} with allowance three, all fixed-endpoint
costs within a box of radius $4S$ differ from their shapes by $o(S)$
for feasible pairs, apart from switches of integrated expected count
tending to zero as $S\to\infty$. Take a diagonal sequence of tolerances
decreasing to zero if necessary. A switch here is counted by its site,
not by all ways of realizing it. The same test for unit steps also bounds
every old single reward in this box by $o(S)$. We first take $S$ large
and fixed, then $n$ large relative to $S$.

Write $A_s<B_s$ for the two incoming heights $s$ steps before $z$,
$1\le s\le S$. Thus $j-s\le A_s<B_s\le j$. Every site at that time of
height in the integer interval
\begin{equation}\label{low:gap}
                   [B_s-m,A_s]
\end{equation}
is fresh: its translated preimage would have height at least $B_s$
and it lies at or below $A_s$ in the old row. In particular a translated
site of an old path at height at least $B_s$ is fresh if its new height
is at most $A_s$.

Fix a finite $c_*<\min_{[0,1]}g$ strictly above the essential infimum
of the cost. To see this is possible in the bounded case, write $b$
for that infimum. Choose $\tau>b$ with
$\mathbb P(-W\le\tau)<1/64$, using continuity. By a binomial bound and
a union over the $2^N$ words of duration $N$, with probability
tending to one every word from a fixed point has at least half its
sites of cost above $\tau$. Hence $\min g\ge(b+\tau)/2>b$.
In the unbounded case use finiteness of $\min g$.
Force all fresh costs needed below in a fixed box of radius $5S$ to be
at most $c_*$ and to exceed their old comparison costs by at most
$S^{-2}$ whenever a comparison is used. This is achieved uniformly by
forcing them below $b+S^{-2}$ in the bounded case (for large $S$),
and below $\min(c_*,-S)$ otherwise. This costs a conditional probability
bounded below by a positive constant depending on $S$. The total
increase from connector comparisons is $O(S^{-1})$.

We record a consequence of the local tests. Along subsequences as
$S\to\infty$ and $n$ sufficiently large after $S$, consider either
incoming chord of length asymptotic to a fixed positive multiple of
$S$ ending at $z$. If at least a fixed positive fraction of $S$
remains after $z$, take a common outgoing chord of such a length at
most $S$. Limiting slopes realize equality in convexity between the
incoming and outgoing directions. Indeed the concatenation is within
three of optimal between its ends, so the shape excess divided by $S$
tends to zero. No affine interval of $g$ touches an endpoint by
Lemma~\ref{jumps:shape}. An outgoing axial limit therefore forces both
incoming slopes to be that axis. Otherwise both are supported by the
same line, by interior differentiability. If the remaining length is
$o(S)$, each limiting incoming slope minimizes $g(t)-p_\infty t$,
with $p_\infty$ a subsequential limit of $p$. To see this, from the
earlier end of the chord test the rounded endpoint at that minimizing
slope on the final face and compare costs including the terminal price.
The $f_1$ difference is $o(S)$ and all costs are covered by the local
tests. These slopes are interior and again share a support.

Set $a=(j-A_S)/S$, $d=(j-B_S)/S$. For $m=3S$ every translated connector
whose old heights lie between $j-S$ and $j$ uses only its own costs or
fresh ones. We first use this displacement in two cases.

\emph{Small $a$.} From the translated $A_S$ take the $aS$ upward
steps first and stay at height $j-m$ for the remaining steps. Before
$z$ the constant part consists of fresh sites by \eqref{low:gap}.
The other costs are nonpositive. Continue along the translated common
suffix. The saving in the replaced piece is at least
$S[g(a)-(1-a)c_*]-o(S)$, uniformly positive in units of $S$ near zero.

\emph{Interior $a$.} On any fixed compact subinterval of $(0,1)$
choose $\theta>0$ sufficiently small, and $r=\lfloor\theta S\rfloor$.
Connect $A_S$ to $B_r$ by an old optimum, then use the last $r$
steps of the $B$ prefix up to $z$, translating this entire construction
down $m$. Feasibility of the connector follows from the interior bound
on $a$ and the choice of $\theta$. All but the final arrival on the
last $r$ steps are fresh. For any subsequential limits $a\to a_0$,
$(j-B_r)/r\to b_0$ the support at $a_0$ supports $b_0$ by the preceding
chord comparison. The upper limit of the new segment cost per $S$ is
at most
\[
 (1-\theta)g\left(\frac{a_0-\theta b_0}{1-\theta}\right)+\theta c_*
     =g(a_0)-\theta(g(b_0)-c_*)+o(\theta).
\]
The expansion error is uniform by uniform continuity of $g'$ on a
slightly larger compact interval. The old segment cost per $S$ tends
to $g(a_0)$. Thus a fixed sufficiently small $\theta$ gives a uniform
positive saving in units of $S$.

\emph{Large $a$.} Choose a fixed small $\delta>0$ and
$m=\lfloor\delta S\rfloor$. For $a$ sufficiently close to one,
$d\ge1-\delta/20$ for all sufficiently large $S$, by the common
chord comparison and compactness. In particular
$0\le B_s-(j-s)\le S(1-d)$ throughout. Start on the unshifted $B$
prefix at $B_S$. For $2m\le s\le S-2m$ follow the diagonal
$j-s-\lfloor m/2\rfloor$. This lies in \eqref{low:gap}. Connect its
ends from $B_S$ and to $j-m$, respectively, by paths of $2m$ steps:
the two required rises are $2m-\lfloor m/2\rfloor-S(1-d)$ and
$m+\lfloor m/2\rfloor$, both in $[0,2m]$. Continue along the
translated common suffix. The connector costs are nonpositive and
the saving relative to the original $B$ segment, after allowing for
the extra change in terminal price, is at least
\[
             S g(d)-(S-4m)c_*-C_0m-o(S).
\]
Choose $\delta$ small enough that this is uniformly positive in units
of $S$. Use the interior argument on the remaining compact interval.

Choosing $S$ large enough makes each saving larger than five. The
old routes cost at most $U+3$, as required. Each of the two couplings
has ordinary marginals at each fixed lag. We sum both comparisons in
expectation below, without selecting a displacement and then assuming
its output has the ordinary law.
\end{proof}

\subsection{A pinned terminal}
Fix an interior compact interval and $0<\delta<1/1000$.
Write $\lambda=n^{-\delta}$, $D(i,y)=T((0,i),(n,y))$ and
\[
 F_i(a)=\min_y\big\{D(i,y)-p(y-i)+\lambda|y-a|\big\}-b_0.
\]
Here $p$ is bounded and $b_0$ is any deterministic centering. Let
$n^{c_0}\le l\le C_0 n$ for fixed $c_0>0$, and suppose for
$|y-a_0|\le 3l$ that $y/n$ belongs to the chosen interval and
\begin{equation}\label{low:pinslope}
                    |g'(y/n)-p|\le n^{-10\delta}.
\end{equation}
Use the local $C^{1,1/4}$ estimate Theorem~\ref{up:holder} throughout this
argument. Only the preliminary Corollary~\ref{ct:flat} is needed.

\begin{lemma}\label{low:pin}
If $H\to\infty$, $H=o(l)$, and
$\mathbb P(|F_i(a)|\le H/4)\ge0.95$ for every integer pair
$|i|\le l$, $|a-a_0|\le l$, then $H^2\ge c l$ for all large $n$.
\end{lemma}
\begin{proof}
First we show that for any two fixed starts $i<j$ in this range one
can use the endpoint of a minimizer of $F_i(a)$ for $F_j(a)$ at
extra cost at most one with probability $1-o(1)$, uniformly in the
specified data. Define
\[
 Z_q(y)=\min_k\{D(k,y)+q(k-y)\}.
\]
By reversing time and negating height, this is the flat profile at
$-y$ for a path that includes its initial site and excludes its last.
In the reflected environment it equals the ordinary flat profile of
duration $n-1$ plus the initial cost and $\min(0,-q)$: only the last
step remains free of site cost. Thus by Corollary~\ref{ct:flat}, for
$H'\ge1$,
\begin{equation}\label{low:grid}
 \left\|\max_{0\le h\le H'}|Z_q(a+h)-Z_q(a)|\right\|_2
 \le C_\delta n^{\delta/4}\sqrt{H'}\log(2H').
\end{equation}
Use dyadic grids up to the next power of two and bound the squared
maximum of increments on each grid by the sum of their squares.
The same holds below $a$.

For $q=p-\lambda/2$, with probability tending to one each minimizing
$k_+$ at $a$ lies above $j$. In fact at $s=(a-j)/n$ the derivative of
$g(v)-qv$ is at least $\lambda/3$, and decreasing $s$ by $c\lambda^4$
lowers the function by at least $c'\lambda^5$ by the local
H\"older estimate. This dominates rounding and simultaneous errors
from Proposition~\ref{ct:tail} on all $n+1$ admissible displacements.
For $y>a$, Monge gives for $k=i,j$, whenever $D(k,y)$ is finite,
\[
 D(k,y)-D(k,a)\ge D(k_+,y)-D(k_+,a)
                     \ge Z_q(y)-Z_q(a)+q(y-a).
\]
The crossed pairs used here guarantee feasibility of the ordered ones.
Use $q=p+\lambda/2$ and an optimizer below $i$ for $y<a$.
With $L=\lceil n^{4\delta}\rceil$, \eqref{low:grid} and Chebyshev on
dyadic intervals starting at $L$ exclude optimizers farther than $L$
from $a$, since
$n^{\delta/2}\log^2(2L)/(\lambda^2 L)=o(1)$.
These comparisons also give
\begin{equation}\label{low:price}
 D(i,a)-p(a-i)-b_0-O_{\mathbb P}(n^{3\delta})
            \le F_i(a)\le D(i,a)-p(a-i)-b_0 .
\end{equation}

The function $D(i,y)-D(j,y)$ is nondecreasing on the common
feasible interval. By Monge and translation invariance the mean
$A(n,y)=\mathbb E D(0,y)$ is discretely convex in $y$.
On an interior compact each adjacent mean difference is within
$O(n^{-1/16})$ of $g'(y/n)$ by taking forward and backward secants
of length $\lceil n^{3/4}\rceil$ in \eqref{ct:mean} and using
Theorem~\ref{up:holder}. The expected oscillation of the random difference on
$[a-L,a+L]$ is therefore at most
\[
 C L\big(n^{-1/16}+n^{-10\delta}+(L/n)^{1/4}\big)=o(1).
\]
Here the final term permits endpoints a distance $L$ outside the
original test interval. This proves the common-endpoint assertion.

Take $-l/2\le i\le-l/4$ and the other start zero. On the event where
both pinned values are within $H/4$ of zero, use the interval
$F_i(a)-F_0(a)+1<c<F_i(a)-F_0(a)+2$.
The second start is strictly of type $B$ at time zero. With integrated
probability at least $0.9-o(1)$ there is a switch, since the second
family can use the winning endpoint within three of the lagged optimum.
Define
\[
 K(f,d)=\int_{-H}^H \max(-H,\min(H,f,d+c))\,dc.
\]
In each comparison move the first pin to $a-m$ with its start $i-m$.
A transferred winner keeps its price including the linear terms,
and a $B$ path ending lower pays at most $(|p|+\lambda)m$ extra.
Use Lemma~\ref{low:switch} with $\epsilon=1/10$. The unit lag interval
is within the integration range and the clipping leaves at least two
units of possible saving. Thus for some $c_1>0$,
\[
 \sum_{m\in\mathcal M}\mathbb E
  [K(F_i(a),F_0(a))-K(F_{i-m}(a-m),F_0(a))]\ge c_1 .
\]
Average over all indicated integers $i,a$. Keeping the first pin
fixed would give absolute average at most $C mH^2/l$ for each $m$,
by telescoping. For the change of pin, put $k=i-m$ and clip the
first entry to $[-H,H]$. The change is its clipped increment times
$\int_{-H}^H{\bf1}_{F_k(a)\le F_0(a)+c}\,dc$ up to
$O(\lambda^2m^2)$, by $|F_k(a-m)-F_k(a)|\le\lambda m$.
The factor is monotone in $a$ by Monge and composition with the
convex pin penalty. Partial sums of the clipped increment are bounded
by $2mH$, so summation by parts costs at most $C mH^2/l$ on average.
The finite list is fixed and $\lambda\to0$, proving the result.
\end{proof}
\section{A criterion for bounded displacement loss}\label{ct:criterion}

We give a sufficient condition for the constant-loss hypothesis of
Proposition~\ref{up:sharp}. It is weaker than a lower power bound on
curvature. Write
$D_a(u)=g(u)-g(a)-g'(a)(u-a)$ for $0<a<1$, $0\le u\le1$.

\begin{proposition}\label{ct:sharpcondition}
Suppose that for each compact interval $I\subset(0,1)$ and all
sufficiently large $m$,
\begin{equation}\label{ct:weakwidth}
 \sup_{a\in I}\sup\{|u-a|:\ D_a(u)\le m^{-1/10}\}
 \le (\log m)^{-3000}.
\end{equation}
Then $\int \mathbb E L(c)\,dc$ in Proposition~\ref{ct:shift} is bounded
by a constant depending only on the law and $P_0$.
\end{proposition}

\begin{proof}
\emph{Rates on compact sets.}
Under \eqref{ct:weakwidth}, for $a\in I$ all secants of $I_a$ on
$[0,1/s]$ are at most $(\log s)^{-1000}$ for large $s$.
Here and in this argument the interval $I$ may be enlarged inside $(0,1)$.
Take $N,w$ as in Lemma~\ref{ct:thinrate},
$m=\lfloor s^{9/10}\rfloor$, $\eta=(\log s)^{-2500}$ and
$\alpha=(\log s)^{1200}/m$. With probability tending to one all admissible
passages of length at most $m$ inside the box of radius $2N$ have
errors at most $C\sqrt m\log^2 N$, and the optimum to $w$ has excess
above the support at $a$ at most $C\sqrt N\log^2 N$, by
Proposition~\ref{ct:tail} and \eqref{ct:shape}.
Partition this optimum into pieces of $m$ steps and a final remainder.
Whenever a piece leaves the tube of width $2\eta m$ around the line
of slope $a$ from its start, split that piece at its first exit.
The prefix of length $r\ge\eta m$ has slope $u$ with $|u-a|\ge\eta$,
hence $rD_a(u)>r^{9/10}$ by \eqref{ct:weakwidth}. All other
deterministic support deficits are nonnegative. Thus at most
\[
 C\frac{\sqrt N\log^2 N+(N/m+1)\sqrt m\log^2 N}{(\eta m)^{9/10}}
 =o(\eta N/m)
\]
pieces are exceptional. Allow those pieces and the remainder width
$2m$. Rounding at
the division points costs at most $\exp(C(N/m)\log\log s)$ choices,
also recording the exception set. This yields the claimed volume
$O(Nm\eta)$. The probability of the simultaneous tests tends to one
by a polynomial union bound. The perturbation with this final $N,m,\alpha$
now gives $I_a(c'\alpha)\le C(\log\log s)/m$ as before, proving
the secant estimate.

\emph{Angular propagation.}
Take dyadic radii $s$ about a site $p$. Call a test successful if all
admissible passages inside the box of radius $10s$ have errors at most
$s/\log^{40}s$. The failure probability is at most
$C\exp(-c_0s/\log^{85}s)$ by Proposition~\ref{ct:tail}.
If all tests above radius $r$ succeed, every initial portion of a
terminal optimizer from $p$ of length at least $4r$ has slope in a
fixed compact subinterval of $(0,1)$, for $r$ sufficiently large.
Indeed the full chord is interior by Lemma~\ref{jumps:shape} and the
bounded terminal tilt, comparing with slopes a fixed small distance
from either axis. When halving a length $d$ down to a length between
$d/2$ and $2d/3$, or any fixed comparable fraction, the shape excess
above the supporting line of the enclosing chord is $O(1/\log^{40} d)$
per step by splitting at the cut. While the larger chord stays in a
fixed interior compact the smaller slope is also interior, since the
support excess at either axis is uniformly positive. On an enlarged
compact, Theorem~\ref{up:holder} then bounds the change in derivative by
$C/\log^8 d$: if the derivative changes by $u$, the excess area is at
least $c u^5$ by integrating over an interval of width $c' u^4$.
The sum over halvings is $o(1)$ as $r\to\infty$. Choose the stopping
compact so its endpoint derivatives lie outside the full-chord
derivative range by a fixed margin. This proves the assertion, also
for arbitrary final cuts by using one ratio in $[1/4,1/2]$.

\emph{Cost of the last failed test at a collision.}
Consider a lost site $p$ in the coupling of Proposition~\ref{ct:shift}.
If there is a failed test at a dyadic radius at least a fixed large
$r_0$, let $r$ be the largest such radius. Then the straight run after
$p$ has length at most $10r$, by the previous paragraph with the first
successful scale $2r$.
The test at $2r$ bounds the costs on both parallel runs by $Cr$
since straight connections are unique. The lost reward is also at
most $Cr$. Thus there are opposite strict witnesses at row $t(p)$,
each with a full route of cost at most $U_*+Cr$, merging within $Cr$
rows, or reaching adjacent terminal sites. In the terminal case the
number of possible points per lag is $O(r)$ and the lag width is
$O(r)$. To retain the small probability of the failure, redraw
the box of radius $10r$ with path sums bounded by $C'r$, exactly as
in Lemma~\ref{ct:erase}. The enlarged witnesses at the earlier row
are within $C''r$ of one another, and the same counting bound with
adjusted constants applies.

For a merge the same redraw leaves the chosen old routes within
$C'r$ of the new optimum, with strict prefixes cut earlier by
$O(r)$, since the old bound at $2r$ controls every old path in the
redrawn box. Use
\[
 k=r,\qquad h=r,\qquad b=(\log r)^{-200},\qquad
 R=\lceil\exp(r/(\log r)^{200})\rceil .
\]
Merger sites within $2R$ rows of the end are counted as in
Lemma~\ref{ct:mark} by a polynomial in $R$. Otherwise consider the
first $R$ steps after the merge. Their average slope is in a fixed
interior compact interval by angular propagation from $p$ and the
fact that $r=o(R)$. Their old cost differs from their shape by
$o(R)$ by the test at a dyadic scale comparable to $R$.

Divide the first $\lfloor R/\ell\rfloor\ell$ steps into length-$\ell$
intervals. Except on a local event as in \eqref{ct:many}, at most
a sufficiently small fixed fraction fail the box tests. Impose also
that the total reward of \emph{any} path over that fraction of the
intervals is at most a small fixed multiple of $R$.
For this last assertion first split by interval starting heights
and the subset of intervals as in \eqref{ct:many}. Within the chosen
intervals sum over at most $2^{\text{total length}}$ words.
An exponential Markov bound gives failure probability $Ce^{-c_0 R}$
if the fraction is sufficiently small. Include the final remainder
as well. These two exceptional events contribute
$C\exp(-c_0 R/r^{3\xi}) J(\lceil CR\rceil)$ plus \eqref{ct:err} at
scale $R$ by erasing there, before any redraw at scale $r$.
This is exponentially small in $R^{1/2}$ by Proposition~\ref{ct:contact}.

Compare the sum of the good block shapes with the support of the
length-$R$ chord. The excess is at most an arbitrarily small fixed
multiple of $R$ by the last two paragraphs and $r/\ell=o(1)$.
Since the excess per step outside a sufficiently large compact
interval is uniformly positive, some good interval outside the
redraw at $r$ has slope in that compact interval. Its starting
point can be chosen more than $30r$ steps after the merge.
The redraw at $r$ does not affect this interval or its tests.

Consequently the count after the small redraw is at most
$C R^C e^{1.2br}$ by Lemma~\ref{ct:mark} with the compact rate
estimate above. The two routes need only have a common continuation
within the given allowance there: the proof uses its lower cost
bound on the selected interval, and optimizes the continuation
after the second redraw. There are at most $O(r^2)$ possible
positions of $p$ for each merge site. Conditioning on the exterior
of the first redraw as in Lemma~\ref{ct:erase} multiplies this
count by $C\exp(-c_0r/\log^{85}r)$. This dominates all polynomial
factors in $r,R$ and the factor $e^{1.2br}$. The resulting series
over $r$ is summable, even with the extra $Cr$ for the lost reward.
If there is no failed test at or above $r_0$, the same argument
giving a bounded run and bounded path costs applies with fixed
constants. Use Proposition~\ref{ct:contact} at a fixed allowance
or the terminal count. This proves the claim.
\end{proof}
\section{A localized comparison at a supporting price}\label{dual:section}

Here we use the preliminary Theorem~\ref{up:holder}, but neither the
hypothesis of Proposition~\ref{up:sharp} nor that of
Proposition~\ref{ct:sharpcondition}. Fix $P_0<\infty$ and $|q|\le P_0$.
Define
\[
 D_q^{\rm lin}(t)=g(t)-qt-\min_{0\le v\le1}(g(v)-qv),
 \qquad
 V_q(\delta)=\operatorname{diam}\{t:D_q^{\rm lin}(t)\le\delta\}.
\]
Use $\xi=10^{-4}$ from \eqref{ct:pars} and $\nu=\xi/1000$.
For a threshold $r_0\ge3$ consider the one-price condition
\begin{equation}\label{dual:criterion}
 V_q(r^{-\nu})\le (\log r)^{-3000}
 \qquad\text{for every dyadic }r\ge r_0 .
\end{equation}
In particular this excludes a flat interval at $q$ itself.
There is no assumption on the inverse width at neighboring prices.

\begin{proposition}\label{dual:price}
Assume \eqref{dual:criterion}. For the moving-start comparison
of Proposition~\ref{ct:shift} with terminal price $f_0(j)=-qj+f(j)$
and $\operatorname{Lip} f\le(\log(2+N))^{-50}$,
\begin{equation}\label{dual:loss}
 \int_{\mathbb R}\mathbb E L(c)\,dc
 \le C\exp\!\left(\frac{Cr_0}{(\log r_0)^{1/50}}\right).
\end{equation}
For each fixed $0<\rho<1/2$ and the unique $t_q$ minimizing
$g(t)-qt$, with $B$ of Section~\ref{up:section}, we have
\begin{equation}\label{dual:point}
 \mathbb P\left\{\left|T_{n,t_q}-n g(t_q)\right|>
 C\exp\!\left(\frac{Cr_0}{(\log r_0)^{1/50}}\right)x^2 B(n,t_q)
              \right\}\le e^{-x}\qquad(x\ge1),
\end{equation}
where $T_{n,t}=T(0,(n,[nt]))$ uses nearest-integer rounding.
The constants are independent of $q,r_0$ at fixed law, price bound,
initial range exponent and $\rho$.
\end{proposition}

\begin{proof}
Increase $r_0$ by a fixed lower cutoff depending only on the uniform
data. We give the changes to the rate and marking argument in
Proposition~\ref{ct:sharpcondition}.

\emph{Directions of small excess.}
For $r\ge r_0$ dyadic take $s=r^{\xi/4}$.
If $a$ is rational and $D_q^{\rm lin}(a)\le r^{-\xi/2}$, all secants
of $I_a$ on $[0,1/s]$ are at most $(\log s)^{-1000}$ for large $r$.
Indeed take $N_1=\lceil s^4\rceil$ and round down both physical
coordinates of the displacement of slope $a$ as in
Lemma~\ref{ct:thinrate}. The rounded endpoint is interior uniformly
in the sense of slopes, by Lemma~\ref{jumps:shape} and bounded $q$.
At $m=\lfloor s^{9/10}\rfloor$ partition an optimum into duration
$m$ pieces and a remainder. Let $\eta=(\log s)^{-2500}$. On the ordinary
high probability tests of Proposition~\ref{ct:tail} the total shape
excess relative to the line of price $q$, allowing at most one further
cut on each piece, is bounded by
\[
 N_1 r^{-\xi/2}
 +C\big(\sqrt{N_1}+(N_1/m+1)\sqrt m\big)\log^2 N_1.
\]
This follows by subtracting the same affine function on every
displacement, comparing the whole optimum to its shape, and using
the simultaneous lower tests on each piece. Rounding changes the
whole shape by $O(1)$. A piece leaving the tube of transverse radius
$2\eta m$ around its initial line of slope $a$ has a prefix of length
at least $\eta m$ and slope differing from $a$ by at least $\eta$.
By \eqref{dual:criterion} this prefix contributes at least
$\eta m r^{-\nu}$ to the nonnegative excess. The number of such
pieces is $o(\eta N_1/m)$ since $m^{-1/2}=O(r^{-9\xi/80})$.
Rounding the division heights on mesh $\eta m$, allowing the
exceptional pieces and the remainder full width $O(m)$, now gives
a deterministic list of at most $C N_1 m\eta$ sites with probability
at least $\exp(-C(N_1/m)\log\log s)$ of containing the required path.
Here count the exceptional subsets and the $O(1/\eta)$ next heights
per piece, and include the low-reward test following \eqref{ct:ordinary}.
As in Lemma~\ref{ct:thinrate}, use upgrade probability
$\alpha=(\log s)^{1200}/m$. The second moment of the changed density
is at most $\exp(C N_1/m)$ and $\alpha N_1\gg N_1^{3/5}$.
Thus $I_a(c\alpha)\le C(\log\log s)/m$, giving the asserted secant
bound by convexity.

\emph{Location of a usable interval.}
As in Proposition~\ref{ct:sharpcondition} take the largest failed
dyadic test radius $r\ge r_0$ at the lost site, testing with tolerance
$s'/\log^{40}s'$ at dyadic radius $s'$. Put $k=h=r$,
$b=(\log r)^{-200}$, $R=\lceil\exp(br)\rceil$ and
$\ell=\lceil r^{1+\xi}\rceil$.
The preliminary angular estimate in that proof uses only
Theorem~\ref{up:holder}, and bounds the initial run and the merger
distance by $Cr$, with price discrepancy $Cr$ as there.
If the run ends at the terminal row, or the merger has fewer than
$2R$ rows remaining, the small redraw at scale $r$ leaves a count
polynomial in $R$ by the same row and lag estimates. In particular
there is no extrapolation to times beyond $N$ when $R>N$.

Otherwise let $d$ be the remaining length from the lost site.
For the slope $a_d$ of the full suffix, optimality and comparison
to the endpoint of slope $t_q$ imply
\[
 D_q^{\rm lin}(a_d)\le
 C(\log d)^{-40}+(\log(2+N))^{-50}+C/d .
\]
Here we used the first dyadic scale covering $d$, the Lip\-schitz
bound on the extra terminal price, and interior rounding at $t_q$.
On the relevant compact interval the derivative difference from
$q$ is at most $C(\log d)^{-8}$: a difference $u$ forces excess
at least $c u^5$ by Theorem~\ref{up:holder}. Halve down to the
initial $R$ steps, allowing a last ratio between $1/4$ and $1/2$.
The derivative differences sum to $C(\log R)^{-7}$. Thus
$D_q^{\rm lin}$ at this slope is at most $C(\log R)^{-7}$ by
convexity on the unit interval. Shifting the initial segment by
the merger delay changes its slope by $O(r/R)$. The chosen $R$
steps after merger therefore have total cost relative to the
line of price $q$ at most $C R(\log R)^{-7}+C r$, by the ordinary
test at scale comparable to $R$. All comparisons here apply to the
selected old continuation before the small redraw.

Divide these steps into $\ell$-intervals and a remainder. Strengthen
the good-block test \eqref{ct:many} to allow a bad fraction at most
$r^{-\xi}$. Its failure probability is at most
$C\exp(-c R/r^{4\xi})$: in the counting proof the negative exponent
before the union bound has order at least
$R r^{-\xi} r^2/(\ell^2\log^2 r)$, and the entropy of the lists is
$O(\log R+(R/\ell)\log(2\ell))$.
Similarly the total reward of any path over a subset this small,
including the last remainder, is at most $C R r^{-\xi}$
except with probability $C\exp(-c R r^{-\xi})$. Indeed list the
intervals and starting heights as above, then the words on the selected
intervals, with at most $2^{2 R r^{-\xi}}$ possibilities per list,
and use the exponential moment. These events are tested locally at
scale $R$ and their integrated contributions are summable, since
\[
 e^{-c R/r^{4\xi}} J(\lceil C R\rceil)
      \le C e^{-c' R^{1/2}}
\]
by Proposition~\ref{ct:contact} and $4\xi<1/50$. As in
\eqref{ct:err} one may first remove the exceptional large path sums
at that radius.

On the remaining event the good intervals have total shape excess
above the supporting line of price $q$ at most $C R r^{-\xi}$.
Indeed the ordinary tests cost at most $r$ per good interval, the
bad intervals cost at most $C R r^{-\xi}$ in absolute value including
the affine subtraction, and $(\log R)^{-7}=o(r^{-\xi})$.
Some good interval beginning more than $30r$ steps after the merger
therefore has $D_q^{\rm lin}(a)\le r^{-\xi/2}$. It is untouched by
the redraw at $r$. The localized rate estimate above allows the last
variant of Lemma~\ref{ct:one} and hence Lemma~\ref{ct:mark}.
The polynomial count in $R$ times $e^{1.2br}$ is absorbed by
the small redraw factor $C\exp(-c r/\log^{85}r)$ exactly as in
Proposition~\ref{ct:sharpcondition}. These sums are uniform in $r_0$.
With no failed test the loss, run and discrepancy are $O(r_0)$
by angular propagation and the test at the first scale. Counting
mergers with Proposition~\ref{ct:contact} at allowance $\lceil C r_0\rceil$
and terminal pairs directly gives \eqref{dual:loss}, absorbing powers
of $r_0$ into the displayed bound.

\emph{One-price record argument.}
Let $J_0\ge1$ be the right side of \eqref{dual:loss}, enlarged to be
at least one. In Section~\ref{up:section} take $\delta=0$ and use
$\phi(t)=D_q^{\rm lin}(t)$, with $\log^{150}(2s)$ in place of
$\log^3(2s)$ in $D_z$. The continuation can be chosen common to
$|q|\le P_0$, by bracketing the prices strictly. Again $\phi$ and
$g-\phi$ are convex, and $\phi$ is Lipschitz on each interior compact,
uniformly in $q$. The zero set lies uniformly inside the interval of
tangency. All arguments through \eqref{up:global} are unchanged:
fixed powers of the logarithm are absorbed by positive powers of
length and the logarithm ratio on longer chords is absorbed into
$r^\gamma$ as there.

More explicitly, if the minimal tail parameters $A_s$ were not
uniformly $O(\sqrt{J_0})$, take records within their respective
fixed choices of $q,r_0$, with $A_n/\sqrt{J_0}\to\infty$. The
record-maximization step only increases this ratio. Thus $n\to\infty$.
Pass to a subsequence of converging $q$ if necessary in the compactness
argument. At a failure, $Z=A_n x$, $Q\ge cZ^2 n^\rho$ and
$Q\le C(\sqrt{nx}\log^2(2n)+x)$. Hence $Q/n$ tends to zero at
a power rate and
\[
 \phi(t)\le C(\log(2n))^{-296},\qquad
 |g'(t)-q|\le C \phi(t)^{1/5}.
\]
For record width $u=w/n$ one has $d_t(u)\le C u^{5/4}$ by
Theorem~\ref{up:holder} (enlarge the constant for larger $u$).
Consequently $Q/w\le C(Q/n)^{1/5}$. The terminal prices used
at strip lengths $N$ comparable to $n$ differ from $-qj$ by
functions of Lipschitz constant at most
$|g'(t)-q|+(M+1)Q/w\le(\log(2+N))^{-50}$ for every fixed $M$
and sufficiently large $n$. In particular \eqref{dual:loss}
applies in the only comparison requiring this input. The quantity
$w(1+J_0)/Q^2$ tends to zero by \eqref{up:width}.
The same endpoint-penalty contradiction now proves the asserted
record bound uniformly.

Finally take $t=[nt_q]/n$. On the price compact,
$\phi(t)=O(n^{-5/4})$ by Theorem~\ref{up:holder}, so the added
localizing term is absorbed by the length-one bound
$B_z(n,t)\ge c z^2 n^\rho$. Equations \eqref{up:scale} and
\eqref{up:change} and bounded shape rounding give \eqref{dual:point}.
\end{proof}

\begin{corollary}\label{dual:ae}
The localized estimates hold for Lebesgue almost every price $q$.
If the generalized inverse $b(q)=\inf\{t:g'(t)\ge q\}$ satisfies
\[
 b(q+h)-b(q-h)\le K h^\alpha\qquad(0<h\le h_0),
 \qquad K\ge1,\quad 0<\alpha\le1,\quad 0<h_0\le1,
\]
one can take
$r_0=C_\alpha(2+K+h_0^{-1})^{4/(\alpha\nu)}$ in
\eqref{dual:criterion}, for sufficiently large $C_\alpha$.
\end{corollary}
\begin{proof}
Outside the interval $[b(q-h),b(q+h)]$ the excess increases
at least $h$ times the distance to this interval, by convexity.
Consequently $V_q(d)\le K h^\alpha+2d/h$. Use
$h=\sqrt d$, $d=r^{-\nu}$ and absorb the logarithm using
$(\log r)^{3000}\le C_\alpha' r^{\alpha\nu/4}$.
A bounded monotone function has a finite derivative almost everywhere,
so one may take $\alpha=1$ at almost every price, with constants
depending on that price. This is a statement in the price coordinate
only. It does not bound the constants uniformly near a singular price.
\end{proof}

\begin{corollary}\label{dual:quantile}
For every sufficiently large $r_0$, outside a set of prices in
$[-P_0,P_0]$ of Lebesgue measure at most
$C r_0^{-\nu}(\log r_0)^{6000}$, the bound \eqref{dual:loss} holds,
and \eqref{dual:point} holds with $n^{1/3}$ replacing $B(n,t_q)$
after enlarging $C$. In particular, for almost every price the
standard deviation and absolute mean error are $O_q(n^{1/3})$.
\end{corollary}
\begin{proof}
Define $M(q)=\sup_{0<h\le1}(b(q+h)-b(q-h))/h$.
For $K\ge1$, the set where $M>K$ has length at most $C/K$.
Indeed the intervals witnessing this inequality have a disjoint
subfamily whose fivefold dilates cover the set. Their total length
is at most $2/K$ by monotonicity and total variation at most one.
One may also restrict the supremum to rational radii by enlarging
each witness slightly, so the set is measurable.

Take $K=r_0^\nu/(16(\log r_0)^{6000})$. On $\{M\le K\}$ the preceding
proof with $h=\sqrt{d/K}$ gives $V_q(d)\le 3\sqrt{Kd}$
for $0<d\le1$. Thus \eqref{dual:criterion} holds since
$r^{-\nu/2}(\log r)^{3000}$ eventually decreases. Moreover
$D_q^{\rm lin}(t)\ge |t-t_q|^2/(9K)$, by applying this same width
inequality at $d=D_q^{\rm lin}(t)$ when $d\le1$.
Hence $R_1(s,t_q)\le C(Ks)^{1/3}$ for $s\ge1$.
For the last step use the quadratic bound up to a fixed interior
radius in $d_{t_q}$, then convexity, which gives a linear lower
bound with coefficient $c/K$ beyond that radius. In the latter case
$R_1\le CK$ and $R_1\le C\sqrt{s}$, so the same cubic bound follows.
Choose $\rho=1/10$. Taking the supremum preserves the bound, and
$K^{1/3}$ is absorbed by enlarging the exponential in \eqref{dual:point}.
Integrating the resulting tail gives the last assertion.
\end{proof}

This argument controls the measure of prices with a large prefactor.
It supplies finite moments of order less than $\nu$ for its positive
logarithm (take the least admissible dyadic $r_0$).
The tail estimate does not imply integrability of the prefactor
itself or a uniform bound on inverse widths.

\subsection{A finite-scale test and the exceptional prices}

\begin{lemma}\label{dual:finite}
Fix $r_0$ and the preceding uniform data. If \eqref{dual:criterion}
holds at the dyadic radii from $r_0$ through $(\log(2+n))^3$,
then the estimate \eqref{dual:point} holds with $t_q$ replaced by
any $t$ with $|g'(t)-q|\le(\log(2+n))^{-60}$. The constants are
uniform for all large $n$.
\end{lemma}
\begin{proof}
In the proof of \eqref{dual:loss} the width test at $r$ is used only
if the horizon $N$ allows at least $2R$ steps after the merger.
Hence $r/(\log r)^{200}\le\log N$, which implies
$r\le(\log(2+N))^2$ above an absolute cutoff.

Fix the test length $n$ and zero out the localization penalty on
the closed interval
$\{t:|g'(t)-q|\le(\log(2+n))^{-60}\}$, continuing it on each side by
the difference from the tangent at the nearer end. Keep this same
penalty at every length in the record argument. Its convexity and
that of $g-\phi$ still hold. On an alleged sequence of failures
with unbounded normalized parameter $A_n/\sqrt{J_0}$, start the
record search from a running maximum through $n$, say at $n_0\le n$,
and maximize $A_s/s^{(1-\rho)/4}$ for $s\ge n_0$.
Since $A_s\le C s^{1/4-\rho/2}\log^2(2s)$ uniformly, the maximizing
length $n'$ is at most $n^{C_\rho}$ for a fixed $C_\rho$ at large $n$.
It is itself a running record and $A_{n'}\ge A_n$.
For slopes $t'$ at that record the corresponding derivative
satisfies
\[
 |g'(t')-q|\le(\log(2+n))^{-60}+C\phi(t')^{1/5}
           =O((\log(2+n'))^{-59}).
\]
Here the failure forces $\phi(t')=O((\log(2+n'))^{-296})$ as before,
and the compact price limits still give the strict bracket for the
tangency interval. Every terminal price comparison required by the
record proof therefore has the Lipschitz accuracy of
Proposition~\ref{dual:price}. Its horizon is comparable to $n'$,
so $(\log(2+N))^2\le(\log(2+n))^3$ for large $n$.
The identical contradiction bounds $A_n/\sqrt{J_0}$.
At the tested slope the penalty vanishes before rounding. After
rounding use its zero derivative there and the uniform
$C^{1,1/4}$ bound, as at the end of Proposition~\ref{dual:price}.
\end{proof}

\begin{theorem}\label{dual:open}
Let $\mathcal G$ be the set of prices satisfying \eqref{dual:criterion}
for some finite $r_0$. Then $\mathcal G$ is open, its complement
has Hausdorff dimension zero, and the upper bound in
Proposition~\ref{up:rough} with $\epsilon=0$ holds uniformly on each
compact interval of slopes whose derivatives belong to $\mathcal G$.
There the lower power bound of Theorem~\ref{low:power} also holds
without any global sharp comparison hypothesis.
\end{theorem}
\begin{proof}
First, for fixed $P_0,r_0$ there is a finite $R_*$ such that having
the criterion at all dyadic radii in $[r_0,R_*]$ implies it at every
larger dyadic radius. To show this, suppose $r$ is a sufficiently
large first failing radius. Let
\[
 I_q(l)=\{t:|g'(t)-q|\le e^{-l}\},\qquad U_q(l)=|I_q(l)|,\qquad
 l_*=(\nu/2)\log r .
\]
Use the width argument in the proof of Theorem~\ref{low:power}
only at $l\in[l_*/2,l_*]$. We verify explicitly why the conditional
input in that argument is available. The preliminary H\"older bound
gives $U_q(l)\ge c e^{-4l}$ uniformly. For the trial
$n=\lceil e^{2l-L}/U_q(l)\rceil$ with a fixed large $L$ one has
$l\le\log n\le7l$ eventually. The two extreme slopes have derivative
$q\pm e^{-l}$. In the proof of the extreme-slope obstruction
$H_0^2\ge c w$, the only use of the sharp upper bound is for two
chords of lengths between $n/4-O(1)$ and $3n/4+O(1)$ in those two
directions. Their rounded slopes differ by $O(1/n)$, so their
derivatives differ from $q$ by at most $e^{-l}+O(n^{-1/4})$.
They satisfy Lemma~\ref{dual:finite}, since
$(\log(2+n))^3=O((\log r)^3)<r/2$ and the criterion holds at the
earlier radii. The constant in the obstruction now depends on
$r_0$ but is uniform in the test price and in $r$. The pinning
argument uses only Corollary~\ref{ct:flat} and Theorem~\ref{up:holder}
besides the local switch.

Thus the deterministic calculation giving \eqref{low:shrink} yields,
for fixed $\epsilon_0>0$ and $L$ depending on $r_0$,
\[
 U_q(l)\le(1-\epsilon_0)
       \sup_{l_0\le j\le l-L}e^{j-(l-L)}U_q(j)
                  \qquad(l_*/2\le l\le l_*).
\]
Let $V(l)$ denote the supremum with upper endpoint $l$ and
weight $e^{j-l}$. For $a=l_*/2$ and $a+L\le l\le l_*$, split
that supremum at $a$. The earlier widths are at most one.
For $j\ge a$ use $e^{j-l}V(j-L)\le V(l-L)$.
Thus $V(l)\le\max(e^{a-l},(1-\epsilon_0)V(l-L))$.
Iteration over this half interval gives $U_q(l_*)\le C e^{-c l_*}$
without assuming any earlier contraction.
Outside $I_q(l_*)$ the supporting excess increases at least
$e^{-l_*}$ times the distance to that interval. Hence
\[
 V_q(r^{-\nu})\le C e^{-c l_*}+2r^{-\nu/2}
                      <(\log r)^{-3000}
\]
for all sufficiently large $r$, a contradiction. This uses only the
proof of the width estimate with its two individual inputs verified
above, and never invokes its unconditional conclusion.

At any price satisfying the criterion we can now apply that same
argument at every sufficiently large scale. The price therefore
satisfies all sufficiently late tests with strict slack, even with
the right hand side halved. Increase $r_0$ to such a cutoff and
use the finite test just proved with this new $r_0$. Each fixed
$V_q(d)$ is upper semicontinuous in $q$ by compactness of $[0,1]$
and continuity of $D_q^{\rm lin}$. Consequently a whole neighborhood
passes the finitely many tests with the same $r_0$.
This proves openness. A finite subcover gives uniform thresholds
on compact price subsets. Proposition~\ref{dual:price} then gives
the asserted upper bound. The localized width contraction, or the
same power calculation using slightly larger compact price intervals
inside $\mathcal G$, gives the stated lower bound.

Finally at a failing dyadic $r$ put $h=4r^{-\nu}(\log r)^{3000}$.
The inverse inequality before Corollary~\ref{dual:quantile} gives
\[
                 b(q+h)-b(q-h)>\tfrac12(\log r)^{-3000}.
\]
A maximal disjoint family of these price intervals has at most
$2(\log r)^{3000}$ members since $b$ has total variation at most
one. Their triple dilates cover all prices failing at $r$.
For any $p>0$ the sum over dyadic $r$ of
$2(\log r)^{3000}(6h)^p$ converges. Every price outside
$\mathcal G$ fails at arbitrarily large such radii, proving the
Hausdorff dimension assertion. This does not imply that the set
is empty.
\end{proof}
\section{Slow passages at a selected contact}\label{rr:sec}

The following one-sided bound uses no curvature hypothesis.
It is useful when the box in which to test a chord was selected
after seeing the entire environment.

\begin{lemma}\label{rr:slow}
Fix $D\ge1$. In a prescribed time--height box of radius $D S$,
except with probability $C\exp(-c S^{6/5})$, every admissible pair
$x,y$ of positive duration $l\le S$ whose slope belongs to
$[S^{-1/20},1-S^{-1/20}]$ satisfies
\begin{equation}\label{rr:slowcost}
 T(x,y)\le\mu(y-x)+C S^{9/10}.
\end{equation}
In particular for integers $1\le k\le S$, test the box centered at
each $p$ with $E_p(k)$ in the notation of Section~\ref{ct:comp}.
The integrated expected number of such contacts failing this
estimate is at most $C\exp(-c S)$.
\end{lemma}

\begin{proof}
Put $h=\lceil S^{9/10}\rceil$ and $m=\lceil S^{8/25}\rceil$.
For $l<4h$ use nonpositive costs and boundedness of $g$.
Otherwise translate to $x=0$ and write the slope as $a$.
Use height offsets $b$ spaced by $5m$ in
$[0,h S^{-1/20}/4]$. For each offset run a path between rows
$h$ and $l-h$, using as anchors the nearest heights to $at+b$
at successive times $t$ spaced by $m$, allowing a shorter final
piece. Use consistent nearest-integer rounding. Every anchor pair
is admissible since $0\le a\le1$, and the two end attachments
from $x$ and to $y$ are admissible by the margin on $a$.
Their costs are nonpositive. Each anchor-to-anchor path is
confined to $|j-at-b|\le m+1$ by its step rule, so the optimal
intermediate totals for different offsets depend on disjoint
families of sites.

For a fixed offset truncate rewards at $B=C_0\log S$.
The increase in expected optimal cost on each piece from truncation
is at most $C m^2 e^{-c B}$, by summing excesses over all possible
sites in that piece. By \eqref{ct:mean}, \eqref{ct:shape} and
homogeneity, the mean of the sum of these truncated minima is at most
\[
 (l-2h)g(a)+C(1+S/m)\sqrt m\log^2(2S)
           \le l g(a)+C' h ,
\]
taking $C_0$ large. A row resampling changes the sum by at most $B$
by the arrival convention. Thus the probability of exceeding this
bound by $h$ is at most $\exp(-c S^{4/5}/\log^2 S)$ by bounded
differences. There are at least $c S^{53/100}$ independent offsets.
Failure of the asserted upper bound requires every offset to fail.
Multiply and take a polynomial union over endpoints.

For the selected assertion the failure is local to the enlarged box,
since directed paths lie in the coordinate rectangle of their
endpoints in time--height coordinates. Use Lemma~\ref{ct:erase} at
radius $S$ with Proposition~\ref{ct:contact}. The extra sum
\eqref{ct:err} is $O(\exp(-c S))$ by the same proposition.
\end{proof}

\subsection{Lowering and replacing selected crossings}\label{rr:prefix}

We will replace the increments along one path while controlling all
other arrivals to the replacement. First we record the probability
comparison and an event forcing competing paths to meet.

For a rational slope $a$ and cost per step $c$ set
$\mathcal I(a,c)=I_a(g(a)-c)$. Use $I_a(x)=0$ for $x\le0$.
We work with $|c-g(a)|\le x_0/4$ where $x_0$ is as in
Section~\ref{ct:rate}, decreased as necessary. There is a uniform
Lipschitz constant in the cost variable by boundedness and convexity.
There is a uniform local Lipschitz constant in both variables when
the slope belongs to a fixed interior compact interval. Indeed
concatenating blocks gives joint convexity at rational proportions
by translating and using independent rows. Extend the secant between
two nearby points by a rational factor to a fixed positive distance
within the domain of the uniform bound, and apply convexity there.
Only rational slopes are needed for this argument.

\begin{lemma}\label{rr:erase}
Let $F$ be an increasing event of positive probability on a finite
set of iid rewards of the original law. Given $F$, one can lower
these rewards coordinatewise to an ordinary product field. Outside
the set leave the field unchanged. Let $D$ be a fixed subset of
the set, and redraw just $D$ independently with its original law
conditioned on an event $G$ of positive probability in $D$.
If we count only a subevent of $F$ on the input, with the original
probabilities, the resulting subprobability is dominated by
$\mathbb P(F)/\mathbb P(G)$ times the original product law.
\end{lemma}
\begin{proof}
Under the conditional law given $F$, expose in a fixed order.
Given the preceding values, the next reward has density relative
to the original law proportional to the conditional probability
of $F$ given the next value. This function is nondecreasing.
Thus the conditional reward dominates an ordinary reward.
Its conditional distribution function at the observed reward is
uniform by continuity, and these uniforms are independent by
successive conditioning. Applying the original quantile to them
gives the lowering. On the full event $F$, the output after the
last redraw has exactly the law conditional on $G$. Restricting
the input can only decrease the output measure. In particular no
claim of independence on the restricted input is needed.
\end{proof}

\begin{lemma}\label{rr:tube}
For $x$ in a sufficiently small fixed interval $[0,x_1]$,
the cost bound in Lemma~\ref{ct:tube} can be improved to
$\mu(z)-\ell x+C\delta\ell$ at the same probability and
width, for $\delta$ sufficiently small.
\end{lemma}
\begin{proof}
In that proof let $y$ be the normalized reward dropped from the
large-reward triples. Their normalized negative log probability
is at least $c_0 y$ for fixed $c_0>0$. The construction after dropping
therefore gives a cost at most $\mu(z)-\ell x+(y+C\delta)\ell$
with probability at least $\exp(-\ell(I_a(x)+\delta-c_0 y))$.
Repeating this crossing in independent strips gives
\[
 I_a(x-y-C\delta)\le I_a(x)+\delta-c_0 y.
\]
By Lemma~\ref{ct:thinrate} with $v=1$, every secant to the left
of $x_1$ is at most $c_0/2$ if $x_1$ is small enough. Thus
$y\le C'\delta$, as claimed.
\end{proof}

\begin{lemma}\label{rr:initial}
Fix a compact interior slope interval. There are $b>0$ and
$0<\epsilon<b/100$ such that for all large $m$ and any $a$ in
this interval one can redraw the paying sites of the order interval
$0\prec v\preceq z$, $z=(m,[ma])$, conditioned on an event of
probability at least $e^{-Cm}$, with the following properties.
\begin{enumerate}
\item The cost to $z$ is at most $m g(a)-(b-\epsilon)m$.
\item If the old costs between all admissible pairs in the surrounding
box of radius $3m$ differ from shape by at most $\epsilon m$,
two prefixes disjoint in paying sites cannot both improve by
$(b-10\epsilon)m$ in that order interval. Here the improvement
on a prefix means the old optimum cost between the site just
before its first redrawn arrival and the last such arrival, minus
the cost of the new segment between those sites. It is zero
when there is no visit.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $a'=[ma]/m$. Choose $b$ small and fixed, with
$\inf_{a'}I_{a'}(b)=c_*>0$ by \eqref{ct:ratefloor}. Force a crossing
in the tube of width $\lfloor m^{1/2}\rfloor$ by Lemma~\ref{rr:tube}
at $x=b$, with fixed $\delta$ sufficiently small in terms of $\epsilon$
and $c_*$. The rounded shape error is bounded. The probability is
at least $\exp[-m(I_{a'}(b)+c_*/10)]$.
Independently require every segment in the order interval avoiding
payments in the tube to have cost at least its shape minus $\epsilon m$,
allowing a first arrival in the interval from an adjacent site outside.
This has probability tending to one by Proposition~\ref{ct:tail}.

For a prefix gaining $(b-10\epsilon)m$, the redrawn arrivals form
an interval by directed order. The portions before the first and after
the last tube payment improve by at most $2\epsilon m$ each,
comparing to old optima there. Hence between the first and last
tube payments $u,w$, the inclusive cost, including the payment at
$u$, must be at most $\mu(w-u)-(b-16\epsilon)m$. Indeed replace
this piece in the old field starting one step before $u$, using
\eqref{ct:shape} for the $o(m)$ difference of the two shapes.
This also covers $u=w$. For fixed $u,w$ the probability of the
inclusive event is at most
\[
 \exp[-m(I_{a'}(b)-c_*/5)]
\]
for small enough $\epsilon$ and large $m$. To see this, represent
the inclusive cost by a path with a prescribed first step $(1,0)$
to $u$. As in Lemma~\ref{ct:one}, concatenate repeated copies and
an ordinary completion of displacement proportional to
$z-(w-u)$. The total displacement per copy is $z+(1,0)$,
and the total shape error per copy is $o(m)$ by \eqref{ct:shape}.
The asserted bound follows from local Lipschitz continuity of the
joint rate, taking $\epsilon$ small after $b$. The witnesses
are confined to the order interval. By BK and a polynomial union
over endpoints, the probability of two disjoint witnesses is
$o(\exp[-m(I_{a'}(b)+c_*/10)])$. Excluding them leaves the claimed
probability.
\end{proof}
\section{Testing a turn through an interval of prices}\label{bar:section}

A long initial run on an axis is incompatible with a terminal
slope in a compact interior interval if the intervening path has
little change of supporting price on a suitable sequence of scales.
We need this control only in two small intervals of prices.

For a rational slope $a$ and cost per step $c$ write
\[
                   J(a,c)=I_a(g(a)-c).
\]
This notation in two arguments is distinct from the contact count.
We use $J=0$ for $c\ge g(a)$, and extend the limit definition to
lower costs wherever needed, allowing infinite rates. Only costs
$c>\inf\operatorname{supp}(-W_0)$ occur in the supporting-plane
argument. At any such cost $J$ is finite uniformly over slopes by
using a prescribed path. On the interior of this cost half-plane
and $0<a<1$ there is a continuous convex extension. Indeed
concatenation gives joint convexity for rational combinations with
rational slopes, and local boundedness by the prescribed-path argument
gives local Lipschitz bounds by extending each secant by a rational
factor to a fixed positive distance. The limit on rational slopes
agrees with the extension, and supporting-plane inequalities hold
also at the two axial slopes by taking rational convex combinations
with an interior point. The extension is nonincreasing in $c$.

\begin{lemma}\label{bar:split}
For an affine minorant $L$ of $g$ with bounded slope and
$g(t)-L(t)$ sufficiently small, $t$ stays on an interior compact
interval and
\[
             |g'(t)-L'|\le C(g(t)-L(t))^{1/5}.
\]
The bounds depend only on the slope bound and the law.
\end{lemma}
\begin{proof}
A limiting minorant touching an axis is excluded by
Lemma~\ref{jumps:shape}. On a larger interior compact interval
apply Theorem~\ref{up:holder} with exponent $1/4$. Test the
nonnegative difference in the direction opposite its derivative
at distance a sufficiently small fixed multiple of the fourth
power of that derivative. This gives the bound.
\end{proof}

\begin{lemma}\label{bar:ladder}
Let $K$ be an interior compact interval on which $g'$ is strictly
increasing. Suppose $a_s$ is the slope of the first $s$ steps of
one fixed directed path. Choose $k$ large and
$r_*=\lceil k(\log k)^{1000}\rceil$.
Assume for fixed $\zeta,\tau>0$ that at every pair
$r\ge r_*$, $2r\le S\le3r(r/k)^\zeta$ up to a horizon $H$,
whenever $a_S\in K$, the slope $a_r$ is interior and
\begin{equation}\label{bar:angle}
             |g'(a_r)-g'(a_S)|\le C(\log r)^{-\tau}.
\end{equation}
Then for any $S_0\le H$ with $a_{S_0}$ in a fixed compact
subinterval of the interior of $K$ and $S_0\ge2r_*$,
we have
\[
                    |g'(a_{r_*})-g'(a_{S_0})|=o(1)
\]
uniformly in $H$ as $k\to\infty$.
\end{lemma}
\begin{proof}
Starting at $r_*$ take successive lengths
$\lfloor r(r/k)^\zeta\rfloor$ until the next one would exceed
$S_0/2$, then take $S_0$. All steps satisfy the ratio bounds.
For the nonfinal steps $\log(r/k)$ grows by a factor at least
$1+\zeta/2$ for large $k$. Hence the sum of $(\log r)^{-\tau}$
over the smaller lengths of the steps is at most
$C_{\zeta,\tau}(\log(r_*/k))^{-\tau}=o(1)$.
Read the list backwards. The total change of derivative tends to zero,
so no earlier slope leaves $K$, by monotonicity and the positive
derivative gap from the prescribed subinterval to the boundary of
$K$. This proves the assertion.
\end{proof}

\subsection{Reducing the integrated loss to the angular estimate}

For fixed terminal price bound $P_0$, choose two compact intervals of
prices of positive length, one strictly below $-P_0-1$ and the other
strictly above $P_0+1$, lying in $\mathcal G$ by Theorem~\ref{dual:open}.
Use the corresponding compact slope intervals $K$ under the continuous
nondecreasing $g'$. These are interior and $g'$ is strictly increasing
on each. No assertion about the intervening prices is needed.

In the inward comparison in Proposition~\ref{ct:shift}, take any
charged lost site on the old winning path. Let $k$ be the length
of its straight run toward the final face before the first step
in the direction of the retained neighbor, as in that proof.
At a merger $p$, $k+1$ rows after the loss, consider the old
optimal continuation starting at $p$. Use $a_s$ for its slope over
the first $s$ steps. Reflect the lattice for the other
orientation, or equivalently use the upper band of prices.

\begin{proposition}\label{bar:sufficient}
Suppose there exist fixed $\zeta,\tau>0$ such that, for each
sufficiently large $k$, \eqref{bar:angle} holds on these continuations
at every pair in Lemma~\ref{bar:ladder} whenever $a_S\in K$.
It suffices to consider charged sites with lost reward at most
$Ck$ and $E_p(\lceil Ck\rceil)$ for any sufficiently large fixed
$C$, allowing an integrated expected exceptional count $O(k^{-4})$
at that $k$. Then the constant-loss hypothesis of
Proposition~\ref{up:sharp} holds.
\end{proposition}
\begin{proof}
We give the details connecting the deterministic estimate to the
integration over lags. About a charged lost site test all feasible
passages in a box of time and height radius $10d$ at dyadic $d$
at least $k$ with error tolerance $d(\log d)^{-.004}$. We treat
bounded $k$ separately, with a fixed lower cutoff in these tests.
The single-box failure probability is at most
$C\exp(-c d/(\log d)^{.012})$ by Proposition~\ref{ct:tail} and
a polynomial union. If some test fails take the largest failing
$d$. The next scale bounds all reward sums in the box by $C d$,
since the costs are nonpositive and an optimal cost controls the
reward of any path between its endpoints. It also bounds the
lost reward and both parallel runs by $C d$. Thus the two witnesses
give $E_p(\lceil C d\rceil)$ at a merger. For each orientation and
$k$ the merger fixes the location of the lost site. By
Lemma~\ref{ct:erase} at a sufficiently large fixed multiple of $d$
and Proposition~\ref{ct:contact}, the integrated expected count is
at most
\[
 C\exp(-c d/(\log d)^{.012})\,J(\lceil C' d\rceil),
\]
where the one-argument $J$ is the contact count. If the run reaches
the terminal row, there are two opposite strict prefixes within
one height at the lost row and two terminal routes within $C d$
of the optimum. The same redraw shortens the strict prefixes by
at most $C'd$ and preserves both routes up to a further $C'd$.
For the specified row there are only $O(d)$ candidate heights by
order and the permitted lag interval has length $O(d)$, giving
the same bound with a polynomial in place of $J$.
Summation is finite even after counting $k\le d$ and weighting
by $C d$. With no failed test and bounded $k$ the same counting
uses only a fixed allowance, and thus also gives a bounded contribution.

For a remaining large $k$ the lost reward is $O(k)$, and at a
merger $E_p(\lceil Ck\rceil)$ holds. Remove the exceptions to the angular
estimate. Their total weighted contribution is at most
$C\sum_k k^{-3}$. Put $r_*=\lceil k(\log k)^{1000}\rceil$.

Assume the initial run is horizontal, so the slope at length $k$
from the lost site equals zero. The slope of the entire suffix
from there has derivative at least $-P_0-o(1)$ and at most
$P_0+o(1)$. Indeed optimality and a comparison with any rounded
terminal slope $t$ give
$g(a)\le g(t)+P_0|t-a|+o(1)$ for the full slope $a$.
For any subsequential limit this holds for all $t$, forcing the
claim by Lemma~\ref{jumps:shape} and differentiability. In particular
a run reaching the terminal row is impossible.

No slope of a prefix from the lost site of length between $k$ and
$4r_*$ can reach the middle of the lower band. To see this, if it
first does, the single-step change is at most $1/k$, so the slope
is in a fixed compact subinterval of the band. Compare backwards
by halvings to length $k$, taking one last ratio between two and four
when possible. Each step changes the derivative by
$O((\log k)^{-.004/5})$: split the longer optimum, use the ordinary
tests for all three segments with error at most
$C s(\log s)^{-.004}$ at the larger scale $s$, and apply the
supporting-line estimate of Lemma~\ref{bar:split} to its tangent.
For the final comparison to length $k$ the lengths can also be
closer than a factor two, since the shape test bounds errors by
the larger scale even for the short remainder. Only $O(\log\log k)$
comparisons are needed. The total tends to zero, which excludes an
exit from the band on the way down to the axial chord.
The same argument works for any fixed target in the interior of the
band, in particular one slightly below its midpoint.

The post-merger slope at length $r_*$ differs from the slope from
the lost site at length $r_*+k+1$ by $O(k/r_*)$. It thus remains
below the midpoint by a fixed margin, as do the slopes at lengths
in $[r_*,2r_*]$.
If the horizon is too short for these comparisons the preceding
argument already contradicts the full terminal slope. Otherwise
the full post-merger slope differs by $o(1)$ from the full slope
from the lost site, so an intermediate post-merger length reaches
the midpoint up to $o(1)$. Apply Lemma~\ref{bar:ladder} there,
ending at $s=r_*$ as in its proof. The fixed derivative margin
is impossible. The other orientation follows by reflection.
All remaining contributions to the integrated loss are therefore
bounded as claimed.
\end{proof}
\section{Exchanging time along a selected continuation}\label{vt:section}

We use the joint rate $J(a,c)$ of Section~\ref{bar:section}, equal
to $\mathcal I(a,c)$ of Section~\ref{rr:sec}.
Write $D^-(v)$ for the least lagged arrival cost at $v$
just before the payment at that site.
We move the successive vertices of a path both in space and in time.
The comparison with the old arrival at a moved vertex comes from a
short directed continuation to its original position. The fact that
this comparison is needed only for prefixes is essential.

Use contacts $E_p(\lceil C_{\rm w} k\rceil)$ with fixed $C_{\rm w}\ge2$, and the
first $S$ steps of a common optimal continuation from $p$. Here $k$
is a sufficiently large integer, $k\le S$ and the steps must exist.
Set
\[
             m=\lceil k+S^{.92}\rceil .
\]
In the two assertions below the exceptional count is the expected
number of contact sites integrated over the lag. It includes all
the indicated $S$ and permits the continuation to be selected after
seeing the entire field.

\begin{lemma}\label{vt:ordinary}
Except for an integrated count $O(k^{-6})$, all pieces of these
continuations of lengths $m\le l\le S$ have costs differing from their
shapes by at most $Cl(\log l)^{-.004}$.
\end{lemma}
\begin{proof}
For fixed $l$ and fixed endpoints at specified offsets from $p$ test
the passage cost between them. A subpath of the given continuation
is optimal. By Proposition~\ref{ct:tail} failure has probability at
most $C\exp(-c l/(\log l)^{.012})$ for large $l$.
The tested sites are in a box of radius $2l$ around the first endpoint
and strictly later than $p$ in time. Redraw only those sites.
The proof of Lemma~\ref{ct:erase} applies with contact allowance
$\lceil C l\rceil$ independently of the distance of this box from
$p$, since both old strict prefixes are unchanged and the cost of every
path changes by at most $Cl$ when the path sums in both fillings
are bounded by a sufficiently large multiple of $l$.
For the exceptional old sums test larger thresholds $C2^j l$ on
the same region and use \eqref{ct:total}, summing as in
\eqref{ct:err}. Thus the integrated error is at most
\[
 C e^{-c l/(\log l)^{.012}}J(\lceil C l\rceil)
 + C\sum_{j\ge0} e^{-c2^j l}J(\lceil C 2^j l\rceil)
\]
with the one-argument contact count. Proposition~\ref{ct:contact}
absorbs any fixed polynomial in $l$, and $S\le l^{1/.92}$.
Sum over the possible offsets, lengths and horizons.
\end{proof}

Fix a compact interval $K\subset(0,1)$. Choose an initial time gate
on the given continuation of integer duration $G\in[Bm,2Bm]$ with
mean slope in $K$. It may start at any time from $p$ onwards.
After the gate take consecutive blocks on the continuation, with
durations $l_i\in[m,2m]$, ending by step $S$. Denote their slopes
and costs per step by $b_i,c_i$. A zero change in any block is
permitted. For $a\in K$ and real $\eta_i$ put
\begin{align}
 d_i&=l_i(1-\eta_i),&
 \widetilde b_i&=\frac{b_i-\eta_i a}{1-\eta_i},&
 \widetilde c_i&=\frac{c_i-\eta_i g(a)}{1-\eta_i}.
 \label{vt:data}
\end{align}
Assume $|\eta_i|\le\eta_0$, that $b_i\in K$ whenever $\eta_i>0$,
and that
\begin{equation}\label{vt:balance}
 h_j=\sum_{i\le j} l_i\eta_i\ge0,\qquad h_{\rm last}=0 .
\end{equation}
In particular each insertion, $\eta_i<0$, is a convex mixture
with slope $a$ and shape cost $g(a)$. There is no restriction on
the old slope in an insertion.

\begin{proposition}\label{vt:compare}
For all sufficiently large fixed $B$ and sufficiently small fixed
$\eta_0>0$, except for integrated count $O(k^{-4})$, every such
choice satisfies
\begin{equation}\label{vt:inequality}
 \sum_i l_i J(b_i,c_i)-\sum_i d_i J(\widetilde b_i,\widetilde c_i)
            \le C(k+S^{.96}).
\end{equation}
The parameters may depend on $K,C_{\rm w}$ and the law. No loss depends
on the number of choices of the real parameters.
\end{proposition}

\begin{proof}
Keep Lemma~\ref{vt:ordinary} and Lemma~\ref{rr:slow} with a fixed
box of radius $4S$ and length bound $2S$ (adjusting constants).
For the latter the allowance may exceed $S$ by a fixed factor,
which is harmless in the erasure argument, or one may restrict to
$S\ge Bm$. We take $B$ sufficiently large. The summed exceptions
are $O(k^{-6})$. Work with the actual old common continuation.
It is optimal on every subinterval. Write $x$ for the start of
the gate, $z_0$ for its end, and $z_j$ for the old block ends.
Let $P_0$ be the best lagged arrival cost at $x$ and write $C_j$
for the cost from $x$ to $z_j$ on the old continuation.
The two old arrivals through $p$ to $x$ differ from $P_0$ by at
most $\lceil C_{\rm w} k\rceil$ since any better prefix could use the same
suffix. This also applies to $P_0+C_j$ at $z_j$.

\emph{The displaced knots.}
In time--height coordinates write $e=(1,a)$.
Fix a large integer $D$ depending on the distance of $K$ from the
axes, and take $B$ much larger than $D$. Let $h_*=Dm$.
The ideal new $j$th knot, including $j=0$, is
\[
    z_j-(h_*+h_j)e,\qquad
    \text{assigned cumulative cost } C_j-(h_*+h_j)g(a),
    \qquad h_0=0 .
\]
Consecutive displacements and cost differences after the gate
are precisely those in \eqref{vt:data}.
Round the end of the new gate to the nearest height at time
$x_1+G-h_*$. Its slope $b_*$ stays in a fixed enlargement
of $K$ interior to $(0,1)$ since $h_*/G\le D/B$.
For each subsequent displacement round \emph{both physical
coordinates} $d_i(1-\widetilde b_i),d_i\widetilde b_i$
up and increase each by one. Denote the resulting length and slope
by $l'_i,b'_i$. The cumulative errors of the knots are $O(1+S/m)$
in each coordinate, which is $o(m)$. Strict positivity of the
added lengths gives the bound
\begin{equation}\label{vt:round}
 l_i' J\left(b_i',d_i\widetilde c_i/l_i'\right)
       \le d_i J(\widetilde b_i,\widetilde c_i).
\end{equation}
Indeed for rational input lengths and displacements repeat the
target event clearing denominators, concatenating an ordinary
directed path for the residual displacement. Its cost is nonpositive.
First send the number of repetitions to infinity. For real data
approximate the ideal displacement by rational ones, keeping its
coordinates below the new ones, and use continuity at interior slopes.
At an axial slope keep the same axis and approximate the duration,
using continuity in cost. This proves \eqref{vt:round} without a
uniform derivative bound at the axes.

\emph{The probability cost.}
Condition on the increasing event that each old block earns at least
its old total reward rounded down to an integer, between the
specified old endpoints. There is no condition at the gate.
By independent rows the probability is at most
\begin{equation}\label{vt:old}
            \exp\left(-\sum_i l_i J(b_i,c_i)+O(S/m)\right)
\end{equation}
by repetition and the uniform cost Lipschitz bound. Apply
Lemma~\ref{rr:erase} to these and all later redraw sites, all strictly
after $x$ and through the last original block end. No earlier
reward is changed. In the lowered product field use
Lemma~\ref{rr:initial} for the rounded new gate, with parameters
$b>0,\epsilon>0$ for the enlarged compact. Its old test holds
apart from integrated count $O(k^{-6})$ after summation. At the
specified gate position its failure probability is $C e^{-cG}$.
Apply the remote redraw argument of Lemma~\ref{vt:ordinary}
at size $O(G)$, restricted to the paying rows after $x$.
Only pairs between the beginning and end of the gate, with a
possible first step from an adjacent height, are needed in
Lemma~\ref{rr:initial}. Hence the earlier strict prefixes stay
unchanged. We may assume $\epsilon<b/100$.

For each new block require a crossing inside its order interval
of cost at most $d_i\widetilde c_i+C l_i'S^{-.10}$.
To use a discrete list take the integer floor of $d_i\widetilde c_i$
as target cost. If slower than shape use shape instead, and
in both cases subtract $l_i'S^{-.10}$ from this target.
Apply Lemma~\ref{rr:tube} with $\delta=S^{-.10}$, using width
$\lfloor S^{.60}\rfloor$. To check the hypotheses, $l_i'\ge m/2$, the old costs differ from shape per step by $o(1)$,
the new slopes are admissible, and uniform continuity of $g$ makes
the new excesses smaller than $x_1$ by taking $\eta_0$ small.
The rate is uniformly Lipschitz in cost there. Thus by
\eqref{vt:round}, the product probability of all the redraw
requirements is bounded below by
\begin{equation}\label{vt:new}
 \exp\left(-\sum_i d_i J(\widetilde b_i,\widetilde c_i)
       -C(G+S^{.90}+S/m)\right).
\end{equation}
The new blocks use disjoint paying rows and the gate precedes all of
them. We may redraw the whole block order intervals. Require also
that each redrawn reward is at most $S^3$. The additional
unconditional failure probability is $O(S^2 e^{-c S^3})$, negligible
relative to \eqref{vt:new} by the uniform rate bound.
All other rewards can only have decreased.

\emph{Comparison before the first subsequent payment.}
Write $G'=G-h_*$. Since the old gate slope is in $K$,
the tangent and secant bounds there and Lemma~\ref{vt:ordinary}
give
\[
  |G' g(b_*)-C_0+h_*g(a)|
             \le C_K Dm+o(G).
\]
Here $C_0$ is the cost of the old gate. The new crossing of
the gate saves $(b-\epsilon)G'$ against its own shape.
Consequently either old strict prefix via $p$ followed to $x$
and then by the prescribed new crossings to knot $j$ costs at most
\begin{equation}\label{vt:prefix}
    P_0+C_j-(h_*+h_j)g(a)-(b-3\epsilon)G'.
\end{equation}
Indeed all errors besides the gate cost are bounded by
$C_{\rm w} k+1+O(S^{.90}+S/m)$, and $B$ is chosen sufficiently large
after $D,K,C_{\rm w},b,\epsilon$. At the last knot the outstanding
duration is $h_*+O(1+S/m)$ and the remaining old displacement
is $h_* e+O(1+S/m)$ by \eqref{vt:balance}. It is admissible.
Use nonpositive costs on the attachment and the old suffix from
the original endpoint. The resulting total is at most
$U_*-(b-4\epsilon)G'$.

Let $v$ be any paying site in the new order interval for block $i$.
It is reachable from the preceding rounded knot at nonpositive
cost. Put $h=h_*+h_{i-1}$. We have
\[
      z_{i-1}-v=h e+O(m),
\]
with an absolute error constant, since each block has length at most
$3m$ and cumulative rounding is $o(m)$. For $D$ sufficiently large
this displacement is directed with slope in a fixed interior compact.
Thus $v$ can connect to the \emph{earlier indexed old knot}
$z_{i-1}$, which is later in actual time. The old connection costs
at most $h g(a)+C_K m+C S^{.90}$ by Lemma~\ref{rr:slow}.
Any old arrival to $v$ before its payment can use this connection,
paying also the nonpositive cost at $v$. Therefore
\[
 D^-(v)\ge P_0+C_{i-1}-h g(a)-C_K m-C S^{.90}-\lceil C_{\rm w} k\rceil .
\]
Together with \eqref{vt:prefix} this gives a new trial via either
strict prefix reaching $v$ before payment at least
$(b-4\epsilon)G'$ cheaper than the old best pre-arrival.
It is here that the nonnegativity in \eqref{vt:balance} supplies
the one-sided comparison. No assumption on old competing arrivals
away from the trajectory has been made.

\emph{Counting.}
Let $U_x'$ be the best new value through $x$. Either old witness
via $p$ can use its optimal new suffix with extra cost at most
$\lceil C_{\rm w} k\rceil$. Every path of new value at most
$U_x'+\lceil C_{\rm w} k\rceil+1$ must improve on the initial order
interval by at least $(b-10\epsilon)G'$ in the sense of
Lemma~\ref{rr:initial}. Indeed if there is no later redrawn payment,
compare with $U_*$ using the total trial. Otherwise compare just
before the first such payment at $v$, using the trial to $v$
with the path's own remaining payments. Until then all rewards
outside the initial redraw have only decreased. In both cases
the extra tolerance fits by the choice of $B$.

Put $w=\lceil C_{\rm w}k\rceil$ and
$M=\lceil U_x'-U_*'+w\rceil$ where $U_*'$ is the new unrestricted
optimum. Then $E_p(w,M)$ holds. Indeed both witnesses through $p$
can continue to $x$ unchanged and use its optimal new suffix,
paying at most $U_x'+w$. Replacing the common continuation from
$p$ by an optimum from $p$ can only decrease the costs.
We have $w\le M\le S^4+w+1$ by the redrawn reward bound and
$U_x'\le U_*$. Any qualifying pair whose strict prefixes extended
through the new gate would give two disjoint improvements there,
contradicting Lemma~\ref{rr:initial}. Thus $p$ lies within $S+w$
rows of the last $E(w,M)$ in the new field. For fixed $M$ there
are at most $(S+w+1)(2w+1)$ such sites at a given lag, and the
lag interval has length at most $2M$. Summing over $M$ costs a
polynomial in $S$.

All lists used in the conditioning and output laws can be specified
relative to $p$. Record the gate times and sites, original and
rounded knots, and integer cost targets. These give at most
$\exp(C(1+S/m)\log S)$ possibilities. The width of the tubes and
all redraw tests depend only on this discrete list and the fixed
parameters. In the initial test use the actual rounded gate slope.
The actions at real parameters need not be recoverable from the list.
For each list admitting a violation use the bounds
\eqref{vt:old} and \eqref{vt:new} at any one set of violating real
parameters for that list. The ratio concerns two fixed events and
is thus bounded by $\exp[-C'(k+S^{.96})]$ on choosing the constant
in \eqref{vt:inequality} sufficiently large. Apply Lemma~\ref{rr:erase}
at fixed $p,c$ before summing over $p$ and integrating the lag.
The count just proved and the number of lists are absorbed, as is
the sum over $S\ge k$. This proves the proposition.
\end{proof}
\section{Turning through a regular price interval}\label{turn:section}

We prove \eqref{bar:angle} by exchanging durations on the
selected continuation. Only the local power conclusion of
Theorem~\ref{dual:open} is used in the two regular intervals.

\subsection{Rates and supporting planes}

Use $J(v,c)=\mathcal I(v,c)$ as in Section~\ref{bar:section}, and call
$d=(g(v)-c)_+$ the saving per step. Fix a compact interval $K_0$
strictly inside a larger compact interval $K_1$, itself strictly
inside $K_2$, all contained in a single open interval of slopes whose
derivatives lie in $\mathcal G$. We may enlarge $K_2$ slightly within
that interval. By Theorem~\ref{dual:open} the derivative is strictly
increasing there, with a power lower bound on shape excess.

\begin{lemma}\label{turn:rate}
For some $0<\alpha\le1/2$, uniformly on a slight enlargement of $K_2$,
\[
                J(v,g(v)-u)\le C u^{1+\alpha}
                  \qquad(0<u\le u_0).
\]
\end{lemma}
\begin{proof}
We detail the power version of the tube count from
Proposition~\ref{ct:sharpcondition}. By the local lower bound and
convexity, for $v$ in the indicated interval and $w$ anywhere in
$[0,1]$ the excess over the tangent at $v$ is at least
$c|w-v|^P$ for some fixed $P\ge2$. Indeed beyond the enlarged
interval use monotonicity of this excess and the fixed margin.

Take a large integer $l$, $N=l^4$, $\omega=l^{-\epsilon}$ with
$0<\epsilon<1/(4P+8)$. Round down both physical coordinates of
$N(1-v,v)$ and partition an optimal path into duration-$l$ pieces
and a remainder. Test the whole chord and every subchord of length
at most $l$ in its box at tolerances $C\sqrt N\log^2 N$ and
$C\sqrt l\log^2 N$ respectively by Proposition~\ref{ct:tail}.
These tests and the low-reward count of Section~\ref{ct:inputs}
hold with probability tending to one. If a piece leaves a tube
of width $2\omega l$ about the line of slope $v$ from its start,
split at the first exit. The part before the split has length at
least $\omega l$ and slope differing from $v$ by at least $\omega$.
It contributes at least $c l\omega^{P+1}$ to the total shape excess,
which is at most $C(\sqrt N+(N/l+1)\sqrt l)\log^2 N$ by the tests
and additivity of the supporting form. Hence at most $o(\omega N/l)$
pieces leave their tubes.

Record exact division sites and exceptional indices at logarithmic
cost $O((N/l)\log l)$. With full width $O(l)$ on the exceptions and
remainder, some deterministic list of $O(Nl\omega)$ sites contains a
witness with probability at least $\exp(-C(N/l)\log l)$. Upgrade at
probability $\beta=l^{-1}\omega^{-1/2}$ as in
Lemma~\ref{ct:thinrate}. The logarithmic second moment cost is
$O(N/l)$ and $\beta N\gg N^{3/5}$. The same independent concatenation
and nonnegative reward padding give
$J(v,g(v)-c_1\beta)\le C(\log l)/l$ for rational $v$.
Take $l=\lceil 1/u\rceil$, so $u<c_1\beta$ at small $u$. By convexity
between zero and $c_1\beta$ the rate divided by $u$ is bounded by
$C\omega^{1/2}\log l$. Take $\alpha=\epsilon/4$ and use continuity.
\end{proof}

At an interior point of the rate surface with positive saving and
small absolute error from the shape, write a supporting plane as
$\lambda(L(w)-z)$ in slope and cost coordinates $(w,z)$.
Here $\lambda>0$ by \eqref{ct:ratefloor}, $L$ is affine and
$L\le g$. If $(v,c)$ is its point of contact, then
\begin{equation}\label{turn:lambda}
 0\le g(v)-L(v)\le d,\qquad
 \lambda\ge c_1 d/\log^2(2/d).
\end{equation}
Indeed $J(v,c)\le\lambda d$. On the enlargement of $K_2$ we
also have $\lambda\le C d^\alpha$, by testing the plane at cost
$g(v)-2d$. For a plane supported at \emph{any} interior slope and
any $a\in K_2$,
\begin{equation}\label{turn:strict}
 g(a)-L(a)\ge c_2\min(1,\lambda^{1/\alpha}).
\end{equation}
Test the plane at $(a,g(a)-u)$ and apply Lemma~\ref{turn:rate}
with $u=\min(u_0,(\lambda/(2C))^{1/\alpha})$.

\subsection{Exchanging duration between two groups}

Use the perspective of the rate
\[
 \mathcal J(T,Y,Z)=T J(Y/T,Z/T),\qquad
 e_a=(1,a,g(a)).
\]
A cell of length $l$ and data $b=(1,v,c)$ contributes
$l\mathcal J(b)$ to the old action. Its contribution after a
signed removal $\eta$ is $l\mathcal J(b-\eta e_a)$.
This formulation uses the elapsed time of the old path.

Here are two finite difference bounds. Let $0<h\ll1$ and take
$0<\eta\le h^3$.
For $a,v\in K_2$, $|v-a|\le h^2$ and $d\le u$ with $h\le u\ll1$,
\begin{equation}\label{turn:remove}
      \mathcal J(b-\eta e_a)-\mathcal J(b)\le C\eta u^{1+\alpha}.
\end{equation}
If the new rate vanishes this is immediate. Otherwise support at the
new normalized point $(v',c')$ and use the same plane in homogeneous
coordinates. The increase is at most $\eta\lambda(g(a)-L(a))$.
The new saving is at most $C u$, and $|v'-a|\le2h^2$.
The slope of $L$ is bounded since the contact is on a compact
interior interval and $g(v')-L(v')\le C u$. Now apply
\eqref{turn:lambda} and its upper counterpart.

For insertion, $v$ may even be axial. The saving in action is
nonnegative by convexity and homogeneity. If $d\ge h$ and the
absolute error from shape is uniformly small, then
\begin{equation}\label{turn:insert}
   \mathcal J(b)-\mathcal J(b+\eta e_a)
                 \ge\eta\lambda(g(a)-L(a)),
\end{equation}
where the plane is at the new normalized point. Indeed its slope
coordinate is interior. Its saving is between $d/2$ and $2d$,
since the shape modulus \eqref{ct:shape} gives change
$O(h^{3/2}\log(2/h))=o(h)$ and $c$ is bounded.
The supporting inequality now gives \eqref{turn:insert}.
In particular at the new point
$\lambda\ge c d^{1+\alpha/16}$ by \eqref{turn:lambda}.
These comparisons require no differentiability of $J$.

\begin{proposition}\label{turn:lemma}
Take $x=r/k$, $r\ge k(\log k)^{1000}$, $k$ large,
$2r\le S\le 3r x^\zeta$, where
\[
  h=x^{-1/1000},\qquad z=\alpha/16,\qquad
  0<\zeta<z/4000 .
\]
Consider the first $S$ steps of a post-merger optimizer with
slope $a_S\in K_0$, writing $a_t$ for its prefix slopes.
Assume the slow test of Lemma~\ref{rr:slow} for the full chord,
the ordinary bounds of Lemma~\ref{vt:ordinary} and the action
comparison \eqref{vt:inequality}, at tolerances $C(\log l)^{-.004}$
per step at length $l\ge m=\lceil k+S^{.92}\rceil$ and
$E=C(k+S^{.96})$ in total action respectively.
Then for some $\tau>0$ depending on the intervals,
\begin{equation}\label{turn:angle}
      |g'(a_S)-g'(a_r)|\le C(\log r)^{-\tau}.
\end{equation}
\end{proposition}

\begin{proof}
Use prefix lengths $t_0=r<t_1<\cdots<t_n=S$ by doubling with
a last ratio in $[2,4]$ (omit the last doubling when necessary).
Let $\Delta=C_1(\log r)^{-.004}$, taking $C_1$ large enough
for all ordinary estimates since $\log m\ge .92\log r$.
Here $h=o(\Delta)$ as $k\to\infty$, by the lower bound on $r/k$.
We will also use
\begin{equation}\label{turn:budget}
                m/r\le E/r\le C x^{-.036},\qquad
                E/(r h^5)\le C h^{30},
\end{equation}
enlarging $E$ if necessary, since $S^{.96}/r\le C x^{-.04+.96\zeta}$.

To partition into cells of integer durations between $m$ and $2m$,
for each $i\ge1$ take as its group the whole interval $(t_{i-1},t_i]$
and for $i=0$ take $(\lfloor r/2\rfloor,r]$, partitioning these
intervals separately and also partitioning the initial half.
All have length at least $r/3$ and consist of whole cells.
On cell $j$ let $l_j,v_j,c_j$ be duration, slope and cost per
step, and $d_j=(g(v_j)-c_j)_+\le\Delta$.

Take the largest terminal string of indices $i$ for which
$a_{t_i}\in K_1$. It contains $n$. Put $p_i=g'(a_{t_i})$ there.
For each such prefix the sum of the cell shape excesses above
its tangent, weighted by durations, is at most $2\Delta t_i$:
the actual costs add exactly and both prefix and cell errors
are bounded by the ordinary test. Call a cell in its group
typical if
\[
          g(v_j)-g(a_{t_i})-p_i(v_j-a_{t_i})\le\sqrt\Delta .
\]
All but an $O(\sqrt\Delta)$ fraction by duration are typical.
For large $k$ these cells have slopes in the interior of $K_2$
with fixed margin, by strict increase on that interval. They satisfy
$|g'(v_j)-p_i|\le C\Delta^{1/10}$ by the supporting-line estimate
in Lemma~\ref{bar:split}. Consecutive prefix prices in the string
differ by at most $C\Delta^{1/5}$: apply the same argument to the
two-piece split at the shorter length, using the bounded ratio.
Even just before the string, the shorter slope must lie in the
interior of $K_2$ and its price has this same bound relative to
the longer one.

Choose a gate as in Proposition~\ref{vt:compare} before the first group of
the string. In fact the first quarter of the shortest prefix
in the string has all but $O(\sqrt\Delta)$ of its duration in cells
satisfying the same typicality test for that prefix. Group successive
cells into intervals between $Bm$ and $2Bm$, discarding a final
remainder of length $O(Bm)$, for fixed sufficiently large $B$.
There exists such an interval with arbitrarily small exceptional
fraction as $k$ grows, so its mean slope lies in a fixed interior
compact. We may choose that compact and the allowed compact for
removals with a fixed margin before choosing $B$. If needed,
end the gate at a cell boundary by this construction. In particular
we may take the compact of Proposition~\ref{vt:compare} to contain
$K_2$ in its interior, with a fixed margin from both axes. All
later changes below use that one gate and leave intermediate
cell durations unchanged.

For each index of the string let $D_i$ be a duration-weighted
median of $d_j$ on its typical cells. We first record how to use
two ordered sets of cells. In the early group $i$ take the typical
cells with $d_j\le D_i$, of total duration at least $c t_i$.
Some interval of velocities of length at most $h^2$ contains
a subcollection of total duration at least $c h^2 t_i$.
Choose its center $a$ inside $K_2$. In any later collection of
duration at least $c h^2 r$ insert the time removed from this
subcollection, using the same $a$. Use constant fractions within
each set, with total duration exchanged equal to $c_2 r h^5$
for a sufficiently small fixed $c_2$. Thus both fractions lie in
$(0,h^3]$, and cumulative removed duration stays nonnegative and
ends at zero. By \eqref{vt:inequality}, \eqref{turn:budget} and
\eqref{turn:remove}, if $D_i\le u$, $h\le u\le\Delta$, the average
decrease per unit inserted duration on the later collection is
at most
\begin{equation}\label{turn:pay}
                        C(u^{1+\alpha}+h^{30}).
\end{equation}
In particular some later cell has this bound, since all decreases
are nonnegative.

\emph{Medians at comparable powers.}
Put $p=1+\alpha/4$. Divide $[h,\Delta]$ into classes
$[u^p,u]$ with endpoints $\Delta,\Delta^p,\Delta^{p^2},\ldots$,
truncating at $h$ and assigning common endpoints once.
Suppose $i<i'$ have medians in the same class.
Use as later collection the typical cells at $i'$ with
$d_j\ge D_{i'}$, a fixed fraction of that group's duration.
By \eqref{turn:insert} and \eqref{turn:pay}, for one of them
\[
       \lambda(g(a)-L(a))\le C u^{1+\alpha}.
\]
Here $\lambda\ge c u^{p(1+\alpha/16)}\ge c u^{1+\alpha/2}$
since $d_j\ge\max(h,u^p)$. Thus $g(a)-L(a)\le C\Delta^{\alpha/2}$.
At the mixed late velocity the corresponding difference is at most
$2\Delta$. Both velocities are on the enlarged compact.
The supporting-line derivative estimate and typicality, allowing
also changes of $O(h^2)$ in the two velocities, give
\begin{equation}\label{turn:class}
                    |p_i-p_{i'}|\le C\Delta^{\alpha/10}.
\end{equation}

\emph{Small medians.}
If $D_i<h$, consider all cells after $t_i$ with $d_j\ge h^z$,
whether typical or not. If their total duration is at least $r h^z$,
we can use them as the later collection in \eqref{turn:pay}
with $u=h$. Every such insertion instead saves at least
\[
 \lambda(g(a)-L(a))\ge c h^{2z(1+1/\alpha)}
\]
per inserted unit by \eqref{turn:strict}, since $\lambda\ge c h^{2z}$.
The exponent is at most $1/4$, a contradiction. Hence the total
positive savings after this prefix are at most $2S h^z$.
Subtracting the tangent at $a_S$ and using Lemma~\ref{rr:slow} for
the full chord now gives
\[
 g(a_{t_i})-g(a_S)-p_n(a_{t_i}-a_S)
       \le \Delta+2(S/r) h^z + E/r .
\]
Here we used the ordinary bound on the prefix itself and the
nonnegative shape excess on every subsequent cell.
The right side is $O(\Delta+x^{-z/2000})$, so
$|p_i-p_n|\le C(\Delta+x^{-z/2000})^{1/5}$.

There are $O_\alpha(1+\log\log x)$ classes. Move through the
string by jumping from an index to the last occurrence of its
class, then taking one adjacent step if possible, stopping at a small median
or the last index. Each class is used at most once. Consequently
the total price change from any index of the string to $n$ is at most
\[
 C_\alpha(1+\log\log x)
      (\Delta^{\alpha/10}+\Delta^{1/5})
        +C(\Delta+x^{-z/2000})^{1/5}.
\]
This is $O((\log r)^{-\tau})$ for some fixed $\tau>0$, using
$x\ge(\log k)^{1000}$ and $\log r=\log k+\log x$.
The string therefore includes the first index: otherwise the
one preceding step would leave $K_1$ from a shrinking neighborhood
in price of $K_0$, contrary to the fixed margin. This proves
\eqref{turn:angle}.
\end{proof}

\begin{theorem}\label{turn:conclusion}
The integrated displacement loss of Proposition~\ref{ct:shift}
is bounded by a constant for each fixed terminal Lipschitz bound.
Consequently Proposition~\ref{up:sharp} applies throughout the
open slope interval, uniformly on compact subintervals.
\end{theorem}
\begin{proof}
Choose the two intervals of Proposition~\ref{bar:sufficient}
with the enlargements required at the beginning of this section.
Use the smaller of the two allowed values of $\zeta$ and of $\tau$.
For each $k$ and orientation the merger site fixes the lost site.
Under the reward and contact restrictions of that proposition,
Lemma~\ref{vt:ordinary} and Proposition~\ref{vt:compare} allow
$O(k^{-4})$ exceptions after summing over all $S$.
Lemma~\ref{rr:slow} costs another $O(k^{-4})$ by summing
$C\exp(-cS)$ for $S\ge2r_*$, where $S$ exceeds the contact
allowance. Proposition~\ref{turn:lemma} now gives \eqref{bar:angle}
on all required pairs. Proposition~\ref{bar:sufficient} proves
the theorem.
\end{proof}
\section{A power bound on flatness}\label{low:width}

Here and below write $\rho=1/10$, $R=R_1$ and $B=B_1$ as in
Section~\ref{up:section}. Theorem~\ref{turn:conclusion} makes
Proposition~\ref{up:sharp} available throughout. In the earlier
local application in Theorem~\ref{dual:open}, only the two
extreme chords in the next paragraph require its estimate, supplied
there by Lemma~\ref{dual:finite}.
All slope assertions are uniform on each
fixed compact subinterval of $(0,1)$, using a larger compact subinterval
when necessary. In particular a bounded interval of supporting prices
has its entire inverse image under $g'$ in such an interval by
Lemma~\ref{jumps:shape}.

\begin{theorem}\label{low:power}
There are $P\ge2$ and $c>0$ such that on an interior compact interval
\[
                g(t+v)-g(t)-g'(t)v\ge c|v|^P
\]
whenever $t$ and $t+v$ belong to that interval.
\end{theorem}
\begin{proof}
We include the fixed-displacement argument of \cite[Section~13]{P}
to specify the estimate required at the two extreme slopes.
Suppose $t_\pm=t\pm w/(2n)$ are in the interval, $w\ge n^{1/8}$,
$p=g'(t)$ and $|g'(t_\pm)-p|\le n^{-10\delta}$ with fixed
$0<\delta<1/1000$. Set
\[
 E=n\max_{\pm}\{g(t_\pm)-g(t)-p(t_\pm-t)\},
 \qquad H_0=E+B(n,t_-)+B(n,t_+).
\]
We claim $H_0^2\ge c w$. We can assume $H_0\le\sqrt w$.
Use $l=w/8$, $a_0=nt$ and $b_0=n(g(t)-pt)$ in Lemma~\ref{low:pin}.
For the pairs tested there, the chord slope $(a-i)/n$ is a convex
combination of the two extreme slopes with each coefficient at least
$1/4$. Concatenate the corresponding two chords with one rounded
intermediate site. The mean excess over the tangent of this two-piece
test is at most $C H_0$ by Proposition~\ref{up:sharp} and
\eqref{up:change}, since rounding alters the slopes by $O(1/n)$.
The expected positive part of the optimized excess is bounded by
the same quantity. Its mean is nonnegative by subadditivity.
Thus the expected absolute excess is at most $C' H_0$.
As $H_0\ge c n^\rho$, \eqref{low:price} and Markov's inequality
give the pinning hypothesis with $H=C''H_0$. This proves the claim.

For $q$ in a bounded interval of derivatives and $l\ge l_0$ define
\[
 [t_-(l),t_+(l)]=\{x:|g'(x)-q|\le e^{-l}\},\quad
 U(l)=t_+(l)-t_-(l),\quad
 V(l)=\sup_{l_0\le j\le l}e^{j-l}U(j).
\]
The endpoint derivatives are $q\pm e^{-l}$, and
$c e^{-4l}\le U(l)\le1$ by Theorem~\ref{up:holder}.
For some fixed $L>2$, $\epsilon>0$ we have for large $l$
\begin{equation}\label{low:shrink}
                       U(l)\le(1-\epsilon)V(l-L).
\end{equation}
Otherwise with $u=U(l)$, $\eta=2\epsilon<1/4$, we have
$U(l-L)-u\le\eta u$ and $U(j)\le 2e^{l-L-j}u$ for $l_0\le j\le l-L$.
On either extreme $s=t_\pm(l)$, integration on the outward side gives
\[
 d_s(v)/v\ge c e^{-l+L}\quad(v\ge2\eta u),\qquad
 d_s(v)/v\ge c e^{-j}\quad(v\ge2 U(j)).
\]
Indeed the derivative change has already occurred by the halfway
point in each inequality. The other half of the symmetric difference
has nonnegative tangent remainder. Choose the continuation for $d_s$
to include all the indicated derivative intervals.

Take $n=\lceil e^{2l-L}/u\rceil$, $w=nu$ and $Q=\sqrt w$.
Then $l\le\log n\le7l$ for large $l$, the two extrema qualify for
the preceding claim at their midpoint, and $E\le 2nue^{-l}\le C Q e^{-L/2}$.
For $1\le r\le n$ put $v=R(r,s)^2/r$. Since
\[
 R(r,s)=v/d_s(v),\qquad
 (n/r)^\rho R(r,s)=(nv)^\rho R(r,s)^{1-2\rho},
\]
the last expression is at most $\sqrt{2\eta}\,Q$ for $v\le2\eta u$,
and at most $C(nu)^\rho e^{(l-L)(1-2\rho)}$ for $2\eta u<v\le4u$.
For $v>4u$ put $j=\max(l_0,l-L+\log(4u/v))$.
When the cutoff $l_0$ is inactive, $2U(j)\le v$ and
$R(r,s)\le C e^{l-L}u/v$. The same bound holds at the cutoff:
$v\ge4e^{l-L-l_0}u\ge 2U(l_0)$, $v$ is bounded and
$e^{l-L}u$ is bounded below. Thus the preceding middle bound applies
up to a constant times $(u/v)^{1-3\rho}$. Taking the supremum gives
\[
              H_0/Q\le C(\sqrt\eta+e^{-(1-2\rho)L/2}).
\]
All constants are independent of $L,\epsilon$ once the fixed intervals
are chosen. First choose $\epsilon$ small, then $L$ large. This
contradicts the claim and proves \eqref{low:shrink}.

Now $V(l+1)\le\max(e^{-1}V(l),U(l))$ gives $U(l)\le C e^{-\alpha l}$
for some $\alpha>0$. In particular there are no affine intervals.
Applying the bound with $q=g'(t)$ and $e^{-l}=|g'(t+v)-q|$ for small
differences and integrating proves the theorem.
\end{proof}

\section{The intrinsic scale}\label{low:intrinsic}

We present the directed reductions for \cite[Sections~14--17]{P}.
Write $T_{n,t}=T(0,(n,[nt]))$ with nearest-integer rounding.
By the two power bounds, for some $\xi>0$,
\begin{equation}\label{low:pre}
             c n^{1/6}\le R(n,t)\le B(n,t)\le C n^{1/2-\xi}.
\end{equation}
Indeed insert $c u^P\le d_t(u)\le C u^{5/4}$ into the scale
equation for small $u$, and use monotonicity for bounded lengths.
One may decrease $\xi$ below $1/(4P-2)$.

\begin{theorem}\label{low:natural}
Uniformly on compact interior intervals,
\[
 B(n,t)\asymp R(n,t)\asymp\operatorname{sd} T_{n,t},
 \qquad R(n,t)\ge c n^{1/4}.
\]
For all large $n$ and some $\eta>0$,
\[
            \mathbb P\{T_{n,t}<ng(t)-\eta R(n,t)\}\ge\eta .
\]
For real $s\ge r\ge1$,
$c(s/r)^\rho\le R(s,t)/R(r,t)\le\sqrt{s/r}$, and $g'$ is locally
$1/2$-H\"older.
\end{theorem}

\subsection{Cells and small endpoint changes}

Fix $R(n,t)\le Q\asymp B(n,t)$ and define $w,p_*$ by
\[
 n d_t(w/n)=Q,\qquad
 p_*=\frac{g(t+w/n)-g(t-w/n)}{2w/n}.
\]
Then $R^2\le w\le QR\le Q^2$, by convexity, and
$|p_*-g'(t)|\le Q/w$. Both $w/n$ and $Q/w$ decay by a power
using \eqref{low:pre} and Theorem~\ref{up:holder}.
Use coordinates $(r,x)$ for $(nr,tnr+wx)$ and reduce costs by
subtracting $\ell_*(l,j)=lg(t)+p_*(j-lt)$ and dividing by $Q$.
The reduced shape at $(r,x)$ is $r f(x/r)$, with $f(0)=0$,
$f(\pm1)=1$, $|f(x)|\le |x|$ for $|x|\le1$ and
$f(x)\ge |x|$ outside. These inequalities use both secants and
convexity. In particular $r f(x/r)\ge |x|-2r$.

\begin{lemma}\label{low:cell}
The following estimates hold with constants uniform for the stated
comparisons of $Q,B$.
\begin{enumerate}
\item For a fixed feasible chord $(r,x)$ with $nr\ge1$ and physical
slope in a larger interior compact interval, its reduced cost differs
from its reduced shape by at most
\[
             C v^2\big(\max(r^\rho,\sqrt r)+\sqrt{|x|}\big)
\]
except with probability $C e^{-v}$, $v\ge1$.
\item From an anchor to every lattice point of a square of side
$\theta a$ centered $a$ units directly ahead, $0<a\le1$ fixed,
the reduced costs are at most $C a^\rho v^2$ with the same probability
bound, for small fixed $\theta$ and all sufficiently large $n$.
This holds also into a later anchor.
\item For all crossings of scaled duration between zero and a fixed
$h>0$ from a fixed initial time, starting in $[i,i+1]$ and ending
in $[j,j+1]$, the reduced cost is at least
$c|i-j|-Z_i$ with $\mathbb P(Z_i>v)\le C_h e^{-c_h v^\omega}$,
for a single $Z_i\ge1$ and some $\omega>0$. One may reverse which
end is fixed. For fixed faces $Z_i$ can use just that strip.
Consequently every visit of a bounded-cost crossing between bounded
endpoint windows stays in a tight transverse window.
\end{enumerate}
\end{lemma}
\begin{proof}
The first bound follows from the sharp hypothesis and
\eqref{up:change}, since $\sqrt{w|x|}\le Q\sqrt{|x|}$.
For the second use the dyadic chain of \eqref{up:cap} with the first
bound: at depth $d$ each chord has duration comparable to $a2^{-d}$
and offset $O(\theta a2^{-d})$ before rounding. Test at $v+C(d+1)$
over the $O(4^d)$ chords. Round until the duration in steps reaches
a fixed large constant, keeping both increments feasible by the
interior slope margin. The final points can be reached by prescribed
paths in a bounded number of steps, costing at most $O(1/Q)$ after
reduction since site costs are nonpositive. The shape terms are
summable and so are the errors by
$\sum_{d\ge0}(d+1)^2 2^{-d\rho}<\infty$.

For the third, cover a pair of bands by boundedly many such squares
and extend from an earlier anchor to a later one. Use a fixed added
duration large compared to $1+h$ so all extended feasible chords
have interior slopes (the net physical height change before extending
is at most $hn$). For fixed larger durations the second assertion
follows also by subdivision with a constant depending on $h$.
Subtract the two connector costs to get
$|i-j|-C_h-C_h v^2(1+\sqrt{|i-j|})$. Take $v$ a small multiple of
$(b+|i-j|)^{1/4}$ and sum over $j$ to get the tail for allowance $b$.
Taking the actual largest shortfall for the fixed strip ensures the
claimed measurability. Splitting at a visit and adding the two
oppositely oriented bounds gives tightness.
\end{proof}

Bounded changes of endpoint heights and times on interior compact
slopes change ordinary costs by $O((\log n)^C)$ with probability
$1-O_D(n^{-D})$ over polynomially many pairs of polynomially bounded
length. Here is the directed justification. Test all fixed pairs at
length $s\ge(\log n)^{20}$ with error $O(s^{3/4})$ by
Proposition~\ref{ct:tail}. For nested optimal subpaths from one end
of lengths $s,2s$, the supporting-line remainder at the shorter
slope relative to the longer is $O(s^{-1/4})$ by splitting the
longer chord, also at ratios between two and four. From a compact
interior longer slope the shorter stays in a slightly larger compact
by strict convexity, then their difference is $O(s^{-1/(4P)})$ by
Theorem~\ref{low:power}. The sum over successive halvings is $o(1)$
down to the cutoff. Replace the end segment of polylogarithmic
length by a feasible path to the changed endpoint. Its cost and the
old segment cost are polylogarithmically bounded in magnitude by
\eqref{ct:total}. Repeat from the other end and in both comparisons.
For short lengths the same bound holds directly for feasible pairs.
This proves the claimed rounding rule. Reversing time and height
changes the two charged endpoints only, with maximal effect
$O_D(\log n)$ in polynomial windows outside probability $O(n^{-D})$.

\subsection{A favorable central crossing}

\begin{proposition}\label{low:cheap}
On any sequence with $n\to\infty$ and $B(n,t)\le C_*R(n,t)$ there
are a further subsequence, a fixed positive rational $h$ and $\eta>0$
such that
\[
 \mathbb P\{T_{[hn],t}<[hn]g(t)-\eta R(n,t)\}\ge\eta .
\]
\end{proposition}
\begin{proof}
Suppose all these probabilities tend to zero. Take $Q=R(n,t)$ and
$W=w=Q^2$ (here $W$ without a subscript denotes a width).
For every positive rational duration $h$ pass jointly to subsequential
limits of the epigraphs of the reduced costs between the grid points
on the two time faces $0,[hn]$. Include infinity in the one-point
compactification of $\mathbb R^3$ and use Hausdorff convergence there,
with a Skorokhod representation. Thus each finite limit point is
attained in the limit set, and every finite point of that set is
approximated. By Lemma~\ref{low:cell} the sets define lower semicontinuous
extended costs $C_h$ bounded below on compacts almost surely.
For clarity, the compact lower bounds are tight by the third assertion
of that lemma, and an arbitrarily negative sequence on a compact
would give a full vertical line in the limit by upward closure.
All moments of $C_1(0,y)$ are finite for $|y|\le1$ by the first and
third assertions and approximation by fixed rounded pairs.

Integer translations give simultaneous spatial stationarity in law
in the limit. Reversal gives invariance under $(x,y)\mapsto(-y,-x)$,
since endpoint errors vanish. Successive strips use independent
environments, with grid phases differing by a common translation
$O(1/W)$. Hits of compact sets are positively associated, as are misses.
Indeed distance from each compact set to the epigraph is a monotone
function of the costs, and one can pass continuous monotone functions
of these distances to the limit and then approximate indicators.
Use any compatible metric on the compactification.

\emph{Common supporting line.}
There is a deterministic $|\gamma|\le1$ with
$\mathcal A_h(x,y):=C_h(x,y)-\gamma(y-x)\ge0$ simultaneously.
We recall the argument to specify how endpoints are joined.
List displacement--cost pairs $(y-x,z)$ of finite points of epigraphs
in the supports of the respective laws. A positive finite combination
giving $(0,-b)$, $b>0$, is impossible. Multiply its coefficients by
a large fixed integer and round them down. Each listed crossing can
be realized between arbitrarily small fixed neighborhoods of its
translated endpoints with probability bounded below, allowing an
arbitrarily small fixed error. Attach two connectors of small rational
duration from and to the prescribed rounded points, using
Lemma~\ref{low:cell} with the neighborhood radius chosen afterwards.
The resulting total displacement remains bounded independently of
the multiplier. Correct it with a final strip of fixed integer duration
greater than twice that bound plus two, at bounded cost with positive
probability by the first cell estimate. Round cumulative times and
heights. All added durations are positive on the macroscopic scale,
so feasibility holds for large $n$. Positive association of the
favorable events, or independent time intervals, gives probability
bounded away from zero for the resulting negative central crossing.
This contradicts the assumption at the resulting rational duration.
Thus ratios $z/(y-x)$ at negative displacement are bounded above by
all such ratios at positive displacement. Testing displacements
$\pm h$ at large integral duration $h$, with shape $h$ and fluctuations
$O_{\mathbb P}(\sqrt h)$, shows that the separating interval meets
$[-1,1]$. This proves the assertion.

\emph{Separation of low-cost minimizers.}
At duration one use the corresponding discrete costs
$\mathcal A^n_1$, with physical slope price $p'=p_*+\gamma/Q$.
For ordered separated compact intervals $I,J$ and a compact terminal
interval $Y$, singles allowed, take the two minima
\[
 S_n(I,Y)=\min_{x,y}\{\mathcal A^n_1(x,y)+
 M\operatorname{dist}(x,I)+M\operatorname{dist}(y,Y)+n^{-4}i/Q\},
 \qquad i=Wx,\quad |i|\le n
\]
and $S_n(J,Y)$ with the opposite perturbation, where $M\ge10$.
In scaled units the objective on unit cells with integer indices
$u,v$ is bounded below by $(M-1)(|u|+|v|)-C-Z_u$ by
Lemma~\ref{low:cell}. Thus the minimizing locations are tight and
the minima converge jointly to the respective penalized limit minima.
The same bound and a central comparison give superpolynomially small
expected effect of enlarging the starting interval by any fixed
number of lattice sites, since $n/W$ grows by a power. This follows
by summing the stretched exponential tails and using \eqref{ct:total}
for polynomial moments. The conclusion holds with lags of size at
most $3Q$ in physical units.

When both discrete minima are in $[-d,d]$ and the starts are within
one eighth of the separation of their respective intervals, the
limiting upper probability of an intersection tends to zero as
$d\downarrow0$. Indeed suppose it exceeds a fixed $\epsilon>0$
along a sequence of $d$'s. Use lags from one to two above the physical
difference of the two minima, within $[-3dQ,3dQ]$ for $n$ large at
fixed $d$. The second start strictly prefers its own offer by a
fixed multiple of $Q$, and any winning $A$ prefix must start a fixed
multiple of $W$ below it, by comparison of the offers. At an
intersection the second route has switched, giving the event of
Lemma~\ref{low:switch}. In the new problem allow the enlarged starting
interval with unchanged price functions. The linear terms cancel
on translation, so $e_m\le 2Mm/Q+m n^{-4}$. Integrate the expectation
of the change in the minimum over these $6dQ$ units of lag and sum
over the fixed list in that lemma, with its exception below
$\epsilon/4$. The result is bounded above by
$-c_\epsilon+C_\epsilon d+o(1)$ along the indicated subsequences.
But the enlargement comparison makes the integrated difference $o(1)$.
This is impossible for small $d$.

\emph{Zeros.}
For any fixed compact $Y$, hits by
$\{x:\mathcal A_1(x,y)=0\text{ for some }y\in Y\}$
of two separated compact intervals are independent. In fact zero
penalized minima are exactly those hits. Pass to the limit through
common positive continuity thresholds decreasing to zero. The
penalties and nonnegativity force the optimizing starts into the
required neighborhoods and exclude values bounded away below zero.
Except on the vanishing intersection event the two paths witness
disjoint occurrence of the threshold events on independent sites.
The BK inequality gives one direction and positive association the
other. This use of disjoint occurrence precedes the limit.

The locally finite zero-set and counting argument of
\cite[Sections~15--16]{P} now applies. We detail the steps. If there
is no deterministic zero pair almost surely, each fixed $x$ has a
positive chance of being missed: use lower semicontinuity, a finite
compact cover of $Y$ and positive association of misses. If a fixed
$x$ has positive hit probability, enlarge $Y$ by one on both sides.
Translation invariance gives a uniform positive hit probability at
distinct points tending to $x$. Pairwise independence and closedness
force a hit at $x$ almost surely for the enlarged interval, a contradiction.
Each point then has a compact neighborhood missed with positive
probability. For the number of occupied dyadic subintervals of such
a neighborhood, variance is at most the mean by pairwise independence
(shrink endpoints, which are missed almost surely). Its chance of
being zero bounds the mean from above by the reciprocal of that
chance. The counts increase to the number of points, giving local
finiteness. Reversal gives the same conclusion for the other face.

On the other hand, with probability at least $3/4$ for independent
copies of $\mathcal A_1$ there are $x_0=x_k=0$, $x_1,\ldots,x_{k-1}$
with total cost at most $C\sqrt k$, for each fixed large even $k$.
Cut the central optimizer at consecutive time faces. The first and
third parts of Lemma~\ref{low:cell} bound its total cost and allow
restriction of the positions and individual costs to compact windows
at fixed $k$. The linear correction telescopes, and the chain passes
to the limit by compactness. In this extraction include the
countably many strip errors of Lemma~\ref{low:cell} jointly with
the epigraphs, independently between strips. For each initial
unit cell take the maximum of its error and those of its two
neighbors, plus a constant for rounding the two end cells.
The same stretched exponential estimate holds, and approximation
now gives the lower bound even at cell boundaries. Sum these
bounds before subtracting the telescoping linear correction.
With high probability all such chains
have $\sum|i_j-i_{j-1}|\le C_0 k$ for $i_j=\lfloor x_j\rfloor$.
Indeed the independent-strip errors of Lemma~\ref{low:cell} satisfy
the sequence estimate of \cite[Section~16, counting estimate for
large errors]{P}. For a dyadic bound $D$ on $k+\sum|i_j-i_{j-1}|$,
the probability of $l$ errors above $v$ is bounded by
$(CD/l)^{Cl}\exp(-clv^\omega)$ by listing the times and signed
displacements to the specified sites. Take $l=\lceil D/v^3\rceil$,
sum over dyadic $v$ above a large constant and all dyadic $D\ge k$,
omitting $l>k$. This bounds total error by $C_\epsilon k+\epsilon D$
for the least such $D$ with probability tending to one.
Absorb the variation term into the linear lower bound.

There are only $C_1^k$ lists of these indices. In at least $k/4$
nonoverlapping pairs of consecutive steps both increments are bounded
by $12C_0+1$ and both costs are at most a fixed small $d>0$, for $k$
large. Without a deterministic zero pair, two independent strips
almost surely cannot join two zero steps, by the local finiteness and
no-fixed-point assertions. On three specified closed unit cells the
probability of such a join at costs at most $d$ therefore tends to
zero by compactness. This is uniform over the bounded increments by
stationarity. Taking the probability below $(4C_1)^{-4}$ contradicts
the chain probability by independence and the union bound over lists
and subsets. Hence some pair is a zero almost surely. By translation invariance on rational
shifts and closedness there is a deterministic $v$ with
$\mathcal A_1(x,x+v)=0$ for all $x$ almost surely.

\emph{Contradiction by pinning.}
The Monge property passes to strict endpoint orders by the epigraph
approximation and the compact lower bounds. Thus $D(x,y)=\mathcal
A_1(x,y+v)$ satisfies $D(x,z)\ge D(x,y)+D(y,z)$ on monotone triples,
since $D(y,y)=0$. Choose $b=\pm1/2$ with $|b-v|\ge1/2$ and let
$\sigma_0=\operatorname{sign}(b-v)$. Partition the interval of length
$|b-v|$ into steps of size $s$ and a remainder. Stationarity and
$\mathbb E\mathcal A_1(0,b)<\infty$ yield
$\mathbb E D(x,x+\sigma_0 s)\le Cs$ for small $s>0$.

For small fixed $r>0$ take $N=[(1+2\tau)n]$ with $\tau>0$ small
rational and use Lemma~\ref{low:pin} at length $N$, with $p'$,
$a_0=tN+(v+4\sigma_0 r)W$, $l=rW$ and $b_0=N(g(t)-p't)$.
Take $\delta$ so small that $10\delta<\min(\xi/2,1/6)$.
Condition \eqref{low:pinslope} holds by \eqref{low:pre},
Theorem~\ref{up:holder} and $|p'-g'(t)|\le2/Q$.
Uniformly for the tested pairs,
$\mathbb P(|F_i(a)|\le C_2 r Q)\ge0.95$ for a constant independent
of $r$. To verify this, take any subsequence with converging scaled
endpoints. Their displacement lies in $v+\sigma_0[2r,6r]$.
The preceding expectation bound and Markov's inequality give a
crossing of the middle $n$ steps with endpoints in arbitrarily small
fixed neighborhoods and corrected cost at most $C_3 r$ with limiting
lower probability at least $0.99$. Connect to the prescribed points
by two strips of scaled duration $\tau$ up to rounding, choosing the
neighborhoods after $\tau$. By Lemma~\ref{low:cell} the two costs
are at most $C\tau^\rho$ except with probability $0.01$, including
the additional linear corrections. Choose $\tau$ with $C\tau^\rho\le r$.
For the lower bound, the terminal penalty is $\lambda Q$ per scaled
height unit with $\lambda=N^{-\delta}$, which tends to infinity.
Lemma~\ref{low:cell} confines any competitor below $-rQ$ to a tight
window, and on compact windows such a negative value contradicts
the nonnegative epigraph limit at duration $1+2\tau$.
Now Lemma~\ref{low:pin} gives $16 C_2^2 r^2 W\ge c r W$, impossible
for small $r$. This proves the proposition.
\end{proof}

\subsection{Removal of the supremum}

\begin{proof}[Proof of Theorem~\ref{low:natural}]
Assume $B(s,t)/R(s,t)\to\infty$ and choose a maximizing length
$m\le s$. For $m\le b\le s$,
$B(b,t)=(b/m)^\rho R(m,t)$, and $s/m\to\infty$.
By \eqref{low:pre}, $m\to\infty$ too (the contribution of bounded
$m$ is $O(s^{1/10})$). Let $n=\lceil m\rceil$,
$Q=R(n,t)$ and $W=Q^2$. Then $Q\le B(n,t)\le 2Q$ and
$B(kn,t)=k^\rho B(n,t)$ eventually for every fixed $k\ge1$.
Use Proposition~\ref{low:cheap} on a subsequence, restricting the
favorable central crossing to a fixed transverse window in units $W$
with probability still at least $\eta/2$ by Lemma~\ref{low:cell}.
Bounded rounding changes are negligible as shown above.

Fix a large integer $L$ and put $N=Ln$, $Q_L=B(N,t)$,
$N d_t(w_L/N)=Q_L$. By the scale bounds
\[
 L^\rho Q\le Q_L\le2L^\rho Q,\qquad
 L^\rho W\le w_L\le4L^{2\rho}W,\qquad |p_L-p_*|\le C/Q,
\]
where $p_L$ is the corresponding symmetric secant. For the lower
width bound test $L^\rho W$ in the width equation and use convexity.
Divide a central optimizer at length $kN$ into $k$ strips of length $N$.
Denote its heights relative to the reference line in units of $w_L$
by $x_j$ at the cuts and its segment costs after subtracting the line
of price $p_L$ by $T_j$. For $k$ large and then $n$ large, with
probability at least $1/2$,
\begin{align*}
 \max_j|x_j|&\le C_L k^{2\rho},\\
 |x_j-x_{j-1}|&\le C_1,\quad T_j\ge -C_1Q_L
                         \qquad\text{on at least $k/2$ indices}.
\end{align*}
Here $C_1$ is independent of $L,k$. For the first bound use
Lemma~\ref{low:cell} at length $kN$, with width at most
$(k^\rho Q_L)^2$. The total cost after subtraction is at most
$C\sqrt k Q_L$ with high fixed probability by
Proposition~\ref{up:sharp}. For $i_j=\lfloor x_j\rfloor$,
$T_j/Q_L\ge c|i_j-i_{j-1}|-Z_j(i_{j-1})$, with independent-strip
errors from Lemma~\ref{low:cell}. The counting estimate in the
preceding proof bounds total variation and total errors by $Ck$
with high probability, giving the second bound.

For each strip $j$ and entrance cell $i$ there is an increasing
event $G_{ji}$ in the rewards, of probability at least $b_L>0$,
on which every pair starting in that cell with displacement at most
$C_1$ in absolute transverse units has a crossing at cost at most
$-(C_1+2)Q_L$ after subtraction. The event uses only that strip and
a window of width $C'_L w_L$ along the line through the cell center.
To verify this, work first in the units $n,Q,W$. Both endpoint windows
have offsets bounded by $C L^{2\rho}$. Reserve durations
$A L^{2\rho}$ at each end, with $A$ a large constant. Repeat the
favorable central crossing down the middle, rounding cumulative
heights and absorbing a bounded remainder into the last reserved
duration. This saves at least $c_h L Q$ with probability bounded below
at fixed $L$. Cover either outer window by $O(1+L^{2\rho})$ cells.
Join each cell to its own anchor one unit inside using
Lemma~\ref{low:cell}, then to the central line by a chord with scaled
slope at most $1/2$ in modulus. Each requirement has probability at
least $1/2$ for cost at most $C_A(L^{2\rho}+\sqrt{L^{2\rho}})Q$ after
the original subtraction. For fixed $L$ all these paths may be confined
to a sufficiently large window with probability at least $1/4$ per
requirement by the same lemma. Positive association gives the joint
lower bound. The change of price costs at most $C L^{2\rho}Q$, so
$2\rho<1$ proves the assertion for sufficiently large fixed $L$.

Sum $\mathbf 1_{G_{ji}}/\mathbb P(G_{ji})-1$ over strips and
$|i|\le C_L k^{2\rho}+2$ to form $X$. Bounded overlap in each strip
gives $\mathbb E X^2\le C_L' k^{1+2\rho}$. Conditioning on one event
can be coupled to increase rewards coordinatewise, leaving all exterior
sites fixed, by successive conditional quantiles. In fact the next
coordinate has density relative to its unconditioned law proportional
to a nondecreasing conditional success probability. Whenever an old
step from that cell satisfies the two bounds above, the new segment
improves it by at least $2Q_L$ between the very same endpoints.
Summing these expected improvements and applying Cauchy--Schwarz,
\[
 c k Q_L\le-\operatorname{Cov}(T_{kN,t},X)
 \le C_L k^{1/2+\rho}\operatorname{sd}T_{kN,t}
 \le C_L' k^{1/2+2\rho}Q_L,
\]
a contradiction for arbitrarily large fixed $k$.
Thus $B\asymp R$.

By a diagonal argument in Proposition~\ref{low:cheap}, a finite list of
rational durations and one $\eta>0$ suffice uniformly at large lengths:
otherwise take successive failures for the first $j$ rationals at level
$1/j$. To achieve the saving at prescribed length $N$, take
$n=\lfloor N/M\rfloor$ with a sufficiently large fixed integer $M$.
Repeat a successful duration $\lfloor N/[hn]\rfloor$ times with
cumulative height rounding. Each piece can save at least $\eta Q/2$
with probability at least $\eta/2$. The remainder has cost over shape
at most $C\sqrt{1+h}\,Q$ with probability at least $1/2$ by the sharp
upper bound and the time comparison. For very short remainders use
nonpositivity, and otherwise use \eqref{up:change} for rounded slopes.
The finitely many rounding errors in shape are bounded. Independence
and $R(N,t)\le\sqrt{2M}Q$ give the uniform negative trial.
Since $\mathbb E T_{N,t}\ge Ng(t)-O(1)$, this gives the standard
deviation lower bound. For bounded lengths nondegeneracy follows
already from the independent final reward.

The growth comparison follows from $B\asymp R$ and \eqref{up:change}.
Repeating the tube covariance argument of Theorem~\ref{up:holder}
with $Q=R$ and width $R^2$, using Lemma~\ref{low:cell}, gives
$n\le C R^4$. Rounding extends the result to real lengths. Taking
$s=u/d_t(u)^2$ gives $R(s,t)=u/d_t(u)$ and hence
$d_t(u)\le C u^{3/2}$. Comparing the secants at the two endpoints
gives the claimed modulus of the derivative.
\end{proof}
\section{Curvature measure and path estimates}\label{sp:section}

Using Theorem~\ref{turn:conclusion} we verify the analogues of the estimates
in \cite[Sections 18--19]{P}. Fix a compact interval of slopes
$\theta$ inside $(0,1)$, enlarged slightly whenever necessary.
Write $Q_s=R(s,\theta)$, $W_s=Q_s^2$, $u_s=W_s/s$, $p=g'(\theta)$,
$P(l,j)=j-\theta l$, and $e(v)=g(\theta+v)-g(\theta)-pv$.
The reduced cost $A(\pi)$ is the cost of a path minus
$\ell_\theta(l,j)=lg(\theta)+pP(l,j)$ on its displacement $(l,j)$.
A free terminal height with linear price gives
\[
 F_{N,p}(i)=\min_j\{T((0,i),(N,j))-p(j-i)\},\quad
 h(p)=\min_t(g(t)-pt),\qquad X_N=F_{N,p}(0)-Nh(p).
\]
Thus $X_N$ is the minimum reduced cost starting from the origin.
Every minimum here is over a finite nonempty set.

\begin{lemma}\label{sp:doubling}
The measure $d g'$ gives comparable mass to adjacent equal
intervals on every interior compact. There are $1<p_0\le p_1<\infty$,
$0<\beta_0\le\beta_1<1/2$ and $u_0>0$ such that
\begin{align}
 e(\pm u)&\asymp d_\theta(u)\asymp u
       (g'(\theta+u)-g'(\theta-u)),\label{sp:both}\\
 c(v/u)^{p_0}&\le d_\theta(v)/d_\theta(u)\le C(v/u)^{p_1}
             &&(0<u\le v\le u_0),\label{sp:power}\\
 c(s/r)^{\beta_0}&\le Q_s/Q_r\le C(s/r)^{\beta_1}
             &&(1\le r\le s).\label{sp:time}
\end{align}
\end{lemma}
\begin{proof}
First $\mathbb E X_N\ge0$. Concatenate the minimizing choices in
independent successive strips, translating each new origin to the
previous terminal height. If the mean were negative the law of large
numbers would contradict the simultaneous lower bound $-o(kN)$
for all reduced costs of duration $kN$ from zero, by
Proposition~\ref{ct:tail} and the union bound over $kN+1$ ends.
A central trial gives $\mathbb E(X_N)_+\le C Q_N$.

Given small $u>0$ put $e_+=e(u)$, $N=\lceil\delta^2 u/e_+^2\rceil$,
$H=\sqrt{Nu}$ and $\theta'=\theta+u/2$, where $\delta>0$ is fixed
and small. Both $N,H$ diverge uniformly by differentiability,
and $e_+>0$ by Theorem~\ref{low:power}. Since
$Nd_{\theta'}(u/2)\le Ne_+/2\le\delta H$ for small $u$,
$R(N,\theta')\ge H/\sqrt2$. By Theorem~\ref{low:natural} a
crossing at $\theta'$ has cost after subtraction at $\theta$
at most $Ne(u/2)-c H+O(1)\le-c'H$ with probability at least $c'$.
Thus $Q_N\ge c'' H$ by the two mean inequalities.
Testing $\sqrt a H$ in the scale equation at $\theta$ for a fixed
small $a>0$ gives $e(-au)\le 2\sqrt a H/N\le C e(u)$.
Bound the left side below by $(au/2)$ times the measure on
$[\theta-au/2,\theta]$ and the right side above by $C u$ times
that on $[\theta,\theta+u]$. Move the common endpoint left in
steps of $au/2$. After a bounded number of steps this controls
the full left interval, since the right-hand interval at each
step lies in the union already controlled. Reverse the argument.
Larger lengths follow by compactness and strict convexity.

Integrating the derivative on half intervals yields \eqref{sp:both}.
The mass in a doubled interval increases by factors bounded and
bounded away from one. Iteration gives \eqref{sp:power}.
Substituting $u_s/u_r=(Q_s/Q_r)^2r/s$ and
$d_\theta(u_s)/d_\theta(u_r)=rQ_s/(sQ_r)$ gives
\eqref{sp:time}, with exponents $(p_i-1)/(2p_i-1)$ at large scales.
We can also use $\beta_0=1/10$ if the calculated lower exponent
is smaller, by Theorem~\ref{low:natural}.
\end{proof}

\begin{proposition}\label{sp:walk}
For a fixed box of sides $m,W_m$ in time and $P$ coordinates and
$v\ge1$, except with probability $Ce^{-cv}$, every directed path
from that box, of arbitrary duration $l$, satisfies
\[
 A(\pi)\ge c|P(l,j)|/Q_m-C(v+l/m)Q_m.
\]
The same assertion holds for paths ending there.
\end{proposition}
\begin{proof}
Use scaled coordinates $m,W_m$ and cost unit $Q_m$. Take a fixed
large $D$ and $a=D^{4/5}$. From any fixed unit square all pieces
with duration at most one and transverse displacement of modulus
at most $D+1$ cost at least $-a/2$ in reduced units. Those of
absolute displacement at least $D$ in this range cost at least
$20a$. These assertions hold with failure probability at most
$C\exp(-c D^\omega)$ for some $\omega>0$, for $m$ sufficiently
large depending on $D$. Indeed extend the two endpoint cells by
anchors two time units earlier and later. Use sufficiently small
fixed subcells and the first two parts of Lemma~\ref{low:cell}
with parameter $D^{1/10}$, on $O(D)$ pairs. Changing from symmetric
secant to tangent adds at most a constant on each connector since
$|p-p_*|W_m\le Q_m$. On the anchor chord retain the full deterministic
shape relative to the tangent. It is nonnegative and at least
$cD^{p_0}$ in the second case by \eqref{sp:power}. The error
$O(D^{1/5}(1+\sqrt D))$ is $o(a)$.

Stop successively at duration one, transverse displacement of modulus
at least $D$, cost at most $-a$, or the endpoint. Take integer $m$.
Except for an unbounded last reward a piece costs at least $-2a$.
Call it bad if it costs at most $-a$ or is a transverse exit costing
less than $10a$. Give a bad piece an integer charge
$h=1+\lfloor(-A(\pi_{\rm piece})/Q_m-2a)_+/a\rfloor$.
Its cost is at least $-(h+2)a$. Good pieces have charge zero.
From a specified unit starting square the probability of a possible
bad piece of charge at least $h$ is at most
$\exp(-c D^{\omega'}h)$, with some $\omega'>0$. For $h=1$
use the preceding crossing bound, dropping earlier stopping tests.
For $h\ge2$ the last paying site must have reward at least
$c h a Q_m$, since before that step the piece had cost above
$-a$ and the one-step tangent term is bounded. Use the increasing
event that some such site exists in the region of the piece.
There are at most $C D m^3$ choices and $Q_m\ge c m^{1/4}$.
The exponential moment gives the bound after increasing the
threshold for $m$. This treats the unbounded overshoot explicitly.

For $j_*$ pieces there are at most $(CD)^{j_*}$ lists of starting
squares and at most $2^{j_*+b}$ lists of charges totaling $b$.
The events just described have disjoint certificates in paying
sites, so use the product inequality as in Proposition~\ref{up:rough}.
The sum for $b>(j_*+v)/100$ is at most $C e^{-cv}$.
Otherwise at least $j_*-b-l/m-1$ pieces are good transverse exits.
Summing their gains and the other costs gives a lower bound
$c a j_*-C a(v+l/m)$, which suffices since the total transverse
displacement is at most $(D+1)j_*$ in scaled units.
For prescribed ends stop in reverse order. The cost of a reversed
piece pays the departure sites. For the first square test this
differs by at most two endpoint rewards whose maximum over the
region is at most $aQ_m/20$ with the same exceptional bound.
Use slightly stronger constants in the original test. The large
overshoot certificate is now the final charged departure site.
Rounding $m$ up and replacing bounded $m$ by a fixed larger scale
only changes the constants, by \eqref{sp:time}.
\end{proof}

Two useful consequences are the following. In a box of sides
$km,DkW_m$, every path contained there costs at least
$c\,\operatorname{span}(P)/Q_m-CvkQ_m$ except with probability
$C(1+D)k^2e^{-cvk}$, for $D,k,v\ge1$. Cover by the starting
boxes above, and cut at the two extreme offsets. From a fixed
interval of width $W_s$ to time $s$, apply the proposition at
$m=s/k$ with parameter $k$, $1\le k\le s$. By
\eqref{sp:time} at most $C(1+k)$ boxes are needed. This gives
\begin{equation}\label{sp:fast}
 A(\pi)\ge c|P|/Q_{s/k}-C k Q_{s/k}
 \quad\text{except with probability } C e^{-ck}.
\end{equation}

In particular $\mathbb E|X_s|^j\le C_j Q_s^j$ by
Proposition~\ref{sp:walk} and a central trial. Its variance is
at least $cQ_s^2$ by the negative trial of Theorem~\ref{low:natural}
and nonnegative mean. In fact $\mathbb E X_s\ge cQ_s$ at large $s$.
Otherwise on a subsequence concatenate $k$ independent greedy
crossings as above. For fixed $k$ their sum minus $X_{ks}$ is
nonnegative with expectation $o(Q_s)$. Dividing by $Q_s$ gives
convergence to zero in second mean by the fourth moment bound.
This would imply $ck\le Ck^{2\beta_1}$ for every $k$, a contradiction.

\subsection{The cost in a window and spatial increments}

Write $K(l,z)=l e(z/l)$ on feasible chords of duration $l$ and
offset $z$. Use $+\infty$ for an infeasible connection.
Write $Y$ for height relative to a fixed line of slope $\theta$.
A uniform stretched exponential bound means a tail bounded at
$v\ge1$ by $C\exp(-cv^\omega)$ for fixed positive $c,C,\omega$.

\begin{lemma}\label{sp:window}
Fix $\epsilon>0$. In a time interval of length $8s$, simultaneously
for all feasible pairs $x,y$ at time distance $s\le l\le 4s$, with
$z=Y(y)-Y(x)$ and $|z|/l\le u_*$ sufficiently small,
\[
 |T(x,y)-\ell_\theta(y-x)-K(l,z)|
 \le \epsilon K(l,z)+
 C_\epsilon Q_s\big(Z+\log(2+(|Y(x)|+|Y(y)|)/W_s)\big)^{C_\epsilon}
\]
with $Z$ having a uniform stretched exponential bound. The lower
estimate on $T$ is valid for all feasible slopes.
\end{lemma}
\begin{proof}
For $B\ge1$ put $E_s(B)=s d_\theta(Bu_s)$. It is between
$cB^{p_0}Q_s$ and $CB^{p_1}Q_s$ for $Bu_s\le u_0$. At
$|z|\le BW_s$, $K(l,z)$ changes by at most $Ca E_s(B)$ under
changes of at most $as,aBW_s$ in its arguments, for $a<1/10$
and $Bu_s$ sufficiently small. This follows by bounding the
derivative of $e$ by its secants on twice the interval, and using
Lemma~\ref{sp:doubling}. If $|z|\ge BW_s/2$ the original value
is at least $cE_s(B)$.

Group by $i=\lfloor Y(x)/W_s\rfloor$ and the least dyadic $B\ge1$
containing the offset in $[-BW_s,BW_s]$. For large $s$ and small
$u_*$ the preceding estimates apply. Cover the possibilities by
$O_a((1+B)^2)$ cell pairs of side $\theta_0 a$ in $s,W_s$ units,
where $\theta_0$ is a small constant. Use anchors before the first
cell and after the second for the lower bound, and anchors after
the first cell and before the second for the upper bound, at time
distance $as$ from the respective centers. The meeting chords are
feasible and interior for large $s$. The two connector costs above
their tangent terms are bounded by $C_a v^2 Q_s$ by
Lemma~\ref{low:cell}, the anchor chord error by
$C_a v^2(1+\sqrt B)Q_s$, except with probability $Ce^{-v}$.
Shape rounding contributes $O(1)$. Choose $a$ small in terms of
$\epsilon$ and take $v=v_0+C_0\log(2+|i|+B)$. Summing the
probabilities and absorbing the factor $\sqrt B$ using $p_0>1$
proves the near-direction assertion. For $|z|/l>u_*$ the shape
excess is at least $cs$ by strict convexity. Use
Proposition~\ref{ct:tail} at individual endpoints. The probability
of a downward deviation larger than $\epsilon cs+b Q_s$ is bounded
by $C_\epsilon\exp(-c_\epsilon(s+b Q_s))$ by taking a sufficiently
small constant times $s+b Q_s$ in the tail bound. There are
polynomially many pairs per initial band. Sum with
$b=v_0+C_0\log(2+|i|)$. Bounded $s$ follows directly by
\eqref{ct:total}.
\end{proof}

\begin{proposition}\label{sp:profiles}
For a minimizer from zero to $(N,[N\theta])$, or from zero with
terminal cost $-p j$, the largest absolute offset between times
$s$ and $\min(2s,N)$ divided by $W_s$ has a uniform stretched
exponential bound, for $1\le s\le N$. Also
\[
 \frac{|F_{N,p}(i)-N h(p)|}{Q_N},\qquad
 \frac{|F_{N,p}(i)-F_{N,p}(j)|}{\sqrt{|i-j|}}\quad(i\ne j)
\]
have uniform stretched exponential bounds.
\end{proposition}
\begin{proof}
The first profile bound follows by Proposition~\ref{sp:walk} and
a central trial. Applied in all offset bands of width $W_N$ with
parameter $v+C\log(2+|\text{band index}|)$, that proposition cuts
a path at any visit and bounds the largest offset on the full
path in units of $W_N$, with a stretched exponential tail. Indeed
the two linear losses in displacement dominate the logarithmic
error and the trial bounds the total cost above.

We give the localization argument of \cite[Proposition 19.3]{P}
in these coordinates. First, outside probability $Ce^{-cr^\omega}$
all prefix slopes at lengths at least $r$ are within any fixed
tolerance of $\theta$. Impose the ordinary estimates with error
$O(l^{3/4})$ for lengths up to $8l$ in the box of size $10l$
about zero at all dyadic scales $l\ge r/4$. The terminal slope
for the free optimizer has tangent deficit $O(N^{-1/4})$ per step
by comparison with a central trial, hence is interior. For successive
prefix lengths in ratio between two and four the shorter slope has
deficit $O(l^{-1/4})$ relative to the longer slope, by splitting the
longer chord. When a specified prefix already exceeds half the
duration, split the full path there. Its length fraction exceeds
one half and the remainder's tangent deficit is nonnegative,
so the same bound applies. Theorem~\ref{low:power} and strict convexity bound
the changes by $O(l^{-1/(4P)})$, summably small over the scales.
This proves the assertion by a first exit from a larger interior
interval. At a fixed endpoint the full slope is already prescribed.

Next $u_{l'}/u_l\le\gamma<1$ if $l'\ge2l$ at large $l$.
Indeed $d_\theta(u_{l'})/d_\theta(u_l)\le1/\sqrt2$ by the time
comparison for $R$, and $d_\theta'$ up to $u_l$ is bounded by
$C d_\theta(u_l)/u_l$ by \eqref{sp:power}.
Choose $\lambda>1$ with $\lambda\gamma<1$. For $s<N/4$ suppose
there is a visit with absolute offset exceeding $B W_s$ in the
indicated window. Starting at that time, double until the last
step, choosing the final ratio in $[2,4]$ to end at $N$. At time
$l_j$ with $j$ starting at zero let the absolute offset be $d_j$.
Take the last $j$ with $d_j>(B/2)\lambda^j W_{l_j}$.
The terminal case and $s\ge N/4$ follow from the full-path estimate.
Otherwise choose $b=2^i B\lambda^j/2$, $i\ge0$, such that
$bW_l<d_j\le2bW_l$, $l=l_j$. When $bu_l$ exceeds a fixed small
constant use the preceding angular assertion at lengths at least
$cb$ (feasibility gives $l\ge bW_l$). Otherwise the next chord
from zero has slope within $\gamma\lambda b u_l$ of $\theta$.
The two successive pieces thus have slopes differing by at least
$(1-\gamma\lambda)bu_l$, each within $Cbu_l$ of $\theta$.
By integration against $d g'$ their summed shapes exceed the
overall shape by at least $c E_l(b)$. In fact the Jensen difference
divided by total duration is the integral of a triangular function
of height at least $cbu_l$ on the middle third of the interval
between the two slopes. Doubling compares its measure there to
that on $[\theta-bu_l,\theta+bu_l]$.

The two pieces attain the overall optimum, so Lemma~\ref{sp:window}
with small fixed $\epsilon$ forces $Z\ge c b^\omega$ on at least
one of a bounded number of windows for each $i,j$, since
$2^js\le l\le 2^{j+1}s$ and all three shape excesses are at most
$C E_l(b)$. Sum over $i,j$ to prove the offset bound.

Finally let $w=|i-j|\ge1$. For $w\ge W_N$ use the two individual
profile bounds. Otherwise take integer $s\le N$ with $W_s\asymp w$,
using the time comparison. If necessary increase $s$ to the first
such scale with $u_s$ sufficiently small, at a fixed cost in the
constants, or use the individual estimates for bounded $N$.
For parameter $v\ge1$, if $v u_s$ is small, both optimizing paths
at time $s$ have offset at most $C vW_s$ from both reference lines
except with stretched exponential error. Join either start to
either hit, retaining the suffix. All four costs after tangent
subtraction are bounded by $C v^C Q_s$ in absolute value by
Lemma~\ref{sp:window} and \eqref{sp:power}. The linear terms
cancel in the price comparison. If $v u_s$ is larger, then
$s\le C v^C$ by \eqref{sp:time}. Use instead time
$\min(N,\lceil C_1 v^{C_2}\rceil)$ with $C_1,C_2$ sufficiently
large. At the enlarged time the same construction applies since
$u_l\le C l^{2\beta_1-1}$ and the start spacing did not increase.
The cost bound grows by only a power of $v$. If the time was
capped by $N$, use the individual estimates and $Q_N\le C v^C$.
A change of tail exponent proves the increment claim.
Linear interpolation and summing the dyadic increment bounds gives
the same tail for the $\alpha$-H\"older seminorm on an interval of
length $w$, multiplied by $w^{\alpha-1/2}$, for every $\alpha<1/2$.
\end{proof}
\section{Disjoint crossings and fractional covers}\label{k:many}

Using the estimates in Section~\ref{sp:section} we adapt
\cite[Sections~20--21]{P}.
All times are integer, all paths directed. A crossing pays for every
site except the first. A disjointness assertion about \emph{paying}
sites hence permits coincident starts. We specify vertex-disjointness
when even that coincidence is excluded. Consecutive pieces use
disjoint paying sites. Write $Y(x)$ for the height of $x$ relative to
a reference line of slope $\theta$, and $P(z)$ for the transverse
increment of a displacement $z$ as in Section~\ref{sp:section}.

\begin{lemma}\label{k:positive}
For some $\delta,\lambda,\eta_0,b>0$, every large $l$, either
$l'=l,l+1$ and every initial interval of length $\delta W_l$,
\begin{equation}\label{k:pos}
 \mathbb E\sup_\pi
  \exp\left(-\lambda\frac{A(\pi)}{Q_l}
             +\lambda\eta_0\frac{|P(z)|}{W_l}\right)\le e^{-b},
\end{equation}
where $\pi$ crosses from the interval through $l'$ steps to any
endpoint, with displacement $z$. The empty supremum is zero.
\end{lemma}
\begin{proof}
With $\eta_0=0$ the infimum of $A(\pi)/Q_l$ from one start has
mean bounded below by a positive constant, by the positive mean
estimate following \eqref{sp:fast}. Minimizing over the interval
lowers this mean by at most $C\sqrt{\delta}$: for $d$ integer
steps of initial height the expected maximal profile increment
is at most $C\sqrt d$ by Proposition~\ref{sp:profiles}.
Indeed round $d$ up to a power of two. At dyadic level $j$ the
$L^1$ norm of the maximum increment is at most the fourth root of
the sum of fourth moments, at most $C\sqrt d\,2^{-j/4}$.
Choose $\delta$ small. By Proposition~\ref{sp:walk} the infimum of
$A(\pi)/Q_l-\eta_0 |P(z)|/W_l$ has a uniform exponential lower
tail for $\eta_0$ small. The same bound on every path, retaining
a positive coefficient of $|P(z)|/W_l$, and the bounded second
moment of the one-start minimum give a bounded first moment of
$|P(z)|/W_l$ at the new optimizer. Its mean cost after the additional
subtraction therefore stays positive. Its positive part still has
bounded second moment. Taylor's inequality
$e^{-\lambda x}\le 1-\lambda x+\lambda^2 x^2 e^{\lambda(-x)_+}/2$
now gives the result.
\end{proof}

For deterministic path families and nonnegative functions $f_i(\pi)$
nonincreasing in the cost of each fixed path we will use
\begin{equation}\label{k:prod}
 \mathbb E\sup_{\pi_1,\ldots,\pi_k\ {\rm disjoint\ in\ paying\ sites}}
 \prod_i f_i(\pi_i)
 \le \prod_i\mathbb E\sup_{\pi_i} f_i(\pi_i).
\end{equation}
Write the product as the integral of the indicators $f_i(\pi_i)>u_i$
over the positive orthant, move the supremum inside and use BK with
the indicated site certificates, as in Lemma~\ref{ct:one}. We only
need finite directed strips with finitely many starts.

\begin{theorem}\label{k:crowd}
For $k_0\le k\le\epsilon s$, from an interval of length $W_s$
on the initial face of a strip of duration $s$,
\begin{equation}\label{k:sum}
 \mathbb P\left\{\begin{array}{c}
 k\text{ vertex-disjoint crossings exist with}\\
 \sum_i A(\pi_i)\le c k^2 Q_{s/k}
 \end{array}\right\}\le e^{-c k^2}
\end{equation}
for fixed $c,\epsilon>0$ and sufficiently large $k_0$.
\end{theorem}
\begin{proof}
Cut into $m=\lfloor \tau k\rfloor$ intervals of lengths $l,l+1$,
where $l=\lfloor s/m\rfloor$ and $\tau>0$ will be small. Choose
$\epsilon$ small enough for Lemma~\ref{k:positive}. The heights remain
strictly ordered at all cuts because the two allowed steps cannot
reverse the order without a common vertex. Take the reference line
through the center of the initial interval. Let $h_{ij}$ be the
floor of $Y/(\delta W_l)$ on path $i$ at cut $j$,
$0\le j\le m$, and $V=\sum_{i,j\ge1}|h_{ij}-h_{i,j-1}|$.
Then $|h_{i0}|\le C_\delta m$ by Theorem~\ref{low:natural}.
For each recorded array all initial cells are fixed. Dropping the
terminal restrictions and applying \eqref{k:prod} to the $km$ pieces
bounds the expected supremum of products in \eqref{k:pos} by
$e^{-bkm}$. The actual product is at least
$\exp(-\lambda\sum_i A(\pi_i)/Q_l+a(V-km))$ with $a=\lambda\eta_0\delta$.
Decrease $\delta$ so $a<b/4$. Thus for total cost at most
$bkm Q_l/(4\lambda)$ the probability for this array is bounded by
\begin{equation}\label{k:array}
                         e^{-bkm/2-a V}.
\end{equation}

For $V>Bkm$, sum over unrestricted increments with weight
$e^{-a V/2}$. The resulting factor is
$(C_\delta m)^k(\sum_{j\in\mathbb Z} e^{-a|j|/2})^{km}$, absorbed
by $e^{-a Bkm/2}$ for $B$ sufficiently large. Otherwise each ordered
column has sum of absolute values at most $H=(C_\delta+B)km$.
Its negative and positive entries specify two integer partitions,
so at $u=H^{-1/2}$ the number of choices is at most
\[
 e^{uH}\prod_{j\ge1}(1-e^{-uj})^{-2}
 \le\exp\left(uH+2\sum_{j\ge1}1/(uj^2)\right).
\]
The logarithm of the number of arrays is at most
$C_{\delta,B}(m+1)\sqrt{km}\le bkm/4$ by choosing $\tau$ small
and then $k_0$ large. Sum \eqref{k:array}, using $m\asymp k$
and $l\ge s/k$.
\end{proof}

\subsection{A cover and a variation estimate}\label{k:cover}
A fractional cover assigns nonnegative masses to vertices, with mass
at least one on each required crossing.

\begin{lemma}\label{k:dual}
In a deterministic subgraph with specified starts, if there are no
$k$ vertex-disjoint crossings of total reduced cost at most $kH$,
then the crossings with individual cost at most $H$ admit a
fractional cover of mass less than $k$.
\end{lemma}
\begin{proof}
Otherwise linear programming duality gives a fractional packing
of value $k$ after rescaling. Split each vertex into an entrance and
exit with capacity one, attach a source to the allowed starts and
the ends to a sink, and assign the reduced costs to directed steps.
The packing gives a flow of value $k$ and cost at most $kH$.
Fractional arcs have an undirected cycle by integer divergence.
Perturb on the cycle in the nonincreasing-cost direction until
another arc is integral, respecting integer capacities. Iteration
gives an integral flow, and time order eliminates directed cycles
regardless of the signs of the costs.
\end{proof}

\begin{corollary}\label{k:mass}
On a strip of length $s$ with allowed starts in a fixed interval of
length $H W_s$, $H\ge1$, let $M$ be the minimum cover mass for
crossings of cost at most $H Q_s$ in a fixed subgraph. Then
$\mathbb E M^d\le C_d(1+H)^{3d}$ for each $d\ge1$.
\end{corollary}
\begin{proof}
First use an interval of length $W_s$. If $M\ge k$ with
$C(1+H)^2\le k\le\epsilon s$, then Lemma~\ref{k:dual} implies the
event of Theorem~\ref{k:crowd}, since $H Q_s\le c k Q_{s/k}$
by Theorem~\ref{low:natural}. Covering all starts costs at most
$1+W_s<\epsilon s$ for large $s$ by \eqref{sp:time}.
This proves the moment bound with exponent $2d$ for one interval.
Sum covers over at most $2+H$ intervals and use the triangle inequality.
\end{proof}

\begin{lemma}\label{k:variation}
For $m$ large let $l=\lfloor s/m\rfloor\ge2$. Prescribe $m$ durations
$l_j\in[s/(2m),2s/m]$ summing to $s$. For a crossing write $\pi_j$
for the pieces and $h_j=\lfloor Y(z_j)/W_l\rfloor$ at successive cuts
$z_0,\ldots,z_m$. Outside probability $C e^{-cm}$, every crossing with
$|Y(z_0)|\le m^{1/4} W_s$ and $A(\pi)\le m^{1/4}Q_s$ satisfies
\begin{equation}\label{k:var}
 \sum_{j=1}^m\big(|h_j-h_{j-1}|+(-A(\pi_j))_+/Q_l\big)\le B_0 m.
\end{equation}
The test may be restricted to any deterministic subgraph and then
uses only its rewards.
\end{lemma}
\begin{proof}
Put $V_j=-A(\pi_j)/Q_l+b|Y(z_j)-Y(z_{j-1})|/W_l$ for small $b>0$.
Proposition~\ref{sp:walk} bounds the exponential moment of the supremum
of $(V_j)_+$ from each fixed initial cell uniformly at some small
positive parameter. For a fixed array of cells the successive strips
are independent. The sum of these positive parts dominates the
negative-cost sum in \eqref{k:var}, and is also at least
$b(V-m)-Cm^{3/4}$, where $V$ is the total variation of the indices,
since $Q_s/Q_l\le C\sqrt m$. Thus the probability of a violation for
the fixed array is at most $\exp(Cm-cB_0m-c V)$ by exponential Markov.
Sum over $O(m^2)$ initial cells and all increments with the factor
$e^{-c V}$, and take $B_0$ large. The restricted assertion follows by
extending the environment independently.
\end{proof}
In particular, for a fixed sufficiently large $B$ at least half
the pieces satisfy
\begin{equation}\label{k:typ}
 |Y(z_j)-Y(z_{j-1})|\le B W_l,\qquad A(\pi_j)\ge -B Q_l .
\end{equation}

\section{Localization of nearly optimal directed paths}\label{a:sec}

Write $Q=Q_n$, $W=W_n$ and $S_i(\pi)$ for the single height of a
crossing $\pi$ at time $i$. For $D\ge1$ allow any deterministic
endpoint pair prices $f(a,b)$, possibly infinite, between the faces
of the strip of length $n$ in the windows $|Y(a)|,|Y(b)|\le DW$.
Assume a finite optimum. Write
\begin{equation}\label{a:problem}
 U=\min_{a,b,\pi:a\to b}(f(a,b)+A(\pi)),\quad
 \mathcal P_\epsilon=\{\pi:f(a,b)+A(\pi)\le U+\epsilon Q\}.
\end{equation}
We call the excess above the minimum the slack.

\begin{theorem}\label{a:main}
Uniformly over these prices for $0\le\epsilon\le1$,
\begin{equation}\label{a:small}
 \sup_{x\in\mathbb R}\mathbb P(U\in[x,x+\epsilon Q])
                         \le C(\epsilon+n^{-1})^c.
\end{equation}
For fixed $0<u<v<1$, outside probability $C(\epsilon+n^{-1})^c$,
every pair in $\mathcal P_\epsilon$ shares a paying site between
$un$ and $vn$ and satisfies
\begin{equation}\label{a:diam}
     |S_i(\pi)-S_i(\pi')|\le C(\epsilon+n^{-1})^c W
                            \qquad(un\le i\le vn).
\end{equation}
The constants may depend on $D$ and the slab.
\end{theorem}

\begin{lemma}\label{a:control}
For $H\ge1$ consider every path between sites in the time interval
$[0,n]$ with
\begin{equation}\label{a:basic}
 |Y(a)|,|Y(b)|\le HW,\qquad A(\pi)\le H Q.
\end{equation}
For $2\le M\le n$ outside probability $C e^{-cH}$ their offsets are
bounded by $CHW$, every subpath has reduced cost at most $CHQ$,
and visits at times differing by at most $2n/M$ satisfy
\begin{equation}\label{a:mod}
                    |Y(z)-Y(z')|\le CH M^{-\rho} W .
\end{equation}
\end{lemma}
\begin{proof}
Apply Proposition~\ref{sp:walk} at scale $n$ from the initial and to
the final windows with $O(H)$ boxes and parameter $H$. At any
intermediate site the two costs are each at least
$c|Y(z)|/Q-CHQ$. Add them for the position bound and subtract
the outer costs for the subpath bound. Cover the resulting region
by polynomially many boxes in $M,H$ at scale $s=n/M$, using
\eqref{sp:time}. Apply Proposition~\ref{sp:walk} with parameter
$C_1(H+\log M)$, giving
$|Y(z)-Y(z')|\le CH Q Q_s+C(H+\log M)W_s$.
Use Theorem~\ref{low:natural}.
\end{proof}

\subsection{Sparse changes on independent boxes}\label{a:sparse}
Choose $0<\eta<1/2$ so $2\beta_1\le1-\eta$ in \eqref{sp:time}, and
let $\gamma=\eta/10$. Then
\begin{equation}\label{a:ratio}
 W_s/W_l\le C(s/l)^{1-\eta}\quad(s\ge l\ge1).
\end{equation}

\begin{lemma}\label{a:box}
For $B$ in \eqref{k:typ} there are constants $L_0>B+3,p_*>0$ such
that for large $l$ and $l/2\le l'\le 3l$ the following holds with
probability at least $p_*$. Every pair on the end faces of a duration
$l'$ strip with offsets at most $(B+2)W_l$ admits a crossing with
offsets at most $L_0W_l$ and cost at most $-(B+1)Q_l$.
\end{lemma}
\begin{proof}
Reserve one quarter of the time at each end for connections to
fixed central anchors. By Lemma~\ref{sp:window}, \eqref{sp:power}
and \eqref{sp:time}, each end simultaneously has the required
connections for cost at most $C_B Q_l$ with probability at least
$3/4$. Divide the middle into a large fixed number $k$ of pieces
and test a negative central crossing on each, rounding the time
and height on the reference line. By Theorem~\ref{low:natural}
and the rounding argument after Lemma~\ref{low:cell}, with
probability bounded below for fixed $k$ the combined saving is
at least $c\sqrt k\,Q_l$. Choose $k$ large. Positive association
of these increasing events in the rewards gives a positive lower
bound. By Lemma~\ref{a:control}, increasing $L_0$ makes the probability
of any needed crossing leaving the box smaller than half this bound.
\end{proof}

Take a time band $(d,d+s]$ and a box of offsets $|Y|\le2R W_s$
in that band. We condition on its exterior, leaving the paying sites
in the box independent. The starting face at $d$ is not charged.
Consider a finite attained minimum $U$ of path costs plus prices.
The family of admissible paths and the prices are fixed given
the exterior. Substitution of a permitted crossing between
the same endpoints is allowed.

\begin{proposition}\label{a:compare}
For $m$ sufficiently large suppose $s\ge C_0m$, $1\le R\le m^\gamma$
and $0<d_0\le Q_s/(20\sqrt m)$. For any exterior-measurable $Z$ the
conditional probability of both conditions below is at most
$C m^{-\gamma}$.
\begin{enumerate}
\item $|U-Z|\le d_0$.
\item Some path within $d_0$ of the optimum crosses this band at
offsets at most $R W_s$ and with band cost at most $R Q_s$.
\end{enumerate}
The estimate allows restrictions provided the small-box substitutions
of Lemma~\ref{a:box} are available for the pieces in \eqref{k:typ}.
\end{proposition}
\begin{proof}
Use $m$ durations as in Lemma~\ref{k:variation} with $l=\lfloor s/m\rfloor$.
The variation test restricted to the inner box fails conditionally
with probability at most $Ce^{-cm}$, by independent extension. On
success choose a witnessing path before changing any rewards.
In each band put a transverse grid of spacing $4L_0 W_l$, with
independent uniform phase. Retain the boxes of radius $L_0W_l$
contained in the large box. Their paying sites are disjoint also
at the time cuts. Their number is at most
\[
                  N_0=CmR W_s/W_l\le C'R m^{2-\eta}.
\]
For each of at least $m/2$ pieces satisfying \eqref{k:typ}, the
initial offset is within $W_l$ of a retained center with probability
at least a fixed positive constant by $W_s/W_l\ge c m^{2\rho}$.

Independently mark each retained box with probability
$\alpha=m^{-\gamma}/\sqrt{N_0}$. On a marked box condition on the
event $E$ of Lemma~\ref{a:box}, coupling to increase all rewards,
by successive conditional quantiles. At fixed grids the output
density after averaging over the marks is the product of factors
$1+\alpha(\mathbf1_E/\mathbb P(E)-1)$, of joint second moment
at most $\exp(m^{-2\gamma}/p_*)$. Hence the conditional total
variation distance is $O(m^{-\gamma})$, also after averaging grids.
Given the old witness, the probability of no suitable marked piece
is at most
$(1-c\alpha)^{m/2}\le \exp(-c'm^{\eta/2-3\gamma/2})$.
On success substitution saves at least $Q_l\ge Q_s/\sqrt{2m}>3d_0$.
All other costs can only decrease. Thus $U$ crosses the threshold
$Z-d_0$ strictly downwards, whose probability by monotonicity is at
most the total variation bound.
\end{proof}

For \eqref{a:small} take $m$ comparable to
$(\epsilon+n^{-1})^{-1/2}$, $R=m^\gamma$ and $d_0=Q/(20\sqrt m)$.
Bounded $m$ is harmless. At a fixed pair minimizing $f$, the
cost has an upper tail on scale $Q$ bounded by a stretched exponential
by Lemma~\ref{sp:window} and \eqref{sp:power}. For sufficiently large
$n$ all such pairs are feasible since $W_n=o(n)$. Hence an optimizer
has $A(\pi)\le c_1 R Q$ and stays in the inner box outside probability
$C_D e^{-c_D R^\omega}$ by Lemma~\ref{a:control} with $H=c_1 R$ for
small $c_1$. Apply Proposition~\ref{a:compare} with $Z=x$.

\subsection{A middle interval}\label{a:middle}
For a minimization with initial and final sites in the outer quarters
and pair prices determined outside the middle half, condition on
that exterior information $\mathcal G$. Let $J$ be a fixed closed
subinterval of $(1/4,3/4)$.

\begin{lemma}\label{a:separate}
Given $d_1>0$, take $H$ large, $n\ge H^L$, $\lambda\le H^{-L}$
for a sufficiently large fixed $L$. The conditional probability
of the following joint event is at most $H^{-d_1}$:
the control in Lemma~\ref{a:control} holds at $H,M=\lceil H^{40}\rceil$,
yet two paths satisfying \eqref{a:basic} and of slack at most
$\lambda Q$ differ by more than $W/H$ at some time in $nJ$.
Any fixed smaller end margins with the corresponding independent
middle region also work.
\end{lemma}
\begin{proof}
Cover the test times with $O(M)$ bands of lengths $s\asymp n/M$
at most $2n/M$ in the middle. By \eqref{a:mod} a violating pair
moves by at most $W/(100H)$ transversely in its band.
Use a grid of spacing $W/(100H)$ with $O(H^2)$ centers to enclose
one path in $|Y-Y_*|\le R W_s=W/(10H)$ while the other avoids the
doubled box. Here $1\le R\le CM$ and $R Q_s=Q^2/(10H Q_s)\gg H Q$
by Theorem~\ref{low:natural}. Use for $Z$ the optimum avoiding
the doubled box, zero if unavailable. On this event
$U\le Z\le U+\lambda Q$.
Apply Proposition~\ref{a:compare} with $m=\lceil H^{D_1}\rceil$,
$D_1$ large for the union bound and $R\le m^\gamma$, and $L$ large
so $s\ge C_0m$, $\lambda Q\le Q_s/(20\sqrt m)$.
The conditioning there is finer than $\mathcal G$. Sum and condition
back.
\end{proof}

For \eqref{a:diam} use end margins strictly outside $[u,v]$ and
take $H=(\epsilon+n^{-1})^{-1/(2L)}$. The bound from a fixed
price-minimizing pair as for \eqref{a:small} ensures
\eqref{a:basic} for all near minimizers with the required probability.
Lemmas~\ref{a:control} and \ref{a:separate} give the result.

\subsection{All endpoint pairs and two independent strips}\label{a:all}
Let $\mathcal Y_n(D,\lambda)$ consist of the heights at time
$\lfloor n/2\rfloor$ on paths with endpoint offsets bounded by $DW$
and slack at most $\lambda Q$ for their own endpoints.

\begin{lemma}\label{a:net}
Given $\delta>0$ there is $K_0=K_0(D,\delta)$ such that for every
$r>0$ with probability at least $1-\delta$ this set can be covered
by $K_0$ intervals of length $r W$ for all sufficiently large $n$
and sufficiently small $\lambda\ge0$. Here the probability bound
is for each such choice of $n,\lambda$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{sp:window} and \ref{a:control}, outside probability
$\delta/4$ all these paths for $\lambda\le1$ have offsets bounded
by $C_* W$ and every subpath costs at most $C_* Q$, with
$C_*=C_*(D,\delta)$. In the two time bands with scaled endpoints
$(1/8,1/5)$ and $(4/5,7/8)$ rounded to rows, take minimum
fractional covers $a,b$ for those bounds on starting offsets and
costs. They are measurable in $\mathcal G$ by finite linear
programming with a fixed choice among optima. By
Corollary~\ref{k:mass} and \eqref{sp:time} their product mass is
at most a fixed $K$ except with probability $\delta/4$.

For each pair $x,y$ in the two bands test paths from $x$ to $y$.
Substitution preserves the slack bound for every such subpath.
Take $H\ge C_*$ large in Lemma~\ref{a:separate} and include the
common control event at $H$. Its failure probability is at most
$\delta/4$. Call a pair exceptional on this control event if two
qualifying subpaths differ at the middle row by more than $W/H$.
When the product mass is at most $K$, the conditional expected
$a\otimes b$ mass of exceptional pairs is at most $K H^{-d_1}$.
Take $2K H^{-d_1}<\delta/4$, $2/H<r$, then $n$ large and
$\lambda$ small. Outside the exceptions the exceptional mass is
less than $1/2$. Select paths with a maximal collection of middle
heights separated by more than $W/H$. Each path has product mass
at least one on the pairs of its early and late sites. Any pair
shared by two of the paths is exceptional. The disjoint remaining
portions each have mass at least $1/2$, giving the claim with
$K_0=\lceil2K\rceil$.
\end{proof}

\begin{corollary}\label{a:ind}
For fixed $D$, in two independent copies of the strip the probability
of two heights in the respective sets within $r W$ tends to zero
as $n\to\infty$ and $\lambda,r\to0$, uniformly over the reference line
and the chosen slope interval.
\end{corollary}
\begin{proof}
For one strip the probability of hitting any specified interval of
length $3rW$ tends to zero uniformly. Average over integer translates
of both problem and test interval by $0,\ldots,\lfloor W\rfloor$.
On one sample all translated problems use endpoints in the enlarged
window $D+1$. Off the exception of Lemma~\ref{a:net} for that window,
at most $K_0(4rW+2)$ translates can hit. Take $\delta$ small first,
then a fixed small radius and use inclusion at smaller radii.
Next cover the first random set by the same lemma, choosing intervals
greedily from the left, and enlarge each by $rW$ in both directions.
Condition on that set and use the one-strip bound on the second,
with $K_0(D,\delta)$ fixed before sending the radius to zero.
\end{proof}

\subsection{Close paths without a shared site}
\begin{proposition}\label{a:twin}
For large integers $m$, $n\ge C m^2$, except with probability
$C\exp(-c m^c)$ no pair of crossings satisfying \eqref{a:basic}
with $H=m^\gamma$ is disjoint in paying sites and satisfies
\begin{equation}\label{a:close}
 |S_i(\pi)-S_i(\pi')|\le m^{-2}W_n
                        \qquad(0\le i\le n).
\end{equation}
\end{proposition}

\begin{lemma}\label{a:decouple}
For a deterministic finite list of ordered pairs of paths disjoint
in paying sites, the probability that some pair satisfies two given
upper cost bounds is at most its counterpart in independent environments
for the two paths. The bounds may depend on the pair.
\end{lemma}
\begin{proof}
Separate one site variable at a time, conditioning on all others.
Any pair uses that site at most once across the two paths.
Thus the event is the union of membership in upper reward intervals
for the first or the second copy, including empty and full intervals.
With a common variable the union probability is the larger individual
probability and cannot exceed that with independent variables.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{a:twin}]
Use Lemma~\ref{a:decouple}, retaining the joint proximity constraint,
and now drop disjointness. Divide time into $m$ parts of lengths
$l,l+1$ with $l=\lfloor n/m\rfloor$. Except with probability
$Ce^{-cm}$ both arrays satisfy \eqref{k:var}. The first array
has at most $e^{C_1m}$ possible lists, by counting signed increments
of total variation at most $B_0m$ and polynomially many initial cells.
On at least $9m/10$ pieces its increments are bounded by $10B_0$.
For each such piece the two pairs of endpoints are in windows of a
fixed parameter $D_0$ relative to the line through the initial cell,
and the middle heights differ by at most $2W_l/m$, since
$m^{-2} W_n\le 2W_l/m$.

By Proposition~\ref{sp:walk} applied on the initial window in both
fields, except with probability $C e^{-c m^\gamma}$ every crossing
from there has cost at least $-C m^\gamma Q_n$. Replacing all
pieces by their minimizing connections shows that on either path
the sum of the individual slacks is at most $C' m^\gamma Q_n$.
Thus on at least half the indices both the increment bound and
two slack bounds $C_2m^{\gamma-1} Q_n\le C_3m^{\gamma-1/2}Q_l$
hold. For a fixed list of the first cells each such index requires
the event of Corollary~\ref{a:ind}, at radius $2/m$ and tolerance
$C_3m^{\gamma-1/2}$. Its probability is bounded by $p_m\to0$
uniformly because $l\ge c m$. Disjoint time intervals have independent
rewards. The union bound $e^{C_1m}2^m p_m^{m/2}$ proves the assertion.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{a:main}]
Write $b=\epsilon+n^{-1}$ and take $m$ comparable to $b^{-\kappa}$
for a sufficiently small fixed $\kappa>0$. Bounded $m$ needs only
a larger constant. Restrict to the strip from $\lceil un\rceil$
to $\lfloor vn\rfloor$ of duration $s\asymp n$.
The fixed-pair upper test and Lemma~\ref{a:control} with a small
constant times $m^\gamma$ give \eqref{a:basic} there with
$H=m^\gamma$ in units $s,W_s,Q_s$ outside probability
$C e^{-c m^{c}}$. Choose $\kappa$ with $s\ge C m^2$ and so the
right side in \eqref{a:diam} is at most $m^{-2}W_s$ for small $b$.
Then Proposition~\ref{a:twin} forces a shared paying site as required.
\end{proof}
\section{Separation of priced groups and the curvature test}\label{h:sec}

We give a second reduction following \cite[Sections 22--23]{P}.
Theorem~\ref{turn:conclusion} supplies the hypothesis of
Proposition~\ref{up:sharp}. We isolate a second input, the response
estimate below, proved in Sections~\ref{i:sec}--\ref{x:sec}.

Use an interior compact range of $\theta$. Put
\begin{equation}\label{h:sizes}
 n=k^{20},\qquad L=k^{19},\qquad Q=Q_n,\quad W=Q^2,\quad
 d=\lfloor W_L\rfloor .
\end{equation}
Choose $0<\zeta<1/100$ and let
\begin{equation}\label{h:long}
 N=mL,\qquad M=\lceil n^{1+\zeta}/L\rceil,\qquad M\le m<2M .
\end{equation}
Keep $p=g'(\theta)$ and take
\begin{equation}\label{h:window}
 q=p+x/Q,\qquad |x|\le1.
\end{equation}
The unique slope $\theta_q$ with derivative $q$ exists since
$g'$ is continuous, strictly increasing and unbounded in both
directions. We have
\begin{equation}\label{h:tilts}
 |\theta_q-\theta|\le C u_n,\qquad
 Q_s(\theta_q)\asymp Q_s\ (1\le s\le n),\qquad
 Q_s(\theta_q)\le C\sqrt{s/n}\,Q\ (s\ge n).
\end{equation}
Indeed by Lemma~\ref{sp:doubling} each one-sided derivative
increment at distance $u_n$ is comparable to $1/Q$, and a fixed
enlargement makes it larger. Since $u_s\ge u_n$ for $s\le n$,
the derivative masses within $u_s$ of the two centers are comparable
at large $s$. Test the scale equation and then use \eqref{up:change}
for the time comparison.

Write $D_L^{(i)}(y,w)$ for the directed cost from height $y$ at
time $iL$ to $w$ at $(i+1)L$. These layers are independent including
their boundary convention. In particular
\begin{equation}\label{h:layer}
 F(y)=\min_{y_0=y,y_1,\ldots,y_m}
 \sum_{i=0}^{m-1}\big(D_L^{(i)}(y_i,y_{i+1})-q(y_{i+1}-y_i)\big)
 =F_{N,q}(y)
\end{equation}
exactly, including after any further time subdivisions.
Take two nonempty integer sets $I_A,I_B\subset[-n^a W,n^a W]$ with
\begin{equation}\label{h:spacing}
 \min I_B-\max I_A\ge n^{-a}W.
\end{equation}
At arbitrary deterministic prices define
\begin{equation}\label{h:U}
 U_J=\min_{y\in I_J}\{f_J(y)+F(y)\},\quad
 U_A^d=\min_{y\in I_A}\{f_A(y)+F(y-d)\},\quad \Delta=U_A-U_B .
\end{equation}
For $e=0,d$ put $V_e(c)=\mathbb E\min(U_A^e,U_B+c)$,
where $U_A^0=U_A$. For $|\phi|\le1$ of Lipschitz constant at most one,
write
\begin{equation}\label{h:resp}
 \mathcal R(\phi)=d^{-1}\int_{\mathbb R}\phi(c/Q)
            (V_0(c)-V_d(c))\,dc.
\end{equation}
We can normalize each minimum price to zero by translating the lag
and the test accordingly. In that case for any fixed $r\ge1$,
\begin{equation}\label{h:crude}
 \|U_A\|_r+\|U_B\|_r+\|U_A^d\|_r\le C_r N
\end{equation}
by \eqref{ct:total} on the polynomial list of starts.
Since $\Delta_d=U_A^d-U_B$ and $\Delta$ have equal means,
the difference of the two expected minima at positive lag is
$\mathbb E[(\Delta_d-c)_+-(\Delta-c)_+]$, and at negative lag
one may exchange the arguments of both positive parts.
This proves absolute convergence and
\begin{equation}\label{h:constant}
 \mathcal R(1)=(\mathbb E\Delta_d^2-\mathbb E\Delta^2)/(2d).
\end{equation}

\begin{definition}[Response estimate]\label{h:response}
For some fixed $a,\zeta,\tau>0$ as above, require a number
$\kappa_{n,\theta}$ independent of the groups, prices, test, $m$
and $q$, such that
\begin{equation}\tag{R}\label{R}
 \big|\mathcal R(\phi)-\kappa_{n,\theta}\mathbb E\phi(\Delta/Q)\big|
       \le C n^{-\tau}
\end{equation}
uniformly in these data.
\end{definition}

\begin{proposition}\label{j:BM}
Under \eqref{R}, $g''$ is strictly positive and locally H\"older
continuous and the comparison \eqref{dl:input} (the fixed-list
formulation of \eqref{h:minima} once $Q\asymp n^{1/3}$) holds.
\end{proposition}
\begin{proof}
\emph{Gaussian increments.}
Set $a_0=\min(a,\tau,1/200)$, $\beta=a_0/20$ and
$s_*=\lceil W n^{-a_0}\rceil$. By Theorem~\ref{low:natural},
$d/W\le C n^{-1/100}$. Apply \eqref{h:constant} to zero-price
singletons at distances $s=s_*+jd$ up to $W$. The half second
moment of $F(s)-F(0)$ increases by
$d(\kappa_{n,\theta}+O(n^{-\tau}))$ at each step. It lies in
$[0,Cs]$ by Proposition~\ref{sp:profiles}. Summation gives
$-C n^{-a_0}\le\kappa_{n,\theta}\le C$. Replace this coefficient
by its positive part $\kappa$ and use error $O(n^{-a_0})$.

For at most $n^\beta$ sites of spacing at least $s_*$ in
$[-n^\beta W,n^\beta W]$, we obtain
\begin{equation}\label{h:minima}
 \left|\mathbb E\min_i(c_i+F(y_i)-F(0))-
 \mathbb E\min_i(c_i+\sqrt{2\kappa}\,W_0(y_i))\right|
 \le C Q n^{-\beta}
\end{equation}
where $W_0$ is standard two-sided Brownian motion.
For each gap add a centered normal of standard deviation $\epsilon Q$,
$\epsilon=n^{-3\beta}$, to all prices to its right, independently
across gaps. Move the left group towards the right by $d$, keeping
the gap at least $s_*$. Add an independent normal of variance
$2\kappa d$ to the right prices. Conditional on all earlier noises
except the original one in this gap, let $\varrho$ be its density.
By \eqref{R} with the test proportional to $Q\varrho(Q\,\cdot)$
the movement costs
$d\kappa\mathbb E\varrho(\Delta)+O(d Q^{-1}\epsilon^{-2}n^{-a_0})$,
using $\Delta$ after the move. Convolution of the minimum with
$\varrho$ has second derivative $-\mathbb E\varrho(\cdot-\Delta)$
and fourth derivative bounded by $C(\epsilon Q)^{-3}$.
Taylor expansion at the new normal therefore cancels the main term
up to $O(d^2(\epsilon Q)^{-3})$. Shorten all gaps to less than
$s_*+d$. There are at most $2 n^\beta W/d$ moves, so the total
error in $Q$ units is bounded by
$C n^\beta(\epsilon^{-2}n^{-a_0}+\epsilon^{-3}d/W)$.
The remaining profile oscillation has mean at most
$C\sqrt{n^\beta(s_*+d)}$ by Proposition~\ref{sp:profiles}.
The common profile value contributes zero after centering in
expectation. Completing the Brownian increments over the remaining
lengths and removing the initial smoothing costs at most
$C n^\beta(\sqrt{s_*+d}+\epsilon Q)$.
These bounds prove \eqref{h:minima}.

\emph{Averaging at an intermediate row.}
Let $z_0=[n\theta]$ and for $WY\in\mathbb Z$ set
\[
 \mathcal K(Y)=
 \big(T(0,(n,z_0+WY))-n h(p)-p(z_0+WY)\big)/Q,\qquad
 H(x)=\frac nQ\big(h(p)-h(p+x/Q)-\theta x/Q\big).
\]
Infeasible heights have infinite cost. For an independent profile
$B_*$ with $B_*(0)=0$, write
$J(x,B_*)=\mathbb E\max_Y(xY-\mathcal K(Y)-B_*(Y))$.
We use the rescaled tilted profile increments
$B_q(Y)=(F_{N,q}(WY)-F_{N,q}(0))/Q$ from an independent strip,
and $\sigma W_0$ with $0\le\sigma\le C$.
Truncating either maximum at $|Y|\le R$ costs at most
$C_j e^{-c_jR^\omega}$ in each fixed $L^j$ for $|x|\le2$,
uniformly at large $n$. Indeed at $A\le |Y|\le2A$,
Lemma~\ref{sp:window} and \eqref{sp:power} bound $\mathcal K$
below by $cA\min(A^{p_0-1},Q)-C(Z+\log(2+A))^C$.
Outside a compact slope region use the positive tangent deficit.
The profile supremum on this annulus divided by $\sqrt A$
and the central cost have uniform stretched exponential bounds.
Summing over dyadic annuli proves the assertion and uniform
moment bounds for the maxima.

Average $N$ uniformly over \eqref{h:long}. By composition and
translation the expected increment in tilted cost from duration
$N$ to $N+n$ equals $n h(p)-xz_0/Q-Q J(x,B_q)$.
By cancellation of the overlapping durations it also equals
$nh(q)+O(n^{-\zeta/2}Q)$, since the proportion of uncanceled terms
is $n/(ML)$ and each centered term costs $O(\sqrt{ML/n}\,Q)$ by
\eqref{h:tilts} and Proposition~\ref{sp:profiles}.
Consequently $|H(x)-J(x,B_q)|\le C(n^{-\zeta/2}+Q^{-2})$ for $|x|\le1$.
Restrict to $R=\log^D n$ for sufficiently large $D$ and move only
the profile arguments to a grid of physical mesh
$\lceil n^{-\beta/2}W\rceil$. The expected error is at most
$C(1+R)^{1/4}n^{-\beta/8}$ by the profile seminorm estimate.
Retain the least finite price per occupied cell, condition on the
first strip and apply \eqref{h:minima}, using Brownian scaling.
For some $\chi>0$ we have
\[
 \sup_{|x|\le1}|H(x)-J(x,\sqrt{2\kappa}W_0)|\le C n^{-\chi}.
\]
Here $\kappa$ is uniformly positive. Indeed $H(0)=0$, whereas
$J(0,0)=-\mathbb E X_n/Q\le-c$ by Section~\ref{sp:section}.
On a sufficiently large fixed truncation the Brownian perturbation
costs at most $C_R\sqrt\kappa$, proving the claim.

\emph{Recovering curvature.}
For $\sigma=\sqrt{2\kappa}$ write $J(x)=J(x,\sigma W_0)$.
The argument in \cite[Proposition 23.4]{P} gives
$0<c\le J''(x)\le C$, $|J'''(x)|\le C$ uniformly on $[-1,1]$.
Here are details for the finite feasible grid. At truncation $R$
shifting $x$ by $b$ amounts to weighting the maximum by
$\exp(bZ_R-b^2R/\sigma^2)$ where
$Z_R=-(W_0(R)-W_0(-R))/\sigma$, by Gaussian translation.
Derivative weights through order three have second norms
$O(1+R^{3/2})$. Use the same weight at $2R$ for the difference
of consecutive truncations. The exponential truncation estimate
then sums the derivatives uniformly. If $U$ is the maximizing
location, almost surely unique for fixed $x$, the truncated
second derivative is $\mathbb E U Z_R$.
For $R\ge2$ decompose $Z_R$ into negative Brownian increments
on $[-1,1]$ and its complement divided by $\sigma$. Each
standardized component enters the maximization with coefficient
nondecreasing in $Y$, so each covariance is nonnegative.
For the first the coefficient is
$\sigma\max(-1,\min(1,Y))/\sqrt2$. After removing this component,
with probability at least $1/2$ the remaining supremum is bounded
above and the values nearest $\pm1$ bounded below by fixed constants,
by localization and Lemma~\ref{sp:window}. Both sites are feasible
since $u_n\to0$. Thus large fixed positive and negative values of
this normal force $U>1/2$ and $U<-1/2$, respectively.
The two-sample covariance formula gives the uniform lower bound.

Finally define $D(p,\lambda)=(2h(p)-h(p+\lambda)-h(p-\lambda))/\lambda^2$.
For $b_0=\min(1/4,\chi/4)$ choose the first twentieth power with
$Q\ge\lambda^{b_0-1}$. Then $w=Q\lambda\asymp\lambda^{b_0}$ and
$n\ge c\lambda^{2b_0-2}$. Taylor expansion at this \emph{same}
scale for $1\le r\le2$ yields
\[
 \frac{n}{Q^3}D(p,r\lambda)
 =\frac{H(rw)+H(-rw)-2H(0)}{(rw)^2}
 =J''(0)+O(w+n^{-\chi}/w^2).
\]
Thus the ratios to $D(p,\lambda)$ equal $1+O(\lambda^{b_0})$.
Summation on dyadic intervals gives a uniform positive finite
limit, with error $O(\lambda^{b_0})$, using strict concavity and
compactness at fixed scales. The approximants have Lipschitz
constant $O(\lambda^{-2})$ in $p$, so the limit is H\"older.
Distributional differentiation identifies it with $-h''$.
Inverting $-h'$ gives the curvature assertion.
Now $Q\asymp n^{1/3}$, and \eqref{h:minima} gives
\eqref{dl:input} after shrinking the exponents and tilt window,
with $\sigma_n=\sqrt{2\kappa}$.
\end{proof}
\section{Moving the separating shift}\label{i:sec}

We reduce \eqref{R} to two local comparisons as in \cite[Section 24]{P}.
Until that proof is complete we use the spatial conclusions through
Proposition~\ref{sp:profiles}, not the curvature or Gaussian conclusions
of Proposition~\ref{j:BM}. Take a sufficiently small $0<h_0<10^{-4}$
and
\begin{equation}\label{i:choice}
                 \zeta=h_0/100,\qquad 0<a<\zeta/100.
\end{equation}
All prices have been normalized to have minimum zero in each group.
Constants in polylogarithmic factors $P_*=(\log n)^C$ may increase
at each occurrence.

Put $\delta=q-p$. On a layer indexed by $i$, $0\le i<m$, write
\begin{equation}\label{i:K}
 K_i(y,w)=D_L^{(i)}(y,w)-Lh(p)-p(w-y).
\end{equation}
Use $+\infty$ for unreachable pairs. Define
\begin{align}
 D_0^J(y)&=f_J(y)+\delta y,\qquad
 D_{i+1}^J(w)=\min_y(D_i^J(y)+K_i(y,w)),\label{i:D}\\
 H_m(y)&=-\delta y,\qquad
 H_i(y)=\min_w(K_i(y,w)+H_{i+1}(w)),\label{i:H}\\
 M_J&=\min_y(D_i^J(y)+H_i(y))=U_J-Nh(p).\label{i:level}
\end{align}
Here $J=A,B$ and missing initial offers are infinite. For a lag $b$
set
\begin{equation}\label{i:C}
 V(b)=\min(M_A,M_B+b),\qquad
 C_i(y)=\min(D_i^A(y),D_i^B(y)+b).
\end{equation}
The label $\alpha_i(y)$ at a reachable height is one if the
first offer is cheaper, zero otherwise. In the lag integrals we may
ignore the finite set of ties at reachable sites. By planarity the
ones come first. Choose the cutoff $z_i(b)$ at the last one,
with infinities when one type is absent. At the initial cut choose
the integer midpoint of the gap between groups, rounding down.
Fill holes according to this cutoff. Holes are never used as
arrival sites in taking a minimum.

A jump down by $d$ for label one at cut $i$ gives the minimum
$P_i(b)=\min_y(C_i(y)+H_i(y-d\alpha_i(y)))$.
For each integer cutoff $z$ move each site reward in layer $i$
at time $iL+u$, $1\le u\le L$, and height $v$ with
$v-\theta u\le z+1/2$ to height $v-d$. Retain the other rewards.
Fill vacancies by an independent array shared by all cutoffs in
the layer. The new reduced kernel $\widetilde K_i^z$ has the
ordinary distribution since the assignment is injective, also
for random $z_i(b)$ after conditioning on all other layers.
Infinite cutoffs mean shifting everything or nothing.
All relevant starting and reachable heights have magnitude less
than $n^3/2$ at large $n$. Compare
\begin{align}
 V_i^+(b)&=P_{i+1}(b),\label{i:plus}\\
 V_i^-(b)&=\min_{y,w}\{C_i(y)+\widetilde K_i^{z_i(b)}
            (y-d\alpha_i(y),w)+H_{i+1}(w)\},\label{i:minus}\\
 D_i^*(b)&=V_i^+(b)-V_i^-(b).\label{i:star}
\end{align}

\begin{proposition}\label{i:tel}
For every fixed $D>0$,
\begin{equation}\label{i:sum}
 \mathcal R(\phi)=\frac1d\sum_{i<m}
 \mathbb E\int_{-n^4}^{n^4}\phi((b-\delta d)/Q)D_i^*(b)\,db
       +O(d/W)+O_D(n^{-D}).
\end{equation}
\end{proposition}
\begin{proof}
The sum of expectations telescopes to $\mathbb E(P_m-P_0)$.
With $c=b-\delta d$, adding $Nh(p)-\delta d$ to $P_0$ gives
$\min(U_A^d,U_B+c)$. With the same correction $P_m$ selects
the cheaper group at each endpoint at lag $b$ and charges it at
lag $c$. Its excess over $\min(U_A,U_B+c)$ is at most $|\delta|d$
and vanishes for $|c-\Delta|>|\delta|d$. Thus its integrated
contribution divided by $d$ is at most $2\delta^2d$.
Use \eqref{h:crude} and the positive-part formulas to discard
the tails. All integrations over the bounded lag interval are
legitimate since the number of sites is polynomial, the lower
bound uses nonnegative prices and the maximum reward there,
and for the upper bound a zero-price route is available in the
initial row with any required jump.
\end{proof}

\subsection{Two local measurements}

Write $b_L=(\log n)^{B_0}Q_L$ for a sufficiently large fixed $B_0$.
Let $o=(iL,jd)$, $J_o=[jd,(j+1)d)\cap\mathbb Z$, and
\begin{equation}\label{i:sites}
 \mathcal O=\{o:n^{1-h_0/16}\le iL<N/2,\quad |jd|\le n^3/2\}.
\end{equation}
For $|v|\le b_L$ put $b=\Delta+v$.
Keep $D_i^*(b)$ if the cutoff $z_i(b)=z$ is in $J_o$,
comparisons at reachable sites on cuts $i,i+1$ are strict,
$|V_i^\pm(b)-V(b)|\le b_L$ for both signs, and
\begin{equation}\label{i:near}
 D_i^A(z)+H_i(z)\le M_A+b_L,\qquad
 D_i^B(z+1)+H_i(z+1)\le M_B+b_L.
\end{equation}
Write $R_o(v)$ for this retained quantity and zero otherwise.
Define
\begin{equation}\label{i:X}
 X_o=\frac1d\int_{-b_L}^{b_L} R_o(v)\,dv,\qquad
 X_o^{\rm abs}=\frac1d\int_{-b_L}^{b_L}|R_o(v)|\,dv.
\end{equation}
Choose ordinary optimizers from $A,B$ by lexicographic minimization
with common independent continuous secondary costs on directed
edges. The secondary costs are on edges because two paths can
pay for the same sites while starting at different parents.
The finite choices are unique almost surely and after meeting
the optimizers use identical suffixes. Put
\begin{equation}\label{i:Y}
 Y_o=\mathbf 1\{\text{first shared cut is }i+1,\
                  \text{$A$ height at cut $i$ is in } J_o\},
 \qquad\Lambda_o=X_o^{\rm abs}+Y_o.
\end{equation}
At each lag there is only one cutoff, so deterministically
\begin{equation}\label{i:det}
       \sum_{o:\,o_1=iL}\Lambda_o\le 1+4b_L^2/d\le P_*.
\end{equation}

\begin{definition}\label{i:options}
For class $J$ allow as options the ordinary paths,
paths with the downward jump at cut $i+1$, and paths using
$\widetilde K_i^z$ for any $z\in J_o$ with or without a downward
jump at cut $i$. Jumps cost zero. Charge the actual pieces their
reduced costs and the two ends $D_0^J,H_m$, with no lag or label
restriction. The options to compare have
\begin{equation}\label{i:short}
                 \text{total price}\le M_J+4 b_L.
\end{equation}
\end{definition}

\begin{proposition}\label{i:equal}
Compare two problems at common $n,\theta$ by translating the
neighborhoods of $o,\bar o$ onto one another. Suppose that on two
cuts strictly bracketing layer $i$ there are matched windows through
which every option in \eqref{i:short} passes in its own problem,
remaining within the matched region between the windows.
Assume ordinary and modified costs agree there for corresponding
sites and cutoffs, as do ordinary secondary edge costs. On the
first window suppose the two arrival functions differ by constants
$a_A,a_B$ and on the second the continuation functions by $a_H$,
in each case barred minus original, with analogous constant
secondary shifts for ordinary lexicographic minima. Then
\begin{equation}\label{i:invariance}
 \bar M_J=M_J+a_J+a_H,\qquad
 (\bar X_{\bar o},\bar X_{\bar o}^{\rm abs},\bar Y_{\bar o})
   =(X_o,X_o^{\rm abs},Y_o).
\end{equation}
\end{proposition}
\begin{proof}
The ordinary minimum transfers by optimizing its two exterior
pieces at the windows, in both directions. This identifies the
ordinary minimizing portions in the matched region and hence $Y$.
For any prescribed interior portion, if its best completion costs
at most $M_J+4b_L$, the completion transfers with the same shift.
Any improvement could transfer back, even if the new value were
far below its unrestricted ordinary minimum. This argument
only uses feasible paths.

Match lags through $v$ since $\bar\Delta=\Delta+a_A-a_B$.
Under \eqref{i:near} a rival prefix changing the label at either
of $z,z+1$ could follow the identical continuation at a cost
at most $2b_L$ above its own class minimum. Thus these adjacent
strict labels persist and identify the same cutoff. To test either
shifted minimum up to $V(b)+b_L$, keep each candidate's suffix
including its jump and any modified layer when testing a rival
prefix. Both choices then satisfy \eqref{i:short}. Consequently the
eligible values below that threshold agree up to the common shift
$a_A+a_H$, preserving also the lower truncation. Except at the
null set of lags with ties this transfers $R_o$ in both directions.
\end{proof}

For a fixed reference experiment use independent weights, $q=p$,
$m=M$, and zero-price singletons at $0,\lfloor W\rfloor$.
Bar its variables. The following estimates would suffice, for some
$c_1,c_2>0$ and every $\epsilon>0$:
\begin{align}
 \mathcal R(\phi)&=\sum_{\mathcal O}\mathbb E[X_o\phi(\Delta/Q)]
                                    +O(n^{-c_1}),\label{i:sumX}\\
 \mathbb E\phi(\Delta/Q)&=\sum_{\mathcal O}\mathbb E[Y_o\phi(\Delta/Q)]
                                    +O(n^{-c_1}),\label{i:sumY}\\
 \sum_{\mathcal O}\mathbb E\Lambda_o&\le C_\epsilon n^\epsilon,\label{i:mass}\\
 \left|\sum_{\mathcal O,\bar{\mathcal O}}\mathbb E\left[
 \phi(\Delta/Q)(X_o\bar Y_{\bar o}-Y_o\bar X_{\bar o})\right]\right|
 &\le C n^{-c_2}.\label{i:exchange}
\end{align}
Indeed set
\begin{equation}\label{i:coefficient}
 \kappa_{n,\theta}=\sum_{\bar{\mathcal O}}\mathbb E\bar X_{\bar o}.
\end{equation}
Independence factors each product and the reference sum of expected
$Y$ equals $1+O(n^{-c_1})$. Taking $\epsilon<c_1/2$ in the mass
bound yields \eqref{R} with a positive exponent.
\section{Bounds near a cut on several scales}\label{l:sec}

Here we verify the estimates used to choose a neighborhood of a
random cut, following \cite[Section 25]{P}. Write
$N_*=4 n^{1.01}$ and extend the environment by independent layers
as necessary. At a cut site $o$ let $Y(x)=P(x-o)$ and
$H_l(x,y)=2+(|Y(x)|+|Y(y)|)/W_l$. Write $S(x,y)$ for the minimum
reduced cost between two cuts. It equals the unconstrained directed
minimum in the corresponding time interval, with infeasibility
recorded by $+\infty$. Overwhelming probability means failure
$O_D(n^{-D})$ for every fixed $D>0$.

\begin{lemma}\label{l:one}
On an interval $I$ of whole layers of duration $h_I$ we have the
following simultaneous estimates. In each subinterval of length
$l\ge L$ the linear estimate holds for every path contained in it,
including paths of duration strictly less than $l$ between sites
inside layers. Use the enclosing length $l$ in the bound
\begin{equation}\label{l:lin}
 A(\pi)\ge c|P(y-x)|/Q_l-E.
\end{equation}
Between cuts at time distance $l\ge L$, with $w=P(y-x)$, we have
\begin{align}
 S(x,y)&\ge(1-\epsilon)K(l,w)-E,\label{l:shape}\\
 S(x,y)&\le(1+\epsilon)K(l,w)+E \qquad (|w|\le u_* l).\label{l:up}
\end{align}
Use in all three
\begin{equation}\label{l:sub}
 E=C_\epsilon (Z_I+\log(2+h_I/l)+\log H_l(x,y))^{C_\epsilon}Q_l ,
\end{equation}
where $Z_I\ge1$ depends only on the paying rows of $I$ and has a
uniform stretched exponential tail.
\end{lemma}
\begin{proof}
At $s=2^j L\le h_I$ cover by time intervals of length at most
$8s$ spaced by $s$. Apply Proposition~\ref{sp:walk} to each
initial offset band of width $W_s$, increasing the tail parameter
by $C\log(2+|i|)$ at index $i$. For the other two bounds apply
Lemma~\ref{sp:window}. Increase the respective parameters by
a sufficiently large power of $\log(2+h_I/s)$ and sum over the
cover and $j$. The tail after summation is stretched exponential,
using comparability of units for $s\le l<2s$. Take the least
integer sufficient for the tests within $I$, ensuring measurability.
\end{proof}

Use independent intervals on either side of the cut of $o$, at distances
\begin{equation}\label{l:shell}
 [0,L],\quad[L,2L],\quad[2L,4L],\quad\ldots
\end{equation}
until covering $N_*$. Put
\begin{equation}\label{l:weight}
 C(s,r)=\max(s/r,r/s),\qquad
 Z_r=\max_I Z_I C(h_I,r)^{-\lambda}.
\end{equation}
Here $C(s,r)$ denotes a ratio, distinct from constants denoted $C$.
A geometric sum gives a uniform stretched exponential tail for
$L\le r\le N_*$ and fixed $\lambda>0$.

\begin{lemma}\label{l:joined}
Given $\gamma\in(0,\rho/4)$ and small $\epsilon>0$, take the original
tolerance small enough and then $\lambda>0$ small. Within time
distance $s$ of $o$, $L\le s\le N_*$, the three bounds hold for
$L\le l\le2s$ with $u_*$ halved and error as follows. In
\eqref{l:lin} use the enclosing length even when the path is shorter.
\begin{equation}\label{l:joint}
 C'(Z_r+\log H_s(x,y))^{C'}C(s,r)^\gamma(1+s/l)^\gamma Q_l .
\end{equation}
\end{lemma}
\begin{proof}
Cut into intervals \eqref{l:shell}, counting any partial end layer
as a whole for the linear estimate. The lengths $b_i$ used add up
to at most $l+2L$, and $\sum_i (b_i/l)^a\le C_a$ for all $a>0$
since at most two intervals are partial. Set
$T_0=\sum_i |w_i|/W_l$ for the offsets $w_i$ of the pieces,
$H=H_s(x,y)$ and $V=C(s,r)^\gamma(1+s/l)^\gamma$.
The largest intermediate offset in $W_s$ units is at most $H+2T_0$.
Use $Z_{I_i}\le Z_r(C(s,r)s/b_i)^\lambda$,
$W_s/W_{b_i}\le s/b_i$ for $b_i\le s$ and
$Q_{b_i}\le C(b_i/l)^\rho Q_l$ for $b_i\le3l$.
The summed error is bounded by
\[
 C (Z_r+\log(H+T_0))^C V^{1/3} Q_l
 \le \eta T_0 Q_l+C_\eta (Z_r+\log H)^{C_\eta} V Q_l.
\]
Indeed choose $\lambda$ so the power after summing, including the
logarithms of scale ratios, is below $\gamma/3$. In the linear
bound the positive terms absorb the first term for small $\eta$.
In the shape lower bound convexity gives both
$\sum_i K(b_i,w_i)\ge K(l,\sum_i w_i)$ and
$\sum_i K(b_i,w_i)\ge cT_0 Q_l-C Q_l$ by \eqref{sp:both}
and convexity above relative slope $u_l$. Use a small fraction of
the second inequality. For the upper bound round the overall chord
at the cuts. Since each length is at least $L$ and the chord is
interior, all pieces are feasible with the original slope tolerance.
Their total shape error is $O(1)$ per piece, absorbed in the same
summation with intermediate offsets bounded directly by $H+2$.
\end{proof}

For $0<\lambda_1<\lambda_2<1/20$ set
\begin{equation}\label{l:radii}
 \mathcal D(\lambda_1,\lambda_2)=
 \{2^j L:n^{1-\lambda_2}\le2^j L\le n^{1-\lambda_1}\}.
\end{equation}
\begin{lemma}\label{l:freq}
For every $\delta_0,D>0$ there is a fixed $Z$ such that except
with probability $O(n^{-D})$ all cut sites in $[-n^3,n^3]^2$
have $Z_r\le Z$ on at least a fraction $1-\delta_0$ of these radii.
\end{lemma}
\begin{proof}
One interval can exclude at most
$\mathbf1_{\{Z_I>Z\}}(2+2\lambda^{-1}\log_2(Z_I/Z))$ radii.
Its exponential moment at any fixed positive argument tends to
one uniformly as $Z\to\infty$. There are $O(\log n)$ independent
terms for a fixed site and at least $c\log n$ radii. Use an
exponential moment at a sufficiently large argument, choose $Z$
afterwards and sum over the polynomial list of sites.
\end{proof}

\subsection{Successive halving}\label{l:contract}
For adjacent pieces of length $l$ between cuts, put
$X=|w_1|/W_l$ and $X'=|w_1+w_2|/W_{2l}$ for their offsets.
Take $\rho_1<\rho_2<\rho_3<1$ where $u_{2l}/u_l\le\rho_1$
as in Proposition~\ref{sp:profiles}. Require both relative slopes
to be at most $u_{**}$ in absolute value for small fixed $u_{**}$.
For a path within $b$ of optimality between its endpoints,
\begin{equation}\label{l:iterate}
 X\le \rho_2 X'+C(1+(b+E_1+E_2+E_3)/Q_l),
\end{equation}
using the two lower errors on the pieces and the upper error on the
whole chord. Indeed if $X\ge1$ and $X\ge\rho_2 X'$ the first slope
differs from the average by at least $(1-\rho_1/\rho_2)X u_l$.
The triangular integral in Proposition~\ref{sp:profiles} bounds
the Jensen difference below by $c l d_\theta(Xu_l)\ge cXQ_l$.
All three shape excesses are bounded by a constant times
$l d_\theta(Xu_l)$ so the relative tolerances can be absorbed.
The slack holds on every portion by substitution. This works
also for $|w_2|$ instead of $|w_1|$. Fix
$\gamma<\rho/(10(p_1+2))$ with $2^{2\gamma}\rho_3<1$
and take $\lambda$ as in Lemma~\ref{l:joined}.

\begin{proposition}\label{l:compact}
Use the coordinates
\begin{equation}\label{l:coords}
 u(x)=(x_1-o_1)/r,\qquad y(x)=P(x-o)/W_r
\end{equation}
and divide reduced costs by $Q_r$. Here $x_1$ denotes time.
For fixed $B\ge2$, $n$ sufficiently large depending on $B$,
and $L\le r\le N_* /(2B)$, put
$D_B=C_B(1+Z_r)^{C_B}$ and $\alpha=\rho/2$.
In $[-B,B]^2$ the minima between cuts separated in time by
at least $1/B$ have absolute value at most $D_B$.
Moving either transverse endpoint within the square by $v\le1$
at the same time changes the minimum by at most
$D_B(v+L/r)^\alpha$. Any path with endpoints in the square
and cost at most $B$ has heights and absolute subpath costs bounded
by $D_B$, and offsets at time differences at most $v\le1$
differ by at most $D_B(v+L/r)^\alpha$.
\end{proposition}
\begin{proof}
For fixed time separation the slope perturbation is $O_B(u_r)=o(1)$.
Use \eqref{l:joint} and \eqref{sp:power} for the cost bound.
For the path bound permit even a polynomial in $1+Z_r$ as budget.
Split at the largest absolute height $H$. At duration scale $Br$
the linear estimate bounds the cost below by
$c_B H-C_B(Z_r+\log(2+H))^{C_B}$. This bounds $H$, then all
subpath costs by applying lower bounds also on the complements.
For elapsed time at most $vr$, the occupied layers have duration
$l\le vr+2L$. The displacement in unscaled units is at most
$D_B(Q_l Q_r+(1+r/l)^\gamma W_l)$ by \eqref{l:lin},
giving the asserted modulus.

For endpoint continuity assume $1+Z_r\le n^{c_*}$ with $c_*>0$
small, since otherwise enlarging the polynomial absorbs the modulus.
Every portion of an optimum between distinct cuts has relative slope
at most $u_{**}$ by \eqref{l:shape}. A larger deviation would cost
at least $cL$ before error, whereas costs and errors are bounded by
$D_B(1+r/L)^\gamma Q_r=o(L)$.
For distance $l$ from either endpoint to a cut iterate
\eqref{l:iterate} along doublings to at least half the full length.
At that point use the height bound. With time radius $(B+1)r$
each normalized error is at most $D_B(1+r/l)^\gamma$, giving
$|w_l|\le D_B(1+r/l)^\gamma W_l$.
For $v+L/r<1/(4B)$ choose the first positive layer multiple
$l\ge vr$. We have $vW_r\le W_l$. Reconnect the moved endpoint
to the old cut height there. This is feasible since its slope
changes by at most $u_l=o(1)$. Both piece minima have absolute
reduced cost at most $D_B(1+r/l)^{\gamma p_1}Q_l$ by the joined
bounds and \eqref{sp:power}, at most $D_B(v+L/r)^\alpha Q_r$
after enlarging $D_B$. Compare in both directions. For larger
$v+L/r$ use the cost bound.
\end{proof}

The same estimates give the lower bound
\begin{equation}\label{l:short}
                       -D_B(v+L/r)^\alpha
\end{equation}
for short pieces with endpoints in the square. For cuts at positive
time separation and the same offset up to rounding there is a
matching upper bound.
With one jump as in Definition~\ref{i:options}, split at the jump
and include both heights. Its scaled size is
$d/W_r\le C(L/r)^{2\rho}$. The same path estimates hold using the
larger control variable of the fields involved. For \eqref{l:short}
first restrict to nonpositive costs to bound the two jump heights.

\begin{lemma}\label{l:ends}
With overwhelming probability each site in $[-n^4,n^4]^2$ can be
joined from the previous cut and to the next cut at rounded heights
on its line of slope $\theta$, with offset bounded by $P_* W_L$
and reduced cost at most $P_* Q_L$. This includes a polynomial
list of fixed modifications.
\end{lemma}
\begin{proof}
At each positive time distance $l$ round the required displacement
to the nearest integer in $[0,l]$. For $l=0$ use the empty path.
Apply the central point estimate and \eqref{l:lin} on both sides
of the greatest offset and sum the probabilities with polylogarithmic
parameters. Bounded durations use \eqref{ct:total}. Thus at radii
in \eqref{l:radii} these connections cost $o(1)$ in scaled units,
and have scaled displacement $o(1)$. They extend the bounded
connection assertion to sites within layers at fixed positive
scaled time separation.
\end{proof}

\begin{proposition}\label{l:whole}
Use primes for units and tangent at $\theta_q$. With overwhelming
probability on all intervals of layers in $[0,N]$ from starts
of height at most $n^3$ in modulus, every path of slack at most
$(\log n)^{A_0}Q'_{s_0}$ from its start to a free terminal at price
$-qj$, for fixed $A_0$ and $s_0\ge L$, has on each portion between
cuts of length $s\ge s_0$
\begin{equation}\label{l:all}
          |P'|\le P_* W'_s,\qquad |A'|\le P_* Q'_s .
\end{equation}
For $s_0=L$ all visits within a layer are within $P_* W'_L$
of its initial line. For lengths up to $n$ the assertions hold
also in unprimed units.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{l:one} on the full interval with the line through
each start, at polylogarithmic parameters. The central trial gives
the cost bound at full length. As in Proposition~\ref{l:compact}
splitting controls offsets and all subpath costs in these units.
All cut slopes are close to $\theta_q$ since $P_*Q'_N=o(L)$.
Double any specified portion on either side while possible.
At stopping it has at least a third of the full duration. Iterate
\eqref{l:iterate} backwards, since the normalized slack and errors
are polylogarithmic. This gives the offset bound and then the cost
bound by replacement, \eqref{l:up} and \eqref{l:shape}. Apply
\eqref{l:lin} to split within individual layers when $s_0=L$.
Use \eqref{h:tilts} to return to unprimed units since
$s|\theta_q-\theta|\le C W_s$ for $s\le n$ and the corresponding
linear forms differ on these displacements by at most $P_* Q_s$.
For a fixed option translate its independent future to undo the
jump. The straightened field has the product law, with a constant
terminal price correction. In the original coordinates the free
jump contributes at most $d$ to the absolute offset of any portion.
Take a union over polynomially many fixed options.
\end{proof}

\begin{lemma}\label{l:center}
At $r$ in \eqref{l:radii} suppose $Z_r\le Z$.
Consider an ordinary path within $B Q_r$ of optimal for its
endpoints visiting a cut $o'$ with $|u(o')|\le1$, $|y(o')|\le R$.
On a given side assume that it extends at least $2s_*$ from $o'$
where $s_*=r n^\upsilon$, $0<\upsilon<\lambda_1/2$, and that
at cut distances $s\in[s_*,2s_*]$ the offsets relative to $o'$
are at most $(\log n)^{A_0} W_s$.
Up to distance $Br$ on that side the scaled heights and absolute
subpath costs are bounded and the motion over time $v\le1$ is
bounded by $C(v+L/r)^\alpha$, with constants depending only on
the law, slope interval and fixed $B,Z,R,A_0$.
\end{lemma}
\begin{proof}
Double a layer multiple $l\in[r,2Br]$ to distance $s\in[s_*,2s_*]$.
The given far offset has relative slope $o(1)$ by \eqref{low:pre}.
Use Lemma~\ref{l:joined} at radius $2s$ and replacement.
The total cost is at most $P_*(s/r)^\gamma Q_s$. The linear
test at maximum height gives polynomially bounded offsets.
Lower tests on the complements now give an upper bound on every
piece. The costs and additive errors are bounded by
$P_*(N_*/L)^{2\gamma} Q_{N_*}=o(L)$, so all cut slopes lie in the
required small range. With $X_j$ denoting absolute offset from
$o'$ in units $W_j$, apply \eqref{l:iterate} at each length $j$
using time radius $3j$ for the tests. This gives
\[
 X_j\le \rho_2 X_{2j}+C(j/r)^\gamma
       (1+\log(2+X_j+X_{2j}))^C .
\]
Absorbing a small multiple of $X_j$ and $X_{2j}$ yields
$X_j\le\rho_3 X_{2j}+C'(j/r)^{2\gamma}$.
Iteration gives bounded $X_l$ since $2^{2\gamma}\rho_3<1$ and the
last term of polylogarithmic size is multiplied by a negative
power of $n$. Take a cut just beyond $Br$, apply \eqref{l:up} and
replacement, and use Proposition~\ref{l:compact}. The second-half
version of \eqref{l:iterate} covers the other side.
\end{proof}

For centers at least $3rn^\upsilon$ from each end, the conclusion
holds with overwhelming probability simultaneously for the two
ordinary priced problems with slack $Q_r$ and such a visit.
At their selected start the same slack is valid. Apply
Proposition~\ref{l:whole} with $s_0=r$ and \eqref{h:tilts}.
\section{Localizing two prefixes}\label{e:sec}

We use the preceding spatial bounds. This section
and the next two adapt \cite[Sections~26--28]{P}. Here paths share
a random input when they pay at the same site. In a time interval
$[u,v]$ the paying rows are $(u,v]$. All boxes below use this
convention. In particular a prefix through a cut includes its
arrival, whereas a suffix from that cut does not.

Consider the two optimization problems on the same strip given by
\begin{equation}\label{e:value}
 U_J^*=\inf_{\pi:a\to b}\{f_J(a)+A(\pi)+g_J(b)\},\qquad J=1,2.
\end{equation}
Prices at the two faces are separate and can be $+\infty$.
We require finite infima and measure each
path's slack from its own infimum. Let $r$ be a multiple of $L$
with $r/L$ large, within the range of the geometric estimates.
Take a finite set $\mathcal Z$ of cut sites $z=(u,y)$ at time distance
at least $20r$ from the exterior faces, at most $D_*$ per rectangle
of dimensions $r,W_r$ in time and offset. Write
\begin{equation}\label{e:box}
 P_z(v)=P(v-z),\qquad
 \mathcal B_z=\{v:u\le v_1\le u+r,\ |P_z(v)|\le4W_r\}.
\end{equation}
At a fixed $C_0\ge10$, let $E_z(C_0)$ require one path for each
problem with the following properties.
\begin{enumerate}
\item Each slack is at most $C_0 Q_r$. The prefixes through time
$u-4r$ have disjoint paying sites.
\item Both paths stay in $|P_z|\le C_0 W_r$ from time $u-20r$
through $u+20r$.
\item On path $J$ denote the sites at $u-2r,u+2r$ by $a_J,b_J$.
The intervening reduced cost is at least $-C_0 Q_r$. Every site $v$
of $\mathcal B_z$ admits connections $a_J\to v$ and $v\to b_J$
of reduced cost at most $C_0 Q_r$ each within $|P_z|\le C_0 W_r$.
\end{enumerate}

\begin{proposition}\label{e:moment}
Fix the rewards outside the union of the boxes and the prices,
which may depend on these exterior data. Inside the union take
independent rewards of the original law. For every integer $j\ge1$
and $\epsilon>0$ there are tests $G_z$ depending only on rewards
in the individual boxes, specified independently of the exterior,
prices and other boxes, such that
\begin{equation}\label{e:mom}
 \mathbb P(G_z)\ge1-\epsilon,\qquad
 \mathbb E\left(\sum_{z\in\mathcal Z}
 {\bf1}_{E_z(C_0)\cap G_z}\right)^j\le C.
\end{equation}
The constants and lower thresholds on $n,r/L$ may depend on
$C_0,D_*,j,\epsilon$, the law and the fixed slope compact.
\end{proposition}

\subsection{Forcing a single large saving}

A saving means the negative of the reduced cost. For a prescribed
line of slope $\theta$ and duration $l$ a positive multiple of $L$,
with probability at least $c_1>0$ a path between either pair of
rounded endpoints at distance at most one from this line satisfies
\begin{equation}\label{e:trial}
 A(\pi)\le-c_1 Q_l,\qquad
 \text{absolute offset from the line throughout}\le C_1 W_l.
\end{equation}
Indeed Theorem~\ref{low:natural} gives the cost at the actual chord
slope. Changing the slope by $O(1/l)$ leaves the scale comparable
by \eqref{up:change} and changes the centering by $O(1)$. Apply
Lemma~\ref{a:control} with a large fixed constant to bound the range.
All times here are directed, so no cost is incurred on cutting at layers.

Take a band of consecutive layers starting at $u$ of total duration
at most $r/2$. Inside it use the three offset bounds
\[
 P_0:\ |P_z|\le W_r,\qquad
 P_+:\ |P_z|\le W_r+2,\qquad
 P_1:\ |P_z|\le3W_r.
\]
Use $P_+$ to separate the first entrance from the first altered
arrival. A segment in a region may start and end at any of its sites.

\begin{lemma}\label{e:make}
Given $M_0\ge1$ and $\xi>0$ there is a choice of band and a rule
increasing rewards only in $P_0$, using their old values and fresh
randomness, with bounded output density relative to the product law.
There are $H_{\max}$ and a deterministic $h\in[2M_0Q_r,H_{\max}Q_r]$
with the following property. On an input test $G_z^*$ in $P_1$ of
probability at least $1-\xi$, the modified field satisfies the
following simultaneously with conditional probability at least $1/2$.
\begin{enumerate}
\item Some segment in $P_0$ saves at least $h$, and every segment
in $P_1$ saves at most $H_{\max}Q_r$.
\item No two segments in $P_1$ with disjoint paying sites both save
at least $h-M_0Q_r$.
\item Between $P_+$ and $|P_z|\ge 3W_r-2$ in either order every
segment staying in $P_1$ costs at least $4H_{\max}Q_r$ in reduced units.
\end{enumerate}
All bounds are uniform once $M_0,\xi$ are fixed.
\end{lemma}
\begin{proof}
Choose large constants $B,D$ and an integer $k$ in that order.
For an integer $J$ depending only on $B$ let $s$ be the largest
multiple of $JL$ with $DkW_s\le W_r$. By Theorem~\ref{low:natural},
$s$ is at least a fixed multiple of $r$ for large $r/L$, and
$W_{s+JL}/W_s\le1+JL/s$. Thus
\[
 Dk W_s\le W_r\le2Dk W_s,\qquad
 ks\le r/D,\qquad
 \sqrt{k/(2D)}\le k Q_s/Q_r\le\sqrt{k/D}.
\]
Use the band of length $ks$. Let $F(a)$ be the probability of a
segment in $P_0$ saving at least $ak Q_s$. For $B\le a\le2B$,
\[
 e^{-C_B k}\le F(a)\le e^{-c_2 k},
\]
with constants independent of $D$ for $k$ large depending on $D$.
For the upper bound use the span estimate following
Proposition~\ref{sp:walk} at scale $s$ with parameter one, taking
$B$ above its constant. Polynomial factors in $D,k$ are absorbed.
For the lower bound concatenate $kJ$ independent trials
\eqref{e:trial} at duration $s/J$ on the central line, using the same
rounding on common rows. Their total saving is at least
$c_1 k\sqrt J\,Q_s$. Fix $J$ large enough. They fit inside $P_0$.

Apply the span estimate again in $P_1$ with a parameter large
depending on $C_B$. Except with probability $e^{-3C_B k}$ all
segments there have cost at least $-B_1 k Q_s$, where $B_1\ge2B$
is independent of $D$. Choosing $D$ large after $B_1$, every
segment of transverse span at least $W_r/2$ then costs at least
$8B_1 k Q_s$. Shorter transverse ranges fit into one of a bounded
number of integer translates of $P_0$ at spacing $\lfloor W_r/2\rfloor$.
Consequently the probability of a saving of $ak Q_s$ in $P_1$
is at most $C F(a)+e^{-3C_B k}$.

Divide $[B,2B]$ into a sufficiently large fixed number of equal
subintervals of length $\eta$. On some such interval ending at $a$
the increase of $-\log F$ is at most $c_2 k/2$, whence
$F(a-\eta)^2\le e^{-c_2 k/2}F(a)$. Take $h=ak Q_s$ and
$H_{\max}=B_1\sqrt{k/D}$. For $k$ large, $h\ge2M_0Q_r$ and
$\eta k Q_s\ge M_0Q_r$. Condition the field on the event defining
$F(a)$. The span estimates give the first and third conclusions with
conditional failure probability at most $e^{-2C_B k}$. By BK, failure
of the second has conditional probability at most
\[
 \frac{(C F(a-\eta)+e^{-3C_B k})^2}{F(a)}\le C'e^{-c_3 k}.
\]
Take $k$ large to make the total less than $\xi/2$.
The conditioning event is increasing in the finite set of rewards
in $P_0$. Reveal these sites in a fixed order and use the same
uniform quantile for the original law and the conditional law given
success and the preceding output values. The latter stochastically
dominates the former since its likelihood is increasing in the next
reward. Uniform quantiles can be recovered from the continuous input
law. The output density is bounded by $1/F(a)$.
Take $G_z^*$ to require conditional success probability at least
$1/2$ given the input. This test is local to $P_1$ and Markov's
inequality gives the claim.
\end{proof}

\subsection{Counting where the first intersection is forced}

Let $F_z(C_0)$ require the first two items defining $E_z(C_0)$
with slack enlarged to $8C_0Q_r$ but with the same location bound,
and also that \emph{every} pair of paths, one per problem, within
that slack share a paying site in $\mathcal B_z$.
Deterministically,
\begin{equation}\label{e:mult}
 \sum_z{\bf1}_{F_z(C_0)}\le C(C_0,D_*).
\end{equation}
For two qualifying times $u\le u'$, the later disjoint prefixes force
$u'-u\le5r$. The earlier witnesses must meet in the later box, hence
the offset centers differ by at most $(C_0+4)W_r$. Apply packing.

Set $B_0=C_0Q_r$ and use Lemma~\ref{e:make} with $M_0=100C_0$.
Suppose $E_z(C_0)$ holds and the modification succeeds. For either
problem let $U,U'$ be the old and new infima and $l_*,r_*$ the old
witness costs to $a_J$ and from $b_J$, including the exterior prices.
Then $l_*+r_*\le U+2B_0$. Every old prefix to a box site costs at
least $U-r_*-B_0$ and every suffix from one costs at least
$U-l_*-B_0$, by the given connections. Also any old segment
between box sites costs at least $-4B_0$, by inserting it between
the two connections.

Let $H$ be the largest new saving between two $P_+$ sites within
$P_1$. Then $200B_0\le h\le H\le H_{\max}Q_r$.
Any new segment between $P_+$ sites that leaves $P_1$ has
nonnegative cost. To see this, divide at successive visits to $P_+$.
For an excursion leaving $P_1$, stop just before the first exit and
restart at the first site back inside after the last outside visit.
The two end pieces each cost at least
$4H_{\max}Q_r$ by the third test, since a step changes offset by at
most one. The intervening piece has no altered arrival and costs at
least $-4B_0$. With $j\ge1$ such excursions the rest consists of
at most $j+1$ pieces inside $P_1$, proving the assertion.

A path hitting $P_+$ pays unchanged costs to its first visit and
from its last, since the first site is on row $u$ or too far from the
center to have changed. Paths missing $P_+$ have unchanged costs
throughout. The prefix and suffix bounds, and the trial obtained
by routing the old witnesses through the maximizing segment, give
\begin{equation}\label{e:cost}
 U-4B_0-H\le U'\le U+4B_0-H.
\end{equation}
The trials retain the disjoint prefixes and the location bounds.
Every path of slack at most $8B_0$ must save at least
$H-16B_0\ge h-M_0Q_r$ from first to last visit to $P_+$ and must
stay in $P_1$ in between. Thus the second test forces intersection,
giving $F_z(C_0)$. Furthermore every old $E_w(C_0)$ gives a new
$E_w(C_0')$ with $C_0'=H_{\max}+10C_0$. Indeed by monotonicity and
\eqref{e:cost} the total cost drop of either old witness is at most
$H+5B_0$, which bounds the drop on every piece as well.

\begin{proof}[Proof of Proposition~\ref{e:moment}]
Induct on $j$, taking the zeroth moment to be one. Use the
modification with $\xi=\epsilon/2$ and take the tests $G_z^-$ for
moment $j-1$, constant $C_0'$ and error $\epsilon/2$ (vacuous at
order zero). Set $G_z=G_z^*\cap G_z^-$ and let $Z$ count the
successes $E_z(C_0)\cap G_z$. Let $Z^-$ count successes with
$C_0',G_z^-$. For each counted $z$ the change succeeds conditionally
with probability at least $1/2$, producing $F_z(C_0)$ and a new
$Z^-$ at least the old $Z$ minus a packing constant $C_4$. Indeed
only intersecting boxes can lose their local test. By the density
bound and \eqref{e:mult},
\[
 \mathbb E Z^j\le C\sum_z
 \mathbb E[{\bf1}_{F_z(C_0)}(Z^-+C_4)^{j-1}]
 \le C'\mathbb E (Z^-+C_4)^{j-1}.
\]
The last expectation is bounded by induction.
\end{proof}

We will use the following consequence for nested boxes. Given exterior
information $\mathcal H$ as above and $\mathcal H_z\supseteq\mathcal H$,
let $I_z={\bf1}_{E_z(C_0)\cap G_z}$ with tests for the second moment.
For any event $B$ and $\gamma_0>0$,
\begin{equation}\label{e:project}
 \sum_z\mathbb P\{\mathbb E[I_z{\bf1}_B\mid\mathcal H_z]\ge\gamma_0
            \mid\mathcal H\}
 \le C\gamma_0^{-1}\mathbb P(B\mid\mathcal H)^{1/2}.
\end{equation}
Use the tower property then conditional Cauchy--Schwarz.

\section{Encounters at a cut}\label{o:sec}

Use two problems \eqref{e:value} with deterministic prices and product
rewards, with $N\le3n^{1.01}$ a multiple of $L$. Take dyadic radii
$\mathcal D(\lambda_1,\lambda_2)$ as in \eqref{l:radii}, and put
\begin{equation}\label{o:scale}
 0<\upsilon<\lambda_1/2,\qquad R_*=2 n^{1-\lambda_1+\upsilon},
 \qquad P_n^*=(\log n)^{A_0},\quad A_0\ge1.
\end{equation}
Consider $o=(iL,jd)$ with $|jd|\le n^3$ and time distance at least
$R_*$ from either end. Call $o$ an \emph{encounter} if some pair of
paths, one in each problem, meets all three requirements below.
\begin{enumerate}
\item Both slacks are at most $P_n^* Q_L$ and their prefixes through
$iL$ have disjoint paying sites.
\item Both offsets $|P_o|$ there are at most $P_n^* W_L$.
\item At every cut at time distance $s\in[L,R_*]$ from $iL$, both
offsets $|P_o|$ are at most $P_n^* W_s$.
\end{enumerate}
Denote the set of encounters by $\mathcal E$.

Fix $T_0\ge4$ integral, $D_0\ge1$ and $0<\tau<1/4$. Test the two
problems \emph{separately} at radius $r$ about $o$. In each consider
the paths satisfying
\begin{equation}\label{o:walks}
 \text{slack}\le\sigma Q_r,\qquad
 |P_o(v)|\le D_0 W_r\quad (|v_1-o_1|\le(T_0+4)r).
\end{equation}
A radius passes if, in the time interval $[o_1-T_0r,o_1+T_0r]$,
their height diameter at every cut is at most $\tau W_r$, and
each two share a paying site in every subinterval of whole layers
of length at least $\tau r$, for each problem.

\begin{theorem}\label{o:count}
Uniformly over the prices, for every fixed integer $j\ge1$ and
$\epsilon>0$,
\begin{equation}\label{o:total}
 \mathbb E|\mathcal E|^j\le C_{j,\epsilon}n^\epsilon .
\end{equation}
Given $\delta>0$, some $\sigma,c_1>0$ give
\begin{equation}\label{o:many}
 \mathbb E\#\{o\in\mathcal E:\text{more than }\delta|\mathcal D|
          \text{ radii fail at }o\}\le C n^{-c_1}.
\end{equation}
\end{theorem}

\begin{proof}[Proof of \eqref{o:total}]
For sufficiently small $\vartheta>0$ use the auxiliary list
\[
 \{r=2^a L:n^{19/20+\vartheta/10}\le r\le n^{19/20+\vartheta/5}\}.
\]
It is below the original list by a power of $n$.
At each such radius associate to $o$
the site $z=(u,y)$ with
\[
 u=r\lceil o_1/r\rceil+2r,\qquad
 y\ \text{nearest to }o_2+\theta(u-o_1)
           \text{ on the mesh }\lfloor W_r\rfloor\mathbb Z.
\]
Use each distinct grid site once at that radius. The packing
bound holds with an absolute constant.

For any fixed $D'>0$, except with probability $O(n^{-D'})$,
the frequency estimate of Lemma~\ref{l:freq} and the within-layer
connections of Lemma~\ref{l:ends} hold simultaneously at every $o$,
with at least three quarters of these radii having $Z_r\le Z$
for a sufficiently large fixed $Z$. At such a radius an encounter
gives $E_z(C_0)$ for fixed $C_0$. In fact $u-4r\le o_1$, and
the slack and central offsets are $o(Q_r),o(W_r)$.
The third encounter requirement gives the far cut bound in
Lemma~\ref{l:center} on both sides, increasing the logarithmic exponent
by one since offsets are measured from the actual visit in that lemma.
Slack at fixed endpoints cannot exceed priced slack. Thus
Lemma~\ref{l:center} controls the paths and subcosts up to $u\pm20r$.
Proposition~\ref{l:compact} and Lemma~\ref{l:ends} supply the upper
connections to every box site, including sites inside layers.
Their time lengths are at least $r$ so the required displacements
are feasible for large $n$ since $W_r=o(r)$ and the slope is interior.

Use Proposition~\ref{e:moment} with moment $j$ and error $\xi$.
For fixed $o$ its tests at the chosen sites are independent, since
the paying rows lie in the disjoint intervals
$(o_1+2r,o_1+4r]$. For a list of length $b\ge c_\vartheta\log n$ the
probability of failing at least half is at most $(2\sqrt\xi)^b$.
Choose $\xi$ small and sum over at most $n^5$ locations. Except with
probability $O(n^{-D'})$ every encounter gives a counted success
somewhere. One grid site accounts for at most
$C(1+r/L)(1+W_r/W_L)\le C n^{2\vartheta/5}$ locations, by
Theorem~\ref{low:natural} and $d=\lfloor W_L\rfloor$.
Integrate \eqref{e:mom} over the exterior. The triangle inequality
in $L^j$ now bounds $\||\mathcal E|\|_j$ by
$C n^{2\vartheta/5}\log n+C n^{5-D'/j}$. Choose $\vartheta$ small
and $D'$ large in terms of $j,\epsilon$.
\end{proof}

In particular, by Cauchy--Schwarz, for each fixed $b>0$,
\begin{equation}\label{o:rare}
 \mathbb P(B)\le C n^{-b}
 \quad\Longrightarrow\quad
 \mathbb E[|\mathcal E|{\bf1}_B]\le C_b n^{-b/4}.
\end{equation}

\subsection{Localization inside a cylinder}

For time length $s\le N_*$ a multiple of $L$, keep sites with
$|Y|\le D W_s$, where $Y$ denotes offset from a fixed line of slope
$\theta$, possibly $D=\infty$. Minimize reduced cost plus an arbitrary
deterministic price on the endpoint pair of a crossing within the
cylinder. Assume a finite attained optimum, and take the test to be
vacuous when there is no finite crossing. Among paths within $v Q_s$
of the optimum keep only those with
\begin{equation}\label{o:inside}
 |Y|\le\min(H,D-H^{-1})W_s\ \text{throughout},\qquad
 A(\pi)\le H Q_s.
\end{equation}

\begin{lemma}\label{o:cylinder}
For some fixed $\Gamma$, when $H$ is sufficiently large,
$s/L\ge H^\Gamma$ and $0\le v\le H^{-\Gamma}$,
the following hold with probability at least $1-C/H$ in
$[s/H,s-s/H]$. At every cut the heights of all retained paths
have diameter at most $W_s/H$, and every pair shares a paying site
on every subinterval of whole layers of length at least $s/H$.
The bound holds conditionally on exterior data determining the prices.
\end{lemma}
\begin{proof}
Extend the interior field independently to the full lattice to use
the unrestricted controls. Proposition~\ref{a:compare} applies in
any box inside this cylinder, since the changed sites are local and
all substitute paths are directed between their prescribed endpoints
inside that box. Neither exterior continuation nor exterior price
is changed.

Let $\gamma$ be the exponent in Propositions~\ref{a:compare}
and~\ref{a:twin}. Fix $G>4/\gamma$ and set
\[
 m_2=\lceil H^G\rceil,\qquad J=H^{2G+3},\qquad M_1=\lceil J^{40}\rceil.
\]
By Lemma~\ref{a:control}, except with probability $C e^{-cH}$ all
retained paths have motion over $2s/M_1$ at most
$CHM_1^{-1/10}W_s<W_s/(100J)$ and subcosts at most $CHQ_s$.
Partition the time range into $O(M_1)$ bands with lengths
$l\in[s/(2M_1),2s/M_1]$ between cuts. At any row with separation
greater than $W_s/J$, a box in that band with
$R W_l=W_s/(10J)$ contains one crossing in its inner half, while the
other avoids the whole box of half-width $2R W_l$.
Use a transverse mesh $W_s/(100J)$ with $O(HJ)$ centers.
The margin in \eqref{o:inside} keeps the box inside the cylinder.
By Theorem~\ref{low:natural},
\[
 1\le R\le C M_1,\qquad
 R Q_l=Q_s^2/(10J Q_l)\ge c J^3 Q_s.
\]
The avoiding infimum, measurable off this box, lies within $vQ_s$ of
the optimum on this event. Set the exterior test value to zero
if no finite avoiding competitor exists. In Proposition~\ref{a:compare} take $m=\lceil J^{C_1}\rceil$
with $C_1$ so large that $R\le m^\gamma$ and
$M_1 HJ m^{-\gamma}\le H^{-1}$, then choose $\Gamma$ so
$l\ge C_0m$ and $vQ_s\le Q_l/(20\sqrt m)$. Use the latter threshold
also when $v=0$. This bounds the probability of such a separation
at \emph{any} row by $C/H$.

Use $O(H)$ subintervals between cuts of lengths $l\asymp s/H$, so
that every interval in the intersection test contains one. With the
preceding estimates the endpoint offsets in units $W_l$ are at most
$C H^2$ and costs in units $Q_l$ at most $C H^{3/2}$, both below
$m_2^\gamma$. The separation is at most
$W_s/J\le C H W_l/J\le m_2^{-2}W_l$. Increasing $\Gamma$ gives
$l\ge C m_2^2$. Proposition~\ref{a:twin} bounds the remaining
failure probability by $C H\exp(-c m_2^c)$. These arguments use
only the original law inside the cylinder.
\end{proof}

\subsection{Replacing a smaller cylinder}\label{o:resample}

Take $T=T_0+2$. At $r\in\mathcal D$ round to a grid site
$z=z_r(o)=(u,y)$ as above, now \emph{without} the forward shift, with
\begin{equation}\label{o:grid}
 |u-o_1|\le r/2,\qquad |P_z(o)|\le W_r .
\end{equation}
Let $\mathcal C_z$ be the cylinder
\[
 |v_1-u|\le Tr,\qquad |P_z(v)|\le D W_r,
\]
and let $\widehat{\mathcal C}_z$ have half-width $(D+1)W_r$
instead. We take $D>10T$ sufficiently large below.
Write $\mathcal H_z$ for all data outside the paying sites of
$\mathcal C_z$. For $E_z(C_0)$ and $G_z$ use radius $Tr$.
Their test box is wholly resampled when resampling $\mathcal C_z$
since $W_{Tr}\le T W_r$. The packing bound in the new units depends
only on $T$. End distances are sufficient for large $n$.

We first specify regular radii. Except with probability $C n^{-20}$,
simultaneously at every fine location the following hold outside an
arbitrarily small prescribed fraction of $\mathcal D$.
\begin{enumerate}
\item Encounter witnesses on $[u-30Tr,u+30Tr]$ have offsets from
$z$ at most $C W_r$ and absolute subcosts at most $C Q_r$.
\item On $[u-Tr,u+Tr]$ all paths in \eqref{o:walks} with
$\sigma\le1$ have offsets at most $(D_0+2)W_r$, absolute subcosts
at most $C Q_r$, and motion at times separated by $vr\le r$ at most
$C(v+L/r)^\alpha W_r$.
\end{enumerate}
These follow from Lemmas~\ref{l:freq}, \ref{l:center} and
Proposition~\ref{l:compact}, applying the latter first to the minimum
between the two cuts and then using the slack. Take $D$ greater than
ten times both offset constants. Impose also the upper connections
from each site in the range in item 1 at time $u-2Tr$ to every
site of $\widehat{\mathcal C}_z$, and from every such site to
the corresponding range at $u+2Tr$. Require reduced costs at most
$C_D Q_r$ and offsets at most $C_D W_r$. These follow from the same
compact estimates and Lemma~\ref{l:ends}.

At a regular radius require that replacing $\mathcal C_z$ yields
both of the following properties with conditional probability at least $9/10$.
\begin{enumerate}
\item[(i)] The same upper connections, with the same enlarged bounds.
\item[(ii)] Every segment between sites in $\widehat{\mathcal C}_z$
has cost at least $-C_D Q_r$, even if it leaves this region.
The same holds for every segment between $u-2Tr$ and $u+2Tr$
with endpoints in the offset range in item 1.
\end{enumerate}
To verify the frequency of this requirement, use a single independent
field for all the replacements. At fixed $o$ let $\omega_r$ be the
environment after its replacement at radius $r$. In the shell
construction of \eqref{l:shell} use
\[
 V_I=\max_{r\in\mathcal D}
      C(h_I,r)^{-\lambda/2} Z_I(\omega_r).
\]
These have uniform stretched exponential tails by summation over the
dyadic radii. They are independent across $I$, because both fields
are independent in disjoint time intervals. Apply the proof of
Lemma~\ref{l:freq} with exponent $\lambda/2$ since
$Z_r(\omega_r)\le\max_I C(h_I,r)^{-\lambda/2}V_I$.
Proposition~\ref{l:compact}, \eqref{l:short} and the within-layer
estimates, with polynomial unions for the latter, give (i)--(ii)
jointly except on an arbitrarily small fraction, with any prescribed
power saving in probability. If a fraction $\delta_1$ of the conditional
failure probabilities exceed $1/10$, the conditional probability that
more than $\delta_1/20$ of the tests fail is at least $\delta_1/20$.
Apply the joint bound at this smaller fraction and sum over $o$.

\begin{lemma}\label{o:renew}
At a regular radius of an encounter, on (i)--(ii) the two infima
change by at most $C_1Q_r$ and $E_z(C_0)$ holds after replacement,
for a fixed $C_0$. An old path of slack $b$ can be restored to slack
at most $b+C_2Q_r$ keeping either the prefix to its first visit to
$\widehat{\mathcal C}_z$ or the suffix from its last visit there.
A path missing the enlarged cylinder can be kept unchanged.
The constants are independent of $\sigma\le1$.
\end{lemma}
\begin{proof}
As above let $l_*,r_*$ be the two exterior costs of an old encounter
witness through $u-2Tr$ and from $u+2Tr$, including prices. Their sum
differs from the old infimum by at most $C Q_r$ by item 1 and the
encounter slack. Every old prefix ending in the enlarged cylinder
therefore costs at least $U_J^*-r_*-C_D Q_r$, and every suffix from
there at least $U_J^*-l_*-C_D Q_r$. These bounds persist for a
prefix to first entrance or a suffix from last exit, since their
paying sites are unaltered. In particular the first entrance is on
the unpaid initial face or at offset greater than $D W_r$.
Apply (ii) between these two visits for the lower bound on the new
infimum. For the upper bound use (i) to connect the two old exterior
pieces through a central site. Items 1, (i) and (ii) give all
conditions for $E_z(C_0)$, since $u-4Tr\le o_1$.
To keep a prefix, connect its last site to the old witness at
$u+2Tr$ using (i), replacing a suffix whose old cost was at least
$U_J^*-l_*-C_D Q_r$. The suffix case uses the other connection.
\end{proof}

Fix this $C_0$ and take tests for the second moment with error $1/10$.
Write $I_z={\bf1}_{E_z(C_0)\cap G_z}$. The entire test $G_z$ is
resampled, so $G_z$ and (i)--(ii) hold with probability at least
$4/5$. In particular at a regular radius of an encounter,
\begin{equation}\label{o:out}
 \mathbb E[I_{z_r(o)}\mid\mathcal H_{z_r(o)}]\ge1/2.
\end{equation}
Conditional expectations here can be taken by integration of the
remaining independent coordinates.

\subsection{Detecting failures outside a smaller cylinder}

Given $\mathcal H_z$, price the crossings of $\mathcal C_z$ by the
optimal arrival to the first face and the optimal continuation from
the last, separately for each problem. Unreachable endpoints have
price $+\infty$. Discard endpoint pairs that cannot be joined inside.
A prefix or suffix infimum at a usable endpoint cannot be $-\infty$,
by finiteness of the unrestricted infimum and concatenation with a
finite completion. Thus one minimizes over a finite set of endpoint
pairs with exterior prices, or there are no finite crossings.

Among crossings within $2\sigma Q_r$ of this constrained minimum
require reduced cost at most $M_0 Q_r$ and offset at most $(D-1)W_r$
throughout. On the interval $[u-(T_0+1)r,u+(T_0+1)r]$, test these
crossings for diameter at cuts at most $\tau W_r/2$. Within each
problem require each pair of crossings to share a paying site in
every interval of whole layers of length at least $\tau r/5$.
Write $B_z$ for failure for either.
Given $M_0$ and $\xi>0$, for small enough $\sigma>0$ and then large $n$,
\begin{equation}\label{o:prob}
 \mathbb P(B_z\mid\mathcal H_z)\le \xi .
\end{equation}
Indeed apply Lemma~\ref{o:cylinder} at $s=2Tr$ with half-width
$DW_r/W_s$. Choose $H$ sufficiently large for both fixed margins,
the two tests and the error, then $2\sigma\le H^{-\Gamma}$.

\begin{lemma}\label{o:project}
Fix $M_0$ sufficiently large, then $\sigma$ and then a sufficiently
large $B_*$. Suppose $o\in\mathcal E$, $r$ is regular but fails
the test at $o$, and $r'\le r/B_*$ is also regular. With
$z=z_r(o)$ and $w=z_{r'}(o)$ we have $\mathcal C_w\subset\mathcal C_z$
and
\begin{equation}\label{o:child}
 \mathbb E[I_w{\bf1}_{B_z}\mid\mathcal H_w]\ge1/2 .
\end{equation}
\end{lemma}
\begin{proof}
Nesting follows by \eqref{o:grid} and Theorem~\ref{low:natural}.
For a diameter failure within $r'$ of the smaller time interval
or inside it, move the offending cut to just before that interval.
The motion in item 2 over at most $(2T+5)r'$ retains separation
greater than $\tau W_r/2$ in the larger test interval for $B_*$
large. Keep other offending cuts. An interval witnessing no common
payment has a subinterval of whole layers of length at least
$\tau r/5$ on one side of the smaller interval.

Resample $\mathcal C_w$ imposing (i)--(ii) there and $G_w$.
Use Lemma~\ref{o:renew} keeping the side of the failure for both
paths. The restored paths have slack at most
$\sigma Q_r+C_2 Q_{r'}\le2\sigma Q_r$ for $B_*$ large.
On the larger interval the old path pieces and encounter witnesses
obey items 1 and 2, and the new connections cost at most $C_D Q_{r'}$
and have offset at most $C_D W_{r'}$ from $w$. Hence the crossings
have cost at most $M_0 Q_r$ and stay within $(D-1)W_r$ for $M_0$
large independently of $\sigma$, then $B_*$ large. Indeed keep
the same encounter witnesses at both radii. Take $M_0$ larger
than the sum of the two old-piece bounds in units of $Q_r$ plus one. After
choosing $\sigma$, increase $B_*$ until the new connection fits
the height margin, costs at most $Q_r$, and $C_2Q_{r'}\le\sigma Q_r$.
Optimizing the
two exterior prices cannot increase slack, since the constrained
minimum is at least the unrestricted one. These crossings witness
$B_z$, and $I_w=1$ by replacement, giving \eqref{o:child}.
\end{proof}

\begin{proof}[Proof of \eqref{o:many}]
Assume $0<\delta<1$ and allow a fraction less than $\delta/4$ of
irregular radii. Denote the indicators of \eqref{o:out} and
\eqref{o:child} by $D_z$ and $D_{z,w}$, respectively.
At two fixed successive radii of a descending list with ratios
at least $B_*$, \eqref{e:project} gives
\[
 \sum_z\mathbb E D_z\le C_3,\qquad
 \sum_{w:\mathcal C_w\subset\mathcal C_z}
     \mathbb E[D_{z,w}\mid\mathcal H_z]\le C_3\sqrt{\xi}.
\]
For the second inequality the small test boxes are inside
$\mathcal C_z$. Condition first off their union in \eqref{e:mom},
then on $\mathcal H_z$ and apply \eqref{o:prob}. The event $B_z$
is the same for all children, and $C_3$ is independent of
$\sigma,B_*$. Since each initial segment of the tests is measurable
outside the last cylinder of that segment, conditioning successively
bounds the expected number of tested nested sequences with $m+1$
radii by $C_3(C_3\sqrt\xi)^m$.

Take $\xi$ with $2(C_3\sqrt\xi)^{\delta/4}<1/2$, then choose
$\sigma$ and $B_*$. Split the dyadic indices into residue classes
modulo a fixed $b$ with $2^b\ge B_*$. An encounter with the indicated
excess of failures has some class of size $j\ge c_b\log n$ with at
least $\delta j/2$ regular failures. These produce a nested sequence
with $m\ge\delta j/4$, among at most $2^j$ choices of indices.
Thus existence of such an encounter has probability at most
$C n^{-20}+C b\,2^{-c_b\log n}$. Use \eqref{o:rare} to finish.
\end{proof}

\section{Support of the layer response}\label{m:sec}

Return to the separation experiment of Section~\ref{i:sec}. A prime
denotes the tilt $\theta_q$, and $\delta=q-p$. By
\eqref{h:tilts} and Theorem~\ref{low:natural},
\begin{equation}\label{m:units}
 Q_L/Q\le C n^{-1/200},\qquad d/W\le C n^{-1/100},
 \qquad c n^{\zeta/10}Q\le Q_N'\le C n^{\zeta/2}Q .
\end{equation}
In particular $|\delta|d\le C Q_L$. Below $P_*$ denotes a
polylogarithmic factor allowed to increase from one estimate to
the next. All estimates with overwhelming probability apply
simultaneously to the polynomial lists specified, by choosing
large fixed logarithmic exponents.

\subsection{The change of a single layer}

\begin{lemma}\label{m:optional}
With overwhelming probability every fixed option of
Definition~\ref{i:options}, allowing all $|z|\le n^3$ and both
infinite cutoffs, has class minimum within $P_* Q_L$ of $M_J$.
For every lag with strict comparisons,
\begin{equation}\label{m:uniform}
 |V_i^\pm(b)-V(b)|\le P_* Q_L .
\end{equation}
For every fixed $B_1$ each optional path of value at most
$M_J+(\log n)^{B_1}Q_L$ stays within $[-n^2,n^2]$ in height,
and has transverse motion at most $P_* W_L$ in layer $i$.
Replacing that layer and deleting the displacement gives an
ordinary path of slack at most $P_* Q_L$, retaining the heights
immediately before the possible displacement at $i$ and immediately
after the possible displacement at $i+1$.
\end{lemma}

\begin{proof}
The height bound follows already from the allowed starts, duration
and one displacement. For a fixed option translate its independent
future to undo the displacement, including the modified layer when
the displacement precedes that layer. This leaves a product field
and shifts the terminal price by a constant of absolute value at
most $|\delta|d$. Proposition~\ref{l:whole} with $s_0=L$ applies
to all paths within the specified polylogarithmic multiple of $Q_L$
of their own option minimum, since the slack at their start is no
larger. In particular all have the stated layer motion.
For any fixed polylogarithmic bound on the relative displacement
in units of $W_L$ and any relevant starting row and height, both
the ordinary and modified layer minimum reduced costs are bounded
in absolute value by $P_* Q_L$. Indeed
Lemma~\ref{sp:window} and \eqref{sp:power} give this after a
polynomial union, since $P_* W_L=o(L)$.
Since $\theta$ stays in a fixed interior compact, these endpoints
are reachable even after an extra change by $d$. A comparison in both
directions between an ordinary optimizer and an option optimizer
now gives the first assertion. Reapply the argument at increased
slack for the repair.

Dropping the label constraints gives the lower comparison in
\eqref{m:uniform}. For the upper comparison for $V_i^-$ take the
ordinary minimizing prefix at cut $i$, apply the assigned displacement
and replace the next layer to reach the old height at $i+1$.
For $V_i^+$ use the ordinary minimizing prefix at $i+1$ and
\begin{equation}\label{m:continuation}
 |H_{i+1}(w+d)-H_{i+1}(w)|\le P_* Q_L\qquad(|w|\le2n^2).
\end{equation}
Repair the first layer of either optimal continuation as above,
using the motion bound for all these starting sites. At the last
cut the difference is $|\delta|d$.
\end{proof}

\begin{lemma}\label{m:strict}
With overwhelming probability for every layer $i$ and almost every
lag $b$, $D_i^*(b)\ne0$ implies that $i\ge1$, the cutoff $z=z_i(b)$
is finite with $|z|\le2n^2$, and
\begin{equation}\label{m:lag}
 \begin{split}
 |b-\Delta|&\le P_* Q_L,\\
 D_i^A(z)+H_i(z)&\le M_A+P_* Q_L,\\
 D_i^B(z+1)+H_i(z+1)&\le M_B+P_* Q_L .
 \end{split}
\end{equation}
The two ordinary optimizers through these sites have disjoint
paying prefixes through cut $i$.
\end{lemma}
\begin{proof}
Use a strict lag and take an optimizer in the cheaper comparison.
After dropping the lag it satisfies Lemma~\ref{m:optional}, by
\eqref{m:uniform}. Its height $y$ at cut $i$ before displacement
must satisfy
\begin{equation}\label{m:cut}
 |y-z_i(b)|\le P_* W_L.
\end{equation}
To see this, suppose first $V_i^+<V_i^-$. Its prefix to cut $i+1$
retains the same label through cut $i$ by optimality. If $y$ is
farther from the cutoff than the layer motion plus $2d+2$, all
paying sites of this layer translate down $d$ for the lower label
or stay fixed for the upper one, giving an equal candidate for
$V_i^-$, a contradiction. This covers infinite or clipped cutoffs too.

If $V_i^-<V_i^+$, let the layer run from $y-d\alpha_i(y)$ to $w$.
Far from the cutoff the piece can be mapped back at identical cost
to end at $w'=w+d\alpha_i(y)$. Hence $w'$ is reachable. If its
label equals that at $y$ we obtain a candidate no worse for $V_i^+$
by minimizing the prefix, impossible. Otherwise minimize the prefix
to $w'$ and continue ordinarily. Its lagged cost is at most
\[
 V_i^-(b)+H_{i+1}(w')-H_{i+1}(w)\le V(b)+P_*Q_L
\]
by \eqref{m:continuation}. The new height at $i$ has opposite label
to $y$ and differs by at most $P_* W_L$ by the two motion estimates,
giving \eqref{m:cut}.

It follows that $|z|\le2n^2$. At $i=0$ every actual start is at least
$n^{-a} W/2-1\gg P_* W_L$ from the midpoint cutoff, excluding this
case. Repair at $y$ and replace both adjacent layers to pass through
either $z$ or $z+1$. Their new relative displacements are bounded
by $P_* W_L$, so both replacements are feasible and cost at most
$P_* Q_L$ extra. In particular neither site is an artificial
label in a gap of the reachable set. Minimizing the lagged prefixes
gives
\[
 \max\{D_i^A(z)+H_i(z),D_i^B(z+1)+b+H_i(z+1)\}
 \le V(b)+P_* Q_L .
\]
These two quantities dominate $M_A$ and $M_B+b$ respectively,
proving \eqref{m:lag}. If the prefixes met, one could exchange
their remaining parts without changing the total lagged cost.
Strictly opposite labels would then force a strict increase,
a contradiction.
\end{proof}

Choose $B_0$ in $b_L=(\log n)^{B_0}Q_L$ large enough to dominate the
errors in \eqref{m:uniform} and \eqref{m:lag}, then use
Lemma~\ref{m:optional} with tolerance $4b_L$.

\subsection{Comparison on the whole strip}

At the primed tilt the price decomposition is exactly
\[
 f_J(y_0)+\delta y_0+A(\pi)-\delta y_m
   = f_J(y_0)+A'(\pi)+N(h(q)-h(p)).
\]
Take any nonempty finite set of starts in $[-W_N',W_N']$, arbitrary
prices of minimum zero, and free terminal in primed units. This
includes either class and their union after normalization by
\eqref{m:units} and \eqref{i:choice}.

\begin{corollary}\label{m:long}
For each $e>0$ there exists $h_e>0$ such that, except with
probability $C n^{-h_e}$, the paths of slack at most $n^{-e}Q_N'$
have height diameter at most $n^{-h_e}W_N'$ at each cut between
$N n^{-h_e}$ and $N-N n^{-h_e}$. Every pair shares a paying site
between $N/4$ and $N/3$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{l:whole} at $s_0=N$ to get terminal offset
and reduced cost bounds in primed units up to polylogarithms.
Apply Lemma~\ref{a:control} in those units for the same control on
all visits. Use Lemma~\ref{o:cylinder} with $D=\infty$, $H=n^{h_e}$
and $\Gamma h_e<\min(e,1/20)$, since $N/L\ge n^{1/20}$.
The indicated middle interval contains a sufficiently long
interval of whole layers.
\end{proof}

\subsection{Removing the ends}\label{m:ends}

Take $0<h_0<10^{-4}$ smaller than $h_e$ for $e=1/1000$ and choose
$\zeta,a$ as in \eqref{i:choice}, for instance $a=\zeta/200$.
With overwhelming probability
\begin{equation}\label{m:delta}
 |\Delta|\le P_* n^{a/2}Q.
\end{equation}
Indeed each class minimum, before the common correction, lies
between the smallest and largest $F_{N,q}$ on the combined starts.
Use \eqref{h:layer} and Proposition~\ref{sp:profiles} at $q$ on
this polynomial list of pairs.

Temporarily include all layer times, with zero cost comparison at
$i=0$ and height cells $|jd|\le n^3/2$. Lemmas~\ref{m:optional}
and~\ref{m:strict} exclude any loss due to this height restriction
with overwhelming probability. For each $\Lambda_o>0$ there are
two ordinary paths, one per class, of slack at most $b_L$ with
disjoint paying prefixes through cut $i$ and heights there within
$P_* W_L$ of $o$. For $X_o^{\rm abs}>0$ this follows by
\eqref{i:near} and the strict labels. For $Y_o=1$, the selected
paths agree at cut $i+1$. Their continuations agree from any common
site, so their prefixes through $i$ are disjoint. Use the layer
motion estimate for the two heights. Proposition~\ref{l:whole}
supplies the other encounter requirements wherever the time
margin is available. Fix $A_0$ in \eqref{o:scale} accordingly.

If $iL<n^{1-h_0/16}$ each such path has transverse displacement to
the cut at most
\[
 P_*W_{\max(L,iL)}\le C P_* n^{-h_0/80} W=o(n^{-a}W).
\]
This is incompatible with \eqref{h:spacing} and the two heights there.
For late times use the union of both classes. The paths in question
have slack at most $|\Delta|+b_L\le n^{-\zeta/40} Q_N'$
by \eqref{m:units} and \eqref{m:delta}. Thus the event $B_{\rm late}$
that some two paths of this latter tolerance do not share a paying
site between $N/4$ and $N/3$ has probability at most $C n^{-c_3}$
by Corollary~\ref{m:long}, with $c_3>0$. Off that event and the
overwhelming exceptions the selected optimizers coincide by a cut
before $N/2$, so exactly one retained $Y_o$ equals one. This gives
\eqref{i:sumY} since the test is bounded.

Positive mass at $iL\ge N/2$ implies $B_{\rm late}$ off the same
overwhelming exceptions. Choose $0<\epsilon_1<\min(c_3/4,1/100)$.
For $N-iL<n^{19/20+\epsilon_1}$ sum \eqref{i:det} over
$O(n^{\epsilon_1})$ layers and use the probability of $B_{\rm late}$.
For the rest use a list with
$19/20<1-\lambda_2<1-\lambda_1<19/20+\epsilon_1/2$ and
$\upsilon>0$ small enough that $R_*<n^{19/20+\epsilon_1}$.
Apply \eqref{o:rare} to $B_{\rm late}$ and use \eqref{i:det}
for the mass per location. The deterministic sum of all layer bounds
is polynomial, so exceptional samples of overwhelming rarity are
harmless. We have proved for some $c_4>0$
\begin{equation}\label{m:discard}
 \mathbb E\sum_{o\text{ outside the retained time range}}\Lambda_o
 \le C n^{-c_4}.
\end{equation}

\subsection{Bounds in the retained range}

In the rest of the proof take
\begin{equation}\label{m:radii}
 \lambda_1=h_0/8,\quad\lambda_2=h_0/4,\quad\upsilon=h_0/32,\qquad
 \mathcal D=\{r=2^j L:n^{1-h_0/4}\le r\le n^{1-h_0/8}\}.
\end{equation}
The margin $R_*=2n^{1-3h_0/32}$ is available on $\mathcal O$.
With separate prices $D_0^J,H_m$ in \eqref{e:value},
\eqref{o:total} and \eqref{i:det} yield
\begin{equation}\label{m:mass}
 \mathbb E\left(\sum_{o\in\mathcal O}\Lambda_o\right)^j
 \le C_{j,\epsilon} n^\epsilon
\end{equation}
for each integer $j\ge1$ and $\epsilon>0$. This includes \eqref{i:mass}.

\begin{proof}[Proof of \eqref{i:sumX}]
In \eqref{i:sum} use the polynomial moment bounds of
Proposition~\ref{i:tel} on overwhelming exceptions.
Equations \eqref{m:uniform}, \eqref{m:lag} and \eqref{m:delta}
show that all nonzero contributions satisfy the restrictions in
\eqref{i:X} and that $[\Delta-b_L,\Delta+b_L]$ is within the lag
integration. Discard the ends by \eqref{m:discard}. By the Lipschitz
bound the error in replacing $\phi((b-\delta d)/Q)$ by
$\phi(\Delta/Q)$ is at most
\[
 (b_L/Q+d/W)\,\mathbb E\sum_{o\in\mathcal O}X_o^{\rm abs}.
\]
This is a negative power by \eqref{m:mass} and \eqref{m:units}.
\end{proof}

A statement holds up to mass $\eta$ if
$\sum_{o\in\mathcal O}\mathbb E[\Lambda_o{\bf1}_{\{\text{failure at }o\}}]\le\eta$.

\begin{proposition}\label{m:good}
Fix $T_0,D_0,\tau$ as in Section~\ref{o:sec} and $\omega_0>0$.
There exist $\sigma,c_5>0$ such that, up to mass $C n^{-c_5}$,
at locations with positive mass the following hold.
\begin{enumerate}
\item The encounter requirements hold and at least a fraction
$1-\omega_0$ of \eqref{m:radii} pass the tests for \eqref{o:walks}.
\item Every optional path in \eqref{i:short}, for either class, has
height at cut $i$ within
\begin{equation}\label{m:close}
 n^{-h_0/2} W_r
\end{equation}
of the indicated height of $o$, for every $r\in\mathcal D$,
on both sides of any displacement there.
\end{enumerate}
\end{proposition}
\begin{proof}
For the first item use \eqref{o:many} and \eqref{i:det}.
Apply Corollary~\ref{m:long} separately to the classes with
$e=1/1000$. The cut range includes the retained times by
\eqref{i:choice}. The exceptional mass is a negative power by
Cauchy--Schwarz and \eqref{m:mass}. Repair each option using
Lemma~\ref{m:optional}. The resulting slack is at most
$P_* Q_L\le n^{-1/1000}Q_N'$. Compare its cut height to that of
the ordinary encounter witness of its class. By \eqref{h:tilts}
and \eqref{m:units},
\[
 W_N'/W_r\le C n^{\zeta+h_0/4},\qquad
 n^{-h_0}W_N'+P_* W_L+d\le n^{-h_0/2}W_r .
\]
This proves the second item.
\end{proof}

At any radius in \eqref{m:radii} with $Z_r\le Z$, in the coordinates
of \eqref{l:coords} the ordinary paths in \eqref{i:short} and the
repairs therefore obey
\begin{equation}\label{m:window}
 |y|\le n^{-h_0/2}+C_Z(2h+L/r)^\alpha
       \qquad (|u|\le h,\quad 0<h\le 1/16).
\end{equation}
Indeed apply Lemma~\ref{l:center} at their cut visits, using the
motion control of Proposition~\ref{l:whole} at large distances.
Their slacks are $o(Q_r)$ and both margins exceed $3rn^\upsilon$.
For optional paths add $P_* W_L/W_r=o(1)$ on the affected layer by
Lemma~\ref{m:optional}.
\section{Controlling cost along a curve}\label{v:sec}

This part uses Theorem~\ref{turn:conclusion} and the resulting spatial
bounds. We give the directed form of \cite[Section 29]{P}.
Consider an interval of duration $\alpha r$, $\alpha=1$ or $1/2$,
with $r$ from \eqref{m:radii}, starting at a cut. Relative to an
origin on the initial row use coordinates
\[
         a=l/r,\qquad y=P(l,j)/W_r,\qquad \mathcal A=A/Q_r.
\]
Take one or two functions $f_i$ on $[0,\alpha]$ bounded by $D\ge2$
in absolute value and Lipschitz constant, with $f_2-f_1\ge\delta_0$
if there are two, for fixed $0<\delta_0<1$.
Round their endpoint heights to form anchors. Fix $|b_i|\le D$,
$H\ge D+1$ and $0<\epsilon<\delta_0/20$.
Allow a fixed finite number of product fields with common variables
on $|y|\le D+1$, independent of all other variables.
Outside this strip the fields may be coupled.

\begin{proposition}\label{v:main}
Given a tolerance $\eta_0>0$, one can specify an input test of
probability at least $1-\eta_0$, a number $10H\le S\le C$ and
a list of at most $C$ random changes, without knowing the functions
or offsets. Changes increase rewards only in boxes in the common
region. Each output law has density at most $C$ relative to the
joint input law. On a passing input with conditional probability
at least $1/2$, for any allowed functions and offsets a member of
the list works in all fields simultaneously as follows.
\begin{enumerate}
\item Between the anchors of each curve there is a path staying
within $\epsilon$ of it with $\mathcal A\le-S+b_i+\epsilon$.
\item A path in this interval visiting any chosen box with
$\mathcal A\le-S+H$ starts by time $\epsilon$ and ends after
$\alpha-\epsilon$. For some one curve $i$ all its sites satisfy
$|y-f_i(a)|\le\epsilon$ and $\mathcal A\ge-S+b_i-\epsilon$.
\end{enumerate}
\end{proposition}

\begin{proof}
Put $Q=Q_r$, $W=W_r$. Divide into $K$ equal intervals for a large
fixed power of two, with $s=\alpha r/K$, $w=W_s$.
These divisions are cuts for all sufficiently large $n$.
We have $Q_s/Q\le CK^{-\rho}$ and $KQ_s/Q\ge\sqrt{\alpha K}$.
Let $P_K$ denote fixed large powers of $\log K$. All limits in
$K$ are uniform for sufficiently large $n$ depending on $K$.

On each short interval take lines of slope $\theta$ at transverse
spacing $\lfloor w\rfloor$ in the region of the curves.
Each candidate box uses the middle quarter with transverse radius
$D_1 w$ about such a line, for a fixed large $D_1$. Enlarge it by
two lattice units in time and transverse offset to define visits.
Changes are supported only on the original box's paying sites.
Thus a first arrival in the enlarged box from outside is unchanged.
The number of candidates per interval is $O_D(K)$ since $W/w\le2K$.
For each curve select the line nearest its midpoint height.
The curve moves at most $D W/K\le2Dw$ during the interval, so
all selected boxes lie in the respective disjoint tubes
$|y-f_i(a)|\le\delta_0/10$ at large $K$. Use anchors at each
division time by rounding the curve height.

Impose these original-field tests on all candidates.
Every initial anchor within $(2D+3)w$ of the candidate line can
reach every site in the enlarged box, and each such site can reach
every corresponding final anchor, at cost at most $P_K Q_s$
per connection within transverse distance $P_K w$ of the line.
Indeed the time separations are comparable to $s$, so the slopes
are interior. Apply Lemma~\ref{sp:window} to bound all costs
and Proposition~\ref{sp:walk} from the two endpoints, splitting
at the greatest offset, to bound the range. The same tests work
for sites inside layers. In addition, every subpath in $m$ successive
intervals with one endpoint in $|y|\le D+1$ satisfies
\begin{equation}\label{v:old}
 A\ge c|\Delta P|/Q_{ms}-P_K Q_{ms},\qquad 1\le m\le K .
\end{equation}
Cover the endpoint region by polynomially many boxes in $K$ in
units $ms,W_{ms}$ and apply Proposition~\ref{sp:walk}. These tests
are measurable on the interval, using the actual restricted
suprema. They hold with probability above $1-\eta_0/3$ by the
stretched exponential bounds and the polynomial lists. Enlarge
$P_K$ to be common. The connectors are in their curve tubes
since $P_K w/W\to0$.

For strength $i\in\{1,2\}$ condition a candidate box to contain
a crossing of its middle-quarter portion between rounded central
endpoints with $A\le-H_i Q_s$. Here $H_i\ge1$.
This event has probability at least $\exp(-C H_i^2)$:
divide that quarter into $J$ pieces for the first power of two
above $C_1 H_i^2$ and concatenate \eqref{e:trial}. A single
sufficiently large $D_1$ works. The saving is at least
$cJ Q_{s/(4J)}\ge c\sqrt J Q_s/2$. Condition monotonically by
the quantile procedure in Lemma~\ref{e:make}.
With that one change require every segment between enlarged
box sites in the same interval to have $A\ge-B_i Q_s$, even
if it leaves the box. Before conditioning this fails with
probability at most $C\exp(-cB_i)$ by Proposition~\ref{sp:walk}.
After conditioning the bound is $C\exp(C H_i^2-cB_i)$.
Choose $H_1$ growing faster than $P_K$, then $B_1\ge H_1$
to make this probability at most $K^{-20}$. Take $H_2=20 B_1$
and $B_2\ge H_2$ with the same guarantee. All are at most fixed
powers of $\log K$. Generate all candidate changes with separate
randomness. Require the conditional probability of joint success
to be at least $1/2$, losing $O_D(K^{-18})$ in the input test.
The finite list comprises choices of at most two disjoint boxes per
interval and their strengths. The density bound follows by product
conditioning, and summing these bounds also controls any measurable
choice from the list. The one-box segment bound is used inside a
single curve tube, where no other change in that interval acts.

For each tube track the minimum $U_j$ from the first anchor to
the anchor at the end of interval $j$, confined to the tube,
with $U_0=0$. It is common to the fields.
If the last strength is $i$ then
\begin{equation}\label{v:increment}
 -(B_i+C P_K)Q_s\le U_j-U_{j-1}\le-(H_i-2P_K)Q_s .
\end{equation}
For the upper bound concatenate the old connectors and the
conditioned crossing. For the lower, follow a minimizer from its
last visit to a box before interval $j$, in interval $h$, or
from its start with $h=0$. Its cost up to there is at least
$U_h-P_K Q_s$ by appending a connector. Separate out the portion
between first and last visits in interval $j$, if any, costing
at least $-B_i Q_s$. All remaining portions since the indicated
visit pay original rewards, by the protective margin, and cost
at least $-C P_K\sqrt{j-h+1}\,Q_s$ in total by \eqref{v:old}.
The upper bound at previous steps gives
$U_h\ge U_{j-1}+(j-1-h)H_1Q_s/2$, absorbing the square root.

Put $S=4B_1 K Q_s/Q$. For curve $i$ track target
$(-S+b_i)Q j/K$, choosing the weak strength if the previous
minimum was at most the previous target and the strong one
otherwise. The target saving per step lies between $3B_1 Q_s$
and $5B_1 Q_s$. By \eqref{v:increment} the error moves toward
zero with overshoot at most $C B_2 Q_s$. Thus the absolute
error stays below that bound.

For a competing path group consecutive box visits in a single
tube until the path leaves that tube. In a group from interval
$u$ through $v$ the cost between the first and last visits is at least
\[
 U_v-U_{u-1}-2P_K Q_s
 \ge (-S+b_i)Q(v-u+1)/K-C B_2 Q_s
\]
by completing at both ends. For each intervening portion, including
the two ends, let $m$ count missed intervals, allowing $m=-1$
between groups in the same interval. These counts plus the group
lengths sum to $K$. Such a portion fits inside
$\min(K,m+2)$ consecutive intervals, including at either end.
Add $4 B_1 m Q_s$ to the portion's cost.
The corrected cost is at least
$(4 B_1 m-P_K\sqrt{m+2})Q_s$ by \eqref{v:old}.
It exceeds any fixed multiple of $Q$ for $m+2\ge K^{3/4}$.
On shorter internal portions, switching tubes requires displacement
at least $\delta_0 W/2$ and leaving and returning requires motion
at least $\delta_0 W/20$. Split at the exit if necessary and
apply \eqref{v:old} with $l=\min(K,m+2)s$. The corrected cost is at least
$c\delta_0 W/Q_l-2P_K Q_l-4B_1 Q_s$, also larger than any fixed
multiple of $Q$ since $Q_l/Q\le C K^{-\rho/4}$.

Thus a path with a visit and cost at most $(-S+H)Q$ has one group.
Each additional group would cost more than its possible error
$D Q+C B_2 Q_s$, and the two end errors are $o(Q)$.
Both ends miss fewer than $K^{3/4}$ intervals.
Keeping the actual $b_i$ in the group bound gives total cost at
least $(-S+b_i-o(1))Q$.
If a gap between consecutive visits pays a changed reward, its
arrival and its predecessor are visits to the same enlarged box,
by the two-unit margin. The gap is then a single step and both
sites are within $O_D(w/W)$ of the curve. All other gaps pay only
original rewards, including the end gaps. For such a gap inside
the group, split the group at this gap and apply the same sum without imposing
an exit. The corrected cost of the gap is at most $C_{D,H} Q$.
This applies also to either end. Hence the gap has $m+2<K^{3/4}$
and cost at most $C'_{D,H}Q$. Applying \eqref{v:old} first to
the full gap and then on either side of any intermediate site
bounds its transverse motion by $C_{D,H}QQ_l+C P_K Q_l^2=o(W)$.
For an end gap the first application puts its remote endpoint in
$|y|\le D+1$. Curve variation is $O_D(K^{-1/4})$. These bounds
prove the second assertion for large $K$. The confined optimum
through all intervals must meet a box by \eqref{v:old} and the
size of $S$, so the second assertion and the final target error
give the first. Fix $K$ at this point. All list sizes and density
bounds are independent of $n$.
\end{proof}
\section{Matching the exterior arrays}\label{y:sec}

We now adapt \cite[Section 30]{P}. At a fixed pair of sites
$o,\bar o$ in the sum \eqref{i:exchange}, identify the two
neighborhoods by translation. Use coordinates \eqref{l:coords}
about the respective sites at a common $r$ from \eqref{m:radii}.
In this section divide primary costs and prices by $Q_r$.
Use the following rectangles and windows with dyadic $h<1/16$
and $b<1/4$:
\begin{equation}\label{y:regions}
 \mathcal C_r=(-1,1]\times[-D,D],\quad
 \mathcal H_r=(-h,h]\times[-D,D],\quad
 \mathcal W_\pm=\{\pm h\}\times[-b,b].
\end{equation}
The time intervals for weights are open on the left. Index the
primary and auxiliary rewards, and both incoming secondary edge
variables, by their arrival site. In assignment $(e,f)$ use the
data of sample $e$ outside $\mathcal C_r$ and of sample $f$ inside,
for $e,f=1,2$. Allow arbitrary replacement of the data in both
$\mathcal H_r$ before making these assignments, called a completion.

An assignment is confined if all options \eqref{i:short} relative
to its own minima meet both windows and stay in $|y|<D/2$ between
them. Matching means that on the early window each class arrival
array agrees up to an additive constant, and on the late window
the continuation array does likewise, including both lexicographic
coordinates. With confinement, matching and a common central
rectangle $\mathcal H_r$ with the same data,
Proposition~\ref{i:equal} identifies the two vectors
\begin{equation}\label{y:vector}
                      (X_o,X_o^{\rm abs},Y_o,\Lambda_o).
\end{equation}
The modified layer comparisons agree too since
$d/W_r=o(1)$ and the integer translation matches cutoffs.
The windows use attainable heights by the comparisons below.

\subsection{Tests and the desired change}

Use the interval tests
\begin{equation}\label{y:Z}
                     Z_I\le Z C(h_I,r)^\lambda
\end{equation}
on \eqref{l:shell} for both samples and all four assignments
with original data. Test also the layer immediately after the
central cut under each modification in Definition~\ref{i:options}.
An admissible completion passes these same tests on the intervals
in $|u|\le h$, using all heights there. All arguments use
almost sure uniqueness of ordinary lexicographic choices, including
under the fixed swaps and bounded density changes below.

In each original sample assume the option minima are at least
$M_J-o(1)$, the connections of Lemma~\ref{l:ends} are available,
and a path of priced slack at most one visiting $|y|\le1$
at a cut with $|u|\le1/16$ has heights, absolute subcosts
and motion constant in \eqref{l:coords} bounded by $D_1$
on $|u|\le8$, with motion modulus $(v+L/r)^\alpha$.
Here $D_1$ depends only on $Z$ and the fixed uniform data.
These follow on the interval tests up to overwhelming exceptions
by Lemmas~\ref{m:optional}, \ref{l:ends}, \ref{l:center}.
Use encounter witnesses $\pi_A,\pi_B$ as above
\eqref{o:walks}. In particular both have slack $o(1)$, pass
within $o(1)$ of height zero at the central cut and have disjoint
paying sites up to that cut. Assume also the following two tests
for each class, using paths in $|y|\le D_0$ throughout $|u|\le8$:
\begin{enumerate}
\item At slack at most $\xi\le1$ each two paths meet in every
interval of whole layers of length $1/16$ in $|u|\le4$.
\item At slack at most $\xi'\le1$ the central cut heights have
diameter at most $b/10$.
\end{enumerate}
Both are available from Proposition~\ref{m:good}.
The four intervals used for changes are
\begin{equation}\label{y:four}
                 (-2,-1],\quad(-1,-1/2],\quad(1/2,1],\quad(1,2].
\end{equation}

\begin{proposition}\label{y:main}
Given $Z$, choose $D_0,D$ sufficiently large, then for given $\xi$
choose $b$ small, and for given $\xi'$ choose $h$ sufficiently small.
For every $\eta>0$ there are further input tests on the four intervals
with failure probability at most $\eta$, and a random change of
bounded density confined to their primary weights in $|y|<D-1$.
On passing the stated hypotheses and tests, with conditional
probability at least a fixed $p_*>0$ the following hold for every
admissible completion. Each assignment is confined, its exterior
arrays match those of the original sample $f$, and for a common
deterministic $S_*$,
\begin{equation}\label{y:drop}
                   |M_J^{ef}-(M_J^e-S_*)|\le1 .
\end{equation}
The change uses only data on the four intervals and fresh randomness.
\end{proposition}

\begin{proof}
For either witness let $y_J(u)$ denote its height at a cut.
From its prefix price subtract $M_J-c_0$ to obtain $x_J(u)$,
and from its suffix price subtract $c_0$ to obtain $z_J(u)$,
where $c_0$ is the terminally priced suffix cost of $\pi_A$
from time zero. Thus $0\le x_J+z_J=o(1)$.
Also $z_B(0)=o(1)$ by exchanging the suffixes from $1/2$
onward and correcting the two heights at zero on $[0,1/2]$
by Proposition~\ref{l:compact}. The total change is $o(1)$ and
neither class can improve by more than its slack. Hence all
three arrays are bounded on $|u|\le3$ by $C_1=C_1(D_1)$.

At $u=-2,-1/2$ the two heights in order are separated by a fixed
$\delta_1>0$. A reversal of order or equality gives a meeting,
by monotone time and the initial order. Exchanging at that vertex
gives two paths of slack $o(1)$, but the new $A$ path is disjoint
from $\pi_A$ on $[-1/4,-1/8]$. Both are controlled by their
central visits, contradicting the first test. If the heights are
in order but too close, exchange the suffixes at $u+1/8$,
reconnecting over the intervening time by Proposition~\ref{l:compact}.
The total cost increase tends to zero with the separation and
$L/r$, giving the same contradiction.

Set $s_A=-1$, $s_B=1$. Prescribe straight lines and offsets in
the four intervals according to the following table. In each
incoming interval use both indices $J$, in the outgoing ones only
the displayed path. At shared cuts round consistently.
\[
\begin{array}{c|c|c|c}
 &\text{start height}&\text{end height}&\text{offset}\\ \hline
 1&y_J^e(-2)&s_J&-x_J^e(-2)\\
 2&s_J&y_J^f(-1/2)&x_J^f(-1/2)\\
 3&y_A^f(1/2)&0&z_A^f(1/2)\\
 4&0&y_A^e(2)&-z_A^e(2)
\end{array}
\]
Apply Proposition~\ref{v:main} in each interval, taking the
two environments sharing the selected sample there in the range
of the curves. The bound $D_c$ on the data is fixed by $C_1$,
and curve separation is at least $\min(\delta_1,1/2)$.
In each row choose the same saving $S_i$ for both samples,
using identical parameters and the construction of that proposition.
Write $S_*=\sum S_i$. The boxes and changes lie in $|y|<D-1$
when $D>D_c+5$. For each sample and row use a uniform choice
from the fixed finite list, with independent auxiliary randomness.
The probability that all needed prescriptions succeed is bounded
below by a fixed positive number on passing the input tests:
apply the simultaneous-data guarantee before choosing from the
lists. Costs on the shared part depend on just one sample in
each row, so the same choices work in all assignments. The
input tests and density bounds combine by finite unions and
products. The drawings of changes need no access to the holes.

Below $\omega$ denotes errors as small as desired by decreasing $h$
and the tolerance of the curve tests, then increasing $n$.
Use a common large threshold $H_*$ in those tests. For either class
there is a competitor of cost at most
$M_J^e-S_*+\omega$, or at most this plus $C b^\alpha$ if one
site in either window is prescribed. Use the witnesses of $e$
up to $-2$ and after $2$, the four prescribed crossings and a
central connection. The latter should cost at most
\[
          -x_J^f(-1/2)-z_A^f(1/2)+\omega+C b^\alpha .
\]
In sample $f$ use the indicated portions of $\pi_J^f$ to zero
and $\pi_A^f$ from zero. Omit $[-h,h]$ by \eqref{l:short}.
Move the two endpoints to the same offset up to rounding at the
windows by Proposition~\ref{l:compact}, and use the short central
connection in the completion. Without prescription use height
zero and omit the term in $b$. The ranges in these operations are
bounded independently of $D$ by Proposition~\ref{l:compact}.

Consider an option of cost at most $M_J^e-S_*+1$.
Mark visits in the enlarged boxes and in the central layers
$|u|\le1$, $|y|\le D+2$. If either side of a jump is marked,
include the other side, at distance $d/W_r=o(1)$. Mark both ends
of each changed step, allowing a one-site margin at the left
central cut. With no marks, the same option in the original
sample $e$ has the same price, contradicting its lower bound.
Its prefix up to the first mark and suffix after the last
mark, normalized as above for class $J$ in $e$, cost at least
$-C_D$ each. Indeed complete either piece in the original
sample via the corresponding witness at $3$ or $-3$.
Lemmas~\ref{l:ends} and Proposition~\ref{l:compact} supply
bounded-cost connections. Retain a modification already used,
completing its layer with the same modification if necessary.
An unused jump can be dropped, and endpoints meeting a jump
need adjustments of at most $d/W_r$. Options impose no labels.

In every visited row remove the portion from its first through
its last box visit. Each removed portion costs at least
$-S_i-D_c-1$. The at most five remaining pieces between the
first and last marks cost at least $-C_D$ apiece before the
changes by \eqref{l:short} and Proposition~\ref{l:compact}.
By the box margin the first arrival to each removed portion
has its cost in the completed assignment before forcing, even
when that cost differs from its value in $e$.
Thus every row must be visited and its removed
portion must cost at most $-S_i+H_*$ if $H_*$ is sufficiently
large in terms of $D$. Each follows a prescribed curve.
Now the outer prefix and suffix and the three intervening
bounds can be taken with constants depending on $D_c$ instead
of $D$, since all four segment endpoints are bounded in those
units. The upper budget then bounds all three intervening
costs above independently of $D,H_*,S_i$. Across $-1,1$ their
time spans tend to zero, their costs are at least $-\omega$ and
their motions at most $\omega$. Hence the two incoming indices
coincide, say $l$. The central piece $P_0$ has absolute heights,
subcosts and motion constant bounded by some $C_2$ independent
of $D,H_*,S_i$. Take $D>4C_2+10$.

The normalized outer prefix has cost at least
$x_l^e(-2)+(\xi/2)\mathbf1_{\{l\ne J\}}-\omega$.
In the old sample continue to the witness $\pi_l^e$ at $-3/2$
from the first mark, within $\omega$ of the old cost from the
$-2$ anchor. Finish its layer by Lemma~\ref{l:ends}, then use
motion and endpoint continuity over the remaining fixed time
and \eqref{l:short} on the omitted interval. If $l\ne J$, a
resulting slack below $\xi$ contradicts the first test on
$[-5/4,-1]$ since the continuation follows the opposite prefix
and has its controlled visit at zero. The outer suffix bound
$z_A^e(2)-\omega$ follows by attaching from $\pi_A^e$ at $3/2$.

Restore $P_0$ in the original $f$ between the $-1/2$ and $1/2$
anchors, at extra cost at most $\omega$. Trim its short end
pieces and adjust the endpoints by reconnecting at $-7/16,7/16$.
Outside the hole the remaining data agree by the height bound.
In the hole use an ordinary path from the original $-h$ height
to the same offset at $h$ within rounding, adjusting the next
piece to recover the old site at $1/8$. This costs at most
$\omega$ extra by \eqref{l:short}, motion and endpoint continuity.
It preserves the path in both bands
$[-3/8,-1/4]$, $[1/4,3/8]$, and puts the central height within
$\omega$ of both window heights of $P_0$.
Attach the exterior portions of $\pi_l^f,\pi_A^f$.
The resulting nonnegative slack $s_f$ is at most
$x_l^f(-1/2)+\mathcal A(P_0)+z_A^f(1/2)+\omega$.
All restored heights on $|u|\le8$ are bounded by a fixed $D_0$
by the witness estimates and Proposition~\ref{l:compact}.
Summing the four lower bounds with their prescribed offsets
cancels exactly the two outer prices, giving
\[
 \text{option price}-(M_J^e-S_*)\ge
                s_f+(\xi/2)\mathbf1_{\{l\ne J\}}-\omega .
\]
This proves \eqref{y:drop}. The slack $4b_L/Q_r=o(1)$ in the
definition of confinement thus forces $l=J$ and $s_f\le\xi'$.
The second test and the restored central visit give confinement.

For each prescribed early window site $w$, take the lexicographic
best prefix there and a best continuation. For $C b^\alpha$
small relative to $\xi$ the restored ordinary path in $f$ has
slack below $\xi$ and agrees with that prefix on the first band.
Every ordinary best path in $f$ constrained through another window
site $w'$ also has slack below $\xi$, by adjusting the witness from
the two interior anchors. Its height is controlled by the window
visit. The first test now provides a common vertex in the first
band. Interchange the pieces from there to the window in the
identical region. Their summed cost, including secondary costs,
is unchanged, hence
\[
       D_{ef}^J(w')+D_f^J(w)\le_{\rm lex}D_{ef}^J(w)+D_f^J(w').
\]
Reverse $w,w'$ for equality. For suffixes use class $A$ and the
second band. The time convention includes each arrival exactly
once in the splicing. This proves matching.

The bounds defining $D_1,C_1,D_c,C_2,D_0$ and the lower bound on
$D$ were independent of the small tolerances. Choose $D,D_0$ and
$H_*$ first, then the curve separation from $\xi$, then $b$
and finally $h$ and the curve tolerances using $\xi'$.
All comparisons used only the interval tests within a replaced
hole, so they apply simultaneously to admissible completions.
\end{proof}
\section{Exchange at a selected radius}\label{x:sec}

We finish the proof of the response estimate \eqref{R}.
The selection argument of \cite[Section 31]{P} is needed because
the radius cannot be chosen independently of the paths. In physical
units introduce the measure
\[
 \mathfrak m(F)=\sum_{o,\bar o}
   \mathbb E[\Lambda_o\bar\Lambda_{\bar o}F(o,\bar o,\text{fields})].
\]
Its mass is $O_\epsilon(n^\epsilon)$ for each $\epsilon>0$ by
\eqref{m:mass} and independence. For fixed centers the exchange
$\sigma_r$ swaps all data in the two $\mathcal C_r$ by translation.
These permutations commute, preserve the product law and square
to the identity. This includes both incoming edge variables of
each arrival, and the auxiliary data. Distinguish the change $T_r$
of Proposition~\ref{y:main}, which is only used for a probability
bound. Its output has density bounded by a constant $C_T$.

\subsection{Decisions insensitive to smaller exchanges}

For each $I$ of \eqref{l:shell} require \eqref{y:Z} in both samples
after every subset of swaps at radii in $\mathcal D$ at most $r$.
Denote this event by $E(I,r)$. On the central forward layer also
require the tests for every cutoff modification in each arrangement.
Take $h=2^{-j}$ for a fixed positive integer $j$, so the hole
boundaries are shell cuts for all large $n$.
Let $A_r$ be the intersection over intervals in $|u|\le h$ and
$B_r$ the intersection for the remaining intervals. Use whole
rows including heights outside the swapped rectangles.

For any fixed $\delta_*,P_0>0$ we can choose $Z$ independently
of $D$ so that simultaneously at all site pairs $E_r=A_r\cap B_r$
holds at all but a fraction $\delta_*$ of the radii with failure
probability $O(n^{-P_0})$. Indeed only radii at least $h_I$ can
act on $I$, so the number of arrangements there is at most
$C(1+r/h_I)$. The maximum of $C(h_I,r)^{-\lambda/2}Z_I$
over arrangements, samples and $r$ has a uniform stretched
exponential tail by a dyadic sum. These maxima are independent
between intervals. Apply the exponential moment argument in
Lemma~\ref{l:freq} with $\lambda/2$. For $h_I=L$ the required
threshold is already at least $n^{\lambda(1/20-h_0/4)}$, which
handles all polynomially many modifications by a union bound.

Let $J_r$ be the event that the four assignments are confined,
that those with equal second index match, and that at fixed first
index the two $\Delta$ values differ by at most $4Q_r$.
Write $\mathcal F_r$ for the data outside the two $\mathcal H_r$.
Define
\[
 G_r^0=\{\mathbb P(A_r\cap J_r^c\mid\mathcal F_r)=0\},
 \qquad G_r=A_r\cap G_r^0 .
\]
Use independent completion for this conditional probability.
All choices involve finite path comparisons and measurable tests.
The swap at $r$ permutes the second indices, preserves $A_r$
and maps the exterior sigma field to itself. Swaps at $l\le hr$
leave that exterior unchanged and preserve $A_r$.
Thus $G_r$ is invariant under all these permutations up to null
sets. On $G_r$ we have $J_r$ almost surely, and by
Proposition~\ref{i:equal} the swap exchanges the vectors
\eqref{y:vector} with their counterparts, preserving their product
weight. Consequently for a decreasing list with ratios larger
than $1/h$ the first successful swap defines a measure-preserving
involution, with no action if there is no success.

\subsection{Availability and preservation}

Take $\delta_*=1/200$, and $P_0$ large enough that a simultaneous
failure of probability $O(n^{-P_0})$ has mass $O(n^{-2})$ by
\eqref{i:det}. Choose $Z$ as above, then $D_0,D$ by
Proposition~\ref{y:main}. Use Proposition~\ref{m:good} with
$T_0=4$ and $\tau=1/16$ to get $\xi$, then choose $b$.
A second application at $\tau=b/10$ gives $\xi'$, then choose
$h$ and the change. All exceptional fractions in these applications
can be chosen less than $\delta_*/4$.

For a large fixed integer $B$ with $2^{1-B}<h$, let $P_r$ require
$E(I,s)$ at all $s\in\mathcal D$ with $s\ge2^B r$ for the
four intervals $I$ of \eqref{y:four} at $r$. These are individual
shells. At a fixed pair and radius, with probability as close to
one as desired by increasing $B$,
\[
 P_r\text{ holds},\qquad
 \mathbb P_T(P_r\text{ fails after }T_r)\le p_*/2 ,
\]
where the latter probability uses fresh randomness only. Indeed
failure implies one of the shell maxima above exceeds
$Z2^{B\lambda/2}$, and the post-change failure probability in mean
is at most $C_T$ times the original one. Both tests use just the
four intervals, since the changes use only those rows.

Let $K_r$ mean that $G_r^0$ and $P_r$ hold after the change
and that in each sample the exterior arrays after the change
match its own earlier arrays. The conditional chance of this event
over fresh randomness is exterior-measurable. Call a radius available
when
\[
 L_r= A_r\cap B_r\cap P_r\cap\{\mathbb P_T(K_r)\ge p_*/2\}
\]
occurs. Only $A_r$ in this expression depends on the holes.

Outside a set of mass $O(n^{-c_1})$ for some $c_1>0$,
the original assignments are confined whenever $E_r$ holds and
at least $0.9|\mathcal D|$ radii are available. To see this,
require the two encounter and proximity conclusions of
Proposition~\ref{m:good} for both samples, and the simultaneous
bounds used in Proposition~\ref{y:main}. Products of the discarded
masses with subpower total masses still cost a negative power.
Confinement follows from \eqref{m:window} with $h$ sufficiently
small. Impose also the frequency bound for $E_r$.
For the remaining tests on the four intervals split dyadic indices
by parity. Within either parity the row sets are disjoint, and
therefore independent for fixed centers. For marginal failure
probability $\eta$, more than a fraction $\delta_*$ of failures
has probability at most $2\cdot2^{|\mathcal D|}
\eta^{\delta_*|\mathcal D|/2}$. Choose $\eta$ small enough to
handle all site pairs with exponent $P_0$, first for the input
tests of the change and then for the two protection tests by
increasing $B$.

At every remaining radius $E_r$ includes the empty subset and
the single swap at $r$. Proposition~\ref{y:main} therefore gives
matching to the original exterior arrays, and $J_r$ for every
admissible completion, with probability at least $p_*$.
In particular it gives $G_r^0$ because completions satisfying
$A_r$ have the requisite tests in the hole. It suffices here
that the implication hold for almost every independent completion.
By Fubini, exceptional exteriors have measure zero and retain
measure zero under the bounded-density change. Requiring $P_r$
after the change loses at most $p_*/2$. This proves availability.

Denote the resulting typical set by $\mathcal U$. On
$\mathcal U\cap L_r$, with conditional probability at least $p_*/2$
the change produces $G_r$, preserves both original vectors individually,
and leaves $L_s,G_s$ unchanged for every $s\ge2^B r$.
Indeed use $K_r$. The current $A_r$ is untouched, so the new
assignments are confined by $J_r$ almost surely by bounded density.
For each original sample the old and new holes agree and its arrays
match, giving individual preservation. For a larger $s$ as indicated
the changed sites are inside its hole. The only earlier inner tests
that could change are true both before and after by $P_r$.
Thus even an earlier negative decision is preserved.

\subsection{Mass before the first success}

Take any decreasing list $r_1,\ldots,r_J$ with successive ratios
at least $2^B$. Let $j_*$ denote the first success, or $J+1$
if none. Put $a_j=\sum_{i<j}\mathbf1_{L_{r_i}}$ and $T=a_{j_*}$.
For $w>1$ preservation and bounded output density imply
\[
 \mathfrak m(\mathbf1_{\mathcal U}\mathbf1_{\{j_*>j\}}
                 \mathbf1_{L_{r_j}} w^{a_j})
 \le (2C_T/p_*)\mathfrak m(\mathbf1_{\{j_*=j\}} w^{a_j}).
\]
Apply the change at this fixed pair and radius before summing
over pairs. On success the mass weight and $a_j$ are unchanged.
Summation gives
\[
 \mathfrak m(w^T)\le\mathfrak m(1)
 +(w-1)(2C_T/p_*)\mathfrak m(w^T)
 + w^J\mathfrak m(\mathcal U^c).
\]
Choose $w$ close enough to one that the middle coefficient is
at most $1/2$ and $w^{|\mathcal D|}\le n^{c_1/2}$.
This gives a subpower bound uniformly over lists.

In decreasing order group the radii into successive blocks of size
$2B$, dropping an incomplete final block. Independently sample
one of the first $B$ entries of each, uniformly and independently
of the fields. Then $J\ge c_B\log n$ and the separation condition
holds. At each typical input the mean number of unavailable entries
is at most $0.1|\mathcal D|/B\le J/4$ for large $n$.
By the bounded differences inequality the chance that more than
half are unavailable is at most $Ce^{-cJ}$. In the other case
no success implies $T\ge J/2$. Hence the list-averaged mass
of no success is at most a negative power of $n$, using the
preceding moment bound with a sufficiently small subpower exponent.

Finally $X_o\bar Y_{\bar o}-Y_o\bar X_{\bar o}$ changes sign under
the first successful swap, and its absolute value is at most
$\Lambda_o\bar\Lambda_{\bar o}$. The test changes by at most
$4Q_r/Q\le C n^{-h_0/80}$ on success by \eqref{m:radii} and
Theorem~\ref{low:natural}. Average the original and swapped
integrands for each fixed list and pair. The absolute sum is
bounded by $C n^{-h_0/80}\mathfrak m(1)$ plus the mass of no
success. Average over the independent list. This yields
\eqref{i:exchange}, hence \eqref{R} by \eqref{i:coefficient}.
\section{Identification of the limit}\label{dl:section}

Theorem~\ref{turn:conclusion} supplies the displacement bound.
Section~\ref{x:sec} supplies \eqref{R}, so Proposition~\ref{j:BM}
gives a strictly positive locally H\"older continuous $g''$ and the
following comparison. All assertions are uniform on each fixed
interior compact interval of directions. In particular the direction
can vary deterministically with $n$.

For $n=k^{20}$ write $L=k^{19}$, $M=\lceil n^{1+\zeta}/L\rceil$
with $0<\zeta<1/100$, and take $N=mL$, $M\le m<2M$.
There are numbers $\sigma_n(\theta)$ bounded above and away
from zero and constants $\alpha,\beta,c>0$ such that, for
$|q-p|\le c n^{-1/3}$, $p=g'(\theta)$, one has
\begin{equation}\label{dl:input}
 \left|\mathbb E\min_i\{c_i+F_{N,q}(y_i)-F_{N,q}(0)\}
 -\mathbb E\min_i\{c_i+\sigma_n(\theta)W(y_i)\}\right|
 \le C_{j,R} n^{1/3-\beta}.
\end{equation}
Here $W$ is standard two-sided Brownian motion, the $c_i$ are
arbitrary real numbers, and the $j$ integer heights have magnitude
at most $Rn^{2/3}$ and mutual gaps at least $n^{2/3-\alpha}$.
The number $\sigma_n(\theta)$ must be common to all these $N,q$.

We apply the identification theorem \cite[Theorem B]{L}.
The argument below follows \cite[Sections 7--10]{L}, verifying the
hypotheses for the directed model. In particular the lattice law
in \cite[Theorem A]{L} is not being invoked. Now $Q_s\asymp s^{1/3}$
by the scale equation.

\subsection{Units and a long independent strip}

For integer $w\asymp n^{2/3}$, take the prices zero at $0,w$.
The increment is centered by translation invariance, so
\[
 \sqrt{\pi/(2w)}\,\mathbb E|F_{N,p}(w)-F_{N,p}(0)|
       =\sigma_n(\theta)+O(n^{-\beta}).
\]
For two twentieth powers with ratio in $[1,6/5]$, choose allowable
durations within $O(n^{19/20})$ by rounding $3n^{1+\zeta}/2$.
Changing duration by $D$ changes $F_{N,p}(i)-Nh(p)$ in first
mean by at most $C(1+D)^{1/3}\log^C n$. Indeed exact composition
bounds the difference between the smallest and largest centered
tilted costs of the extra strip over the $N+1$ possible junctions.
Use Proposition~\ref{sp:profiles} and integrate the union bound.
After division by $\sqrt w$ this is $O(n^{-1/60}\log^C n)$.
Chaining with successive ratios in $[21/20,6/5]$ except possibly
the last gives uniform convergence to a positive function $\sigma$
with error $O(n^{-\epsilon})$ for some $\epsilon>0$, by summing
the resulting geometric series. Take $w=[n^{2/3}]$ and $N=ML$.
The two-height approximant on the left is Lipschitz in $\theta$
with constant at most $C N/\sqrt w\le Cn$, by bounded curvature
and the bound $N$ on the displacement. Choosing the nearest
twentieth power to $|\theta-\theta'|^{-1/2}$ proves a local
H\"older bound on $\sigma$.

Put
\[
 a=\left(2\sigma^2/(g'')^2\right)^{1/3},\qquad b=g''a^2/2.
\]
Then $\sigma^2 a/b^2=2$. For arbitrary integer $n$ use the
nearest twentieth power in selecting $L,M$. For the allowed
durations and tilts in a slightly smaller window,
\[
 \frac{F_{N,q}(i+a n^{2/3}x)-F_{N,q}(i)}{b n^{1/3}}
 \ \Longrightarrow\ B(x)
\]
locally uniformly in distribution, with linear interpolation,
$B$ two-sided Brownian motion of variance parameter two and
$i$ any deterministic site. The spatial increment estimate gives
tightness and uniform integrability on compact sets. For finitely
many distinct positions including zero use \eqref{dl:input}.
For a subsequential limiting vector $V$ of nonzero positions this
identifies $\mathbb E\min(u,\min_i(V_i-c_i))$ for every $u,c_i$.
Its right derivative at zero gives $\mathbb P(V_i>c_i\ \forall i)$,
which determines the law. Uniformity permits an independent random
choice of allowed duration.

\subsection{Compactness and spatial restriction}

Use coordinates $(x,s)$ at lattice point $(l,j)$ given by
$s=l/n$ and $x=(j-\theta l)/(a n^{2/3})$. Write
\[
 K_n(x,s;y,t)=
 \frac{\ell_\theta(v-u)-T(u,v)}{b n^{1/3}}
\]
for the indicated sites $u,v$. On each compact subset of $s<t$
all neighboring grid pairs are feasible for sufficiently large $n$.
Interpolate first in space then in time. One can assign zero to
undefined grid entries for interpolation only. In suprema over
lattice paths infeasible pairs always have reward $-\infty$.

For $|x|,|y|\le R$, $|s|,|t|\le T_0$, $t-s\ge\delta>0$, each
fixed moment norm is bounded by $C(1+R)^2$ by the point estimate
and Taylor's formula. Moving one grid endpoint to $(x',s')$
changes the kernel in each such norm by at most
\[
 C(1+R)^C\big(|x'-x|^{1/2}+|s'-s|^{1/3}\big).
\]
Here are details of reachability in this comparison.
For a move $u\to u'$ take integer $l$ rounding up the maximum of
the time difference in lattice units, $|P(u'-u)|^{3/2}$ and one.
If the duration is at most $4l$ use the point moments directly.
Otherwise meet the old and new optimizers three $l$ steps from
the earlier start. The two durations to that row lie in $[2l,3l]$.
The slopes of the complete chords differ from $\theta$ by at most
$C R n^{-1/3}$. Thus Proposition~\ref{sp:profiles} at each actual
slope bounds the offsets from either start to either hit by
$C(R+Z)l^{2/3}$, with $Z$ of uniform stretched exponential tail.
When this bound is below $u_* l$, cross-connect the two starts
to the two hits. Lemma~\ref{sp:window} at scale $l$ and the
quadratic estimate bound the four absolute reduced costs by
$C(1+R+Z')^C l^{1/3}$, for another such variable $Z'$.
Use a common reference line through the earlier start.
On the exceptional event the starts may fail to reach both hits.
Instead use a deterministic meeting time of order
$(1+R+z)^C l$ in place of $3l$ at tail parameter $z\ge1$,
with exponent and constant large enough, and test the paths there.
The offset estimate, with $l$ replaced by the enlarged length,
now ensures reachability outside probability $C\exp(-c z^\omega)$.
If this time exceeds one quarter of the full duration the original
point bounds suffice at a polynomial cost in $R+z$.
This proves the moment assertion by integration. For moves of
the other end reverse both coordinates, adding the endpoint reward
correction. For a nontrivial grid move the correction has bounded
moment before scaling and is absorbed. Interpolation preserves the
estimate since changing one time row introduces at most one height
mesh of interpolation error.

Kolmogorov's criterion gives local tightness and, with moment order
larger than $24$, a local H\"older exponent $1/6$ in the limit.
On successive unit spatial intervals the moments of the seminorm
and supremum grow at most polynomially, by the same bound, so
summation gives the polynomial growth required in \cite[Section 2]{L}.
Every limit $K$ is stationary by approximating translations by lattice
translations. Collections on disjoint time intervals are independent
since consecutive strips use disjoint rows. For common boundary times
use the same rounding and then continuity.

For clarity, take a fixed scaled duration $t>0$.
For any integer $k\ge1$ and $n$ sufficiently large, apply
Proposition~\ref{sp:walk} at $m=\lfloor nt/k\rfloor$, parameter $k$.
Cover a starting window of dimensions $t,t^{2/3}$ with $O((1+k)^2)$
boxes. Except with probability $Ce^{-ck}$ every path from the
window of scaled duration at most $t$ has scaled reward at most
\begin{equation}\label{dl:linear}
 t^{1/3}\left(C k^{2/3}-c k^{1/3}|x-y|/t^{2/3}\right).
\end{equation}
This holds also into an end window. In a subsequential limit take
all $k\ge\lceil v^{3/2}\rceil$ simultaneously, first using finite
lists and rational endpoint pairs. Optimizing gives the bound
$Cvt^{1/3}-c'|x-y|^2/t$ with failure probability
$C\exp(-c v^{3/2})$. The lower tail on the diagonal for the
specified duration follows from Lemma~\ref{sp:window}. These give
both geometry estimates of the criterion. For fixed intermediate
time the exact grid supremum can be restricted to a compact spatial
interval with probability arbitrarily close to one by \eqref{dl:linear}
on both sides and a central trial. Thus the limit satisfies max-plus
composition. For simultaneous times pass first on rational triples,
then use the same window bounds on compact time intervals separated
from the diagonal to localize uniformly.

For the local dependence test take the finite list in that criterion,
$|x-y|\le \rho t^{2/3}$, $\rho\ge1$, over duration $t$.
Restrict to paths within $A\rho t^{2/3}$ of their starting
coordinate. These rewards are increasing functions of independent
site rewards with the indicated spatial locations. For large $n$
rounded straight paths are feasible. Over starts in any interval
of width $t^{2/3}$ the unrestricted rewards are at least
$-C_0\rho^2 t^{1/3}$ except with probability $C_j\rho^{-j}$ for
each fixed $j$, by Lemma~\ref{sp:window}. Split any escaping
path at an outside vertex. Use \eqref{dl:linear} at
$k=\lceil\rho^3\rceil$ from the initial window and into the
$O(1+\rho)$ terminal windows. Its reward is at most
$(C-c A)\rho^2 t^{1/3}$, excluding every escaping optimum for
large fixed $A$. On the finite list couple grid rewards to the
limiting kernel within the prescribed tolerance using convergence
in law and retain the conditional distribution of lattice variables.
This gives exactly the two approximation inequalities in
\cite[Section 2]{L}.

\subsection{The Brownian current and consequences}

For fixed $t>0$ take $r=jL$ nearest $nt$ and choose $N=mL$
uniformly over $M\le m<2M-j$, independently of the rewards.
For small fixed $d$ let $q=p-db/(an^{1/3})$, $j_0=[\theta r]$.
Attach a fresh continuation after row $r$, independent of the
whole field used for $K_n$. Write $F'$ for the continuation
profile and $F_{N+r,q}$ for the profile on the combined strip.
The latter has its usual law by independence of the paying rows.
At a start $i$ of coordinate $x$ define
\[
 V_n(x)=
 \frac{F_{N+r,q}(i)-F'_{N,q}(j_0)-r(g(\theta)-q\theta)}
      {bn^{1/3}}.
\]
By composition this is exactly the infimum over intermediate
coordinates $y$ at heights $k$ of
\[
 \frac{F'_{N,q}(k)-F'_{N,q}(j_0)}{bn^{1/3}}
       +d(y-x)-K_n(x,0;y,r/n).
\]
The tilted increments converge to $B$ independently of $K$.
Their absolute values are bounded by $Z(1+|y|)^{3/4}$ with
uniform moments of all orders by Proposition~\ref{sp:profiles}
on successive unit intervals and summation. In \eqref{dl:linear}
one can fix $m$ of order $nt/k_0$ for sufficiently large fixed
$k_0$ and let the parameter in Proposition~\ref{sp:walk} increase.
This gives a linear upper bound of slope less than $-|d|-2$
in absolute displacement with intercept having uniform moments
of all orders. The minima therefore localize and their values are
uniformly integrable, testing at $j_0$ for the upper bound.
Consequently $V_n$ converges on finite lists to
$\inf_y\{B(y)+dy-K(x,0;y,t)\}-dx$.
Its increments from zero have law $B$ by the longer-strip estimate.

Finally write $\mathbb E F_{s,q}(0)=s h(q)+O(s^{1/3})$.
On averaging the difference at lengths $N+r,N$ the middle terms
cancel, leaving an error $O((j/M)(ML)^{1/3})=o(n^{1/3})$.
Hence
\[
 \lim\mathbb E V_n(0)=
 \lim\frac{r(h(q)-g(\theta)+q\theta)}{bn^{1/3}}
 =-\frac{t d^2 b}{2a^2g''(\theta)}=-td^2/4.
\]
This uses $h'(p)=-\theta$, $h''(p)=-1/g''(\theta)$.
We have verified the two Brownian identities. By
\cite[Theorem B]{L}, $K$ is the directed landscape. Thus under
the stated inputs the entire sequence converges. Its one-point
law at $(0,0;0,1)$ is GUE Tracy--Widom by \cite{DOV}, and
the point moments give convergence of every moment.

\subsection{Initial profiles and paths}

Use the state space of \cite[(2), (6)]{DZ}. Let $f$ be upper
semicontinuous with values in $[-\infty,\infty)$, finite somewhere,
and $\limsup_{|x|\to\infty}f(x)/x^2\le0$. On the initial grid
let $f_n$ converge to $f$ in the sense of hypographs. Explicitly,
if $x_n\to x$ then $\limsup f_n(x_n)\le f(x)$, and each finite
value is recovered along some sequence of grid points tending
to $x$. Assume a common upper bound $C_\epsilon+\epsilon x^2$
for every $\epsilon>0$. One choice takes the supremum of $f$
on the closed mesh cell centered at each grid point.

At lattice destinations define $H_n(y,t)$ by maximizing
$f_n(x)+K_n(x,0;y,t)$ over feasible starts. On compact subsets
of $t>0$ this is finite eventually, since at least one bounded
start has an approximating finite value. Interpolate the result.
Jointly with the field, locally uniformly at positive times,
\[
 H_n(y,t)\Longrightarrow \sup_{x\in\mathbb R}
                   \{f(x)+\mathcal L(x,0;y,t)\}.
\]
Here $\mathcal L$ denotes the directed landscape and the right
side is the KPZ fixed point in its landscape coupling.
Indeed the proof of \eqref{dl:linear} works for all integers
$1\le k\le nT/2$ for a fixed duration bound $T$ over a compact
set of destinations, with finitely many end windows.
Sum the failure probabilities from an arbitrarily large fixed
$k_0$ upwards. Feasible pairs satisfy $|x-y|\le C_T n^{1/3}$.
For $|x-y|$ sufficiently large choose
$k=\lfloor c_T |x-y|^3\rfloor$ with a sufficiently small
positive $c_T$, so that $k$ lies in range and the negative
term dominates. This bounds $K_n$ above by $-c_T'|x-y|^2$
there. Use the common upper bound on $f_n$ and one recovering
start to localize uniformly. For the limit use the corresponding
geometry bound into end windows. Couple the fields to converge
locally uniformly. For each converging sequence of destinations,
subsequential limits of maximizing starts give the upper bound
by the hypograph condition, and recovering sequences give the
reverse bound. This proves local uniform convergence after
localization, including interpolation. The argument works for
finitely many profiles simultaneously and also for independent
random data coupled to satisfy the same conditions almost surely.

For deterministic limiting endpoint pairs,
every visit along a path within $o(n^{1/3})$ of optimality
has composition deficit $o(1)$ in scaled units. Offsets are
tight by \eqref{dl:linear} from both ends. Within scaled time
$\delta$ of either end their displacements from that end are
$O_{\mathbb P}(\delta^{1/3})$, by Proposition~\ref{sp:walk} at
$m=\lceil\delta n\rceil$ on the short piece and at $m=n$ on the
rest. On compact interior time intervals every subsequential visit
limit lies on the unique limiting geodesic by
\cite[Theorem 1.7 and Lemma 13.2]{DOV}, since zero deficit permits
concatenation there. The path visits every time row, so compactness
and continuity of the limiting geodesic give uniform convergence
in law after interpolation, jointly for finitely many endpoint pairs.

\subsection{Different directions in the same environment}

As in \cite[Section 10]{L}, consider finitely many sequences of
directions in a compact interior interval. In a group with reference
direction $\theta$ suppose $n^{1/3}(\theta'-\theta)/a_\theta\to c$
for each member $\theta'$. Between groups let the absolute scaled
differences tend to infinity. Each group uses a single copy
of $\mathcal L$, independently between groups. Its limiting field
for the member of parameter $c$ is
\[
 \mathcal L(x+cs,s;y+ct,t)+2c(y-x)+c^2(t-s).
\]
Indeed the change of chart sends a point of the second grid to
spatial coordinate $(a_{\theta'}/a_\theta)x+
n^{1/3}(\theta'-\theta)s/a_\theta$ on the first. The two scale
ratios tend to one, and Taylor expansion of the change in tangent
gives the displayed correction using $g''a^2/(2b)=1$.
For independence restrict first to finite lists with both times
strictly on the same side of zero for each crossing. By the tube
estimate used for local dependence the optimizing paths lie within
$C n^{2/3}$ of their own reference lines except for a probability
arbitrarily small with $C$ large. On the common rows these tubes
are disjoint between groups for large $n$. Restricted lists are
therefore independent across groups. Pass to the limit on countable
dense lists. Continuity supplies all crossings with an endpoint
at time zero, and composition through zero supplies all remaining
ones. This determines the joint law.
\section{The upper tail on all moderate scales}\label{md:sec}

For $\theta$ in a compact interval $I\subset(0,1)$ put
\[
 X_n(\theta)=\frac{-T(0,(n,[n\theta]))+n g(\theta)}
                         {b_\theta n^{1/3}} .
\]
Here $a_\theta,b_\theta$ are the space and height units in
Section~\ref{dl:section}. Thus $X_n$ differs from the value centered
by the tangent by $O(n^{-1/3})$. We retain the convention $T\le0$.

\begin{theorem}\label{md:tail}
For any $t=t_n\to\infty$ with $t=o(n^{2/3})$,
\[
 \lim_{n\to\infty}\sup_{\theta\in I}
 \left|t^{-3/2}\log\mathbb P\{X_n(\theta)>t\}+\tfrac43\right|=0.
\]
\end{theorem}

The proof needs uniform one-point convergence, the point bounds and
Proposition~\ref{sp:walk}. In particular we need no convergence rate
to estimate probabilities that are small even on a logarithmic scale.
The extra cost of summing over the possible places where a high path
crosses a row is controlled before sending the deviation to infinity.

\begin{proof}
Write $\chi$ for a GUE Tracy--Widom variable and
$\Lambda(\lambda)=\log\mathbb E\exp(\lambda\chi)$.
Theorem~1 of \cite{DVtail} at parameter two gives
\begin{equation}\label{md:TW}
 \log\mathbb P(\chi>z)\sim-\tfrac43 z^{3/2},
 \qquad \Lambda(\lambda)\sim\lambda^3/12
 \qquad(z,\lambda\to\infty).
\end{equation}
For the second estimate, bound the positive tail above and below
at rates $4/3\mp\epsilon$. The maximum of
$\lambda z-c z^{3/2}$ over $z\ge0$ is $4\lambda^3/(27c^2)$.
Test that point for the lower bound. For the upper bound use
tail integration, leaving a factor $\exp(-\epsilon z^{3/2})$
in the integral, then let $\epsilon$ decrease to zero.

For fixed $z>1$ take $k=\lfloor(t/z)^{3/2}\rfloor$,
$m=n/k$ and cut at the rows $[jm]$ for $0\le j\le k$.
Both $k,m$ tend to infinity. On each strip use centered reward
$-A=\ell_\theta-T$ in units $b_\theta m^{1/3}$, with the
endpoints indicated by the argument. These rewards compose by
maximization and use independent rows across the strips.
Joining the rounded points at height nearest to $\theta$ times
the row gives a particular chain. Requiring reward above $z+1$
in every strip suffices for $X_n>t$ since $t/k^{2/3}\to z$.
The individual probabilities have uniform lower limit at least
$\mathbb P(\chi>z+1)$ by Section~\ref{dl:section}, including the
bounded errors in heights and durations. Hence
\[
 \liminf_{n\to\infty}\inf_{\theta\in I}
 t^{-3/2}\log\mathbb P\{X_n(\theta)>t\}
 \ge z^{-3/2}\log\mathbb P(\chi>z+1).
\]

For the other direction, on each cut divide the offsets $P$
into bins $a_\theta m^{2/3}[i-1/2,i+1/2)$, $i\in\mathbb Z$.
Let $Y_{i,j}$ be the maximum centered reward in these units
in one strip between two prescribed bins, assigning $-\infty$
to an empty maximum. Let $M_m(d,\lambda)$ be the supremum of
$\mathbb E\exp(\lambda Y_{i,i+d})$ over starting bins, strip
locations, the at most two rounded lengths and $\theta\in I$.
For every fixed $\lambda>0$ and $\epsilon\in(0,1/4)$ we claim
\begin{equation}\label{md:sum}
 \limsup_{m\to\infty}\sum_{d\in\mathbb Z}M_m(d,\lambda)
 \le 2 e^{C_\epsilon\lambda+\Lambda((1+2\epsilon)^{1/3}\lambda)}
              \sum_{d\in\mathbb Z}e^{-\lambda d^2/(1+2\epsilon)} .
\end{equation}

First we give summable domination for each fixed $\lambda$.
Apply Proposition~\ref{sp:walk} with reference length
$\lfloor m/H\rfloor$, $H$ a fixed large integer.
Cover the starting bin by $O(H^{2/3})$ boxes. Since
$Q_s\asymp s^{1/3}$, outside probability $C H^{2/3}e^{-cv}$,
\[
 Y_{i,i+d}\le -c H^{1/3}|d|+C H^{2/3}+C H^{-1/3}v .
\]
Choose $H$ so that $2\lambda C H^{-1/3}<c$ for the tail
constant. Integration gives
$\mathbb E\exp(2\lambda Y_{i,i+d})\le C_\lambda e^{-c_\lambda|d|}$
for every $d$ and all sufficiently large $m$. This gives
summable domination at $\lambda$ by Cauchy--Schwarz, and uniform
integrability for each fixed $d$. The same argument
works for any fixed multiple of the duration and bounded endpoint
offsets in scaled units.

Fix $d$. Add independent strips of length $\lceil\epsilon m\rceil$
at both ends. Choose endpoints on the extended faces by following
the slope $\theta$ from the two bin centers and rounding.
Given maximizing sites for the original two bins, the two extra
connections are feasible for all large $m$. Their combined reward
is at least $-C_\epsilon$ with probability at least $1/2$
conditional on the original strip. Indeed each displacement differs
from the central one by at most $C m^{2/3}$, so use bounded curvature
and the uniform point estimate at its own slope.
Consequently the original exponential moment is bounded by
$2e^{C_\epsilon\lambda}$ times the exponential moment on the
extended point-to-point chord. This is a comparison of expectations
for a single strip. No independence of extended strips is used.
By the one-point law, the normalization
$g''(\theta)a_\theta^2/(2b_\theta)=1$, and uniform integrability,
the latter moment converges uniformly to
\[
 \exp\{\Lambda((1+2\epsilon)^{1/3}\lambda)
                       -\lambda d^2/(1+2\epsilon)\}.
\]
This proves \eqref{md:sum}.

The initial bin is fixed. Sum the exponential moment bound over
successive bin differences, even dropping the last endpoint
constraint. For each list the moments multiply by independence
of the original strips. Markov's inequality gives
\[
 \mathbb P(X_n>t)\le
 \exp\{-\lambda(t k^{1/3}-O(m^{-1/3}))\}
 \left(\sum_d M_m(d,\lambda)\right)^k .
\]
Take $\lambda=2\sqrt z$ and first send $n$ to infinity.
By \eqref{md:sum} and \eqref{md:TW}, sending $z$ to infinity
next gives upper limit at most $-2+2(1+2\epsilon)/3$
for the normalized logarithm. Let $\epsilon\downarrow0$.
The preceding lower bound has limit $-4/3$, as desired.
\end{proof}

\begin{corollary}\label{md:rate}
The directional rate of Section~\ref{ct:rate} satisfies
\[
 I_\theta(x)=(4/3+o(1))(x/b_\theta)^{3/2}\qquad(x\downarrow0)
\]
uniformly in rational $\theta\in I$.
\end{corollary}
\begin{proof}
For any sequence of such $\theta_j$ and positive $x_j\to0$ choose
$n_j$ a multiple of the respective denominator, large enough for
the error in the defining rate limit to be at most $x_j^2$ and
$n_j^{2/3}x_j\ge j$. Apply Theorem~\ref{md:tail} at
$t_j=n_j^{2/3}x_j/b_{\theta_j}$. The distribution has no atoms
by the independent final reward.
\end{proof}
\section{The largest fluctuations across directions}\label{pe:sec}

Use one common array of rewards for all lengths and directions.
Take any fixed nontrivial compact interval $I\subset(0,1)$.

\begin{theorem}\label{pe:result}
For each fixed $\theta\in(0,1)$, almost surely
\begin{equation}\label{pe:lil}
 \limsup_{n\to\infty}\frac{X_n(\theta)}{(\log\log n)^{2/3}}
                         =(3/4)^{2/3}.
\end{equation}
In contrast, put $x_*=4^{-2/3}$ and
\[
 E_x(I)=\left\{\theta\in I:
   \limsup_{n\to\infty}\frac{X_n(\theta)}{(\log n)^{2/3}}\ge x\right\}.
\]
Almost surely, simultaneously for all such $I$,
\begin{align}
 \lim_{n\to\infty}\sup_{\theta\in I}
             X_n(\theta)/(\log n)^{2/3}&=x_*,\label{pe:max}\\
 \dim_{\rm H} E_x(I)&=1-4x^{3/2}\qquad(0<x\le x_*) .\label{pe:spectrum}
\end{align}
The critical set $E_{x_*}(I)$ contains a dense $G_\delta$ subset
of $I$. For $x>x_*$ the set is empty.
\end{theorem}

\begin{proof}
Write $p(x)=4x^{3/2}/3$. We first bound a maximum over both
length and direction. Fix $0<\delta<1/8$, $H=N^{2/3}$, a slope
$\theta_0\in I$ and a sequence $v_N\to\infty$ with
$v_N=o(N^{2/3})$. Then
\begin{align}
 &\mathbb P\left\{\sup_{\substack{N\le n\le (1+\delta)N\\
                 \theta\in I,\ |\theta-\theta_0|\le N^{-1/3}}}
                         X_n(\theta)>x v_N\right\}\nonumber\\
 &\hspace{20mm}\le
 \exp\left[-\left(\frac{p(x)}{\sqrt{1+2\delta}}-o(1)\right)
                      v_N^{3/2}\right]\qquad(x>0).\label{pe:cover}
\end{align}
Use the first row of an exceedance and a witnessing terminal site,
breaking ties by least height. This is a stopping time, since at
each row the supremum on each rounding interval uses just one
random cost and deterministic functions. The reward centered by
the tangent at $\theta_0$, in units $b_{\theta_0}N^{1/3}$, is
at least $(x-o(1))v_N-O(1)$ there (since $n\ge N$ gives
$(n/N)^{1/3}\ge 1$, while the extra duration enters only at the
final fixed endpoint). Indeed the two centerings
differ by $O(N^{1/3}+1)$ by bounded curvature, and the ratio of
the two $b$'s tends uniformly to one. Append a crossing to the
central site of slope $\theta_0$ at row $[(1+2\delta)N]$.
Its duration is at least $\delta N-O(1)$ and its transverse
displacement at most $2H+2$. Conditional on the stopped rows,
its centered reward is at least $-C_\delta$ in the same units with
probability at least $1/2$, by the point bound and Taylor's formula.
The centered rewards add. Apply Theorem~\ref{md:tail} at the
fixed extended endpoint to obtain \eqref{pe:cover}.

Take $N=\lfloor(1+\delta)^j\rfloor$ using, if necessary, a slightly
smaller geometric ratio to cover every row. With
$v_N=(\log\log N)^{2/3}$ this proves the upper bound in
\eqref{pe:lil} by summation for $p(x)>\sqrt{1+2\delta}$, then
letting $\delta$ decrease to zero. For the reverse bound take
$0<x<x'<(3/4)^{2/3}$, and $\gamma>1$ with $\gamma p(x')<1$.
Put $n_j=\lfloor\exp(j^\gamma)\rfloor$. Between successive
rounded points on the ray, ask for centered reward at least
$b_\theta n_j^{1/3} x'(\log\log n_j)^{2/3}$. These events
are independent with probabilities $j^{-\gamma p(x')+o(1)}$
by Theorem~\ref{md:tail}, since $n_{j-1}/n_j\to0$ and rounding
changes the central slope by $O(1/(n_j-n_{j-1}))$. The centered
reward up to the earlier point is $o(n_j^{1/3})$ almost surely
by the uniform moment bounds and summability of
$(n_{j-1}/n_j)^{1/3}$. Concatenation and the second Borel--Cantelli
lemma give the lower bound after increasing $x$ to the threshold.

For directions take $v_N=(\log N)^{2/3}$ and cover $I$ by
$O(N^{1/3})$ intervals in \eqref{pe:cover}. The expected sum of
diameters to power $s\ge0$ of intervals with an exceedance is at most
\[
 C N^{(1-s)/3-p(x)/\sqrt{1+2\delta}+o(1)} .
\]
Use geometric $N$ as above. At $s=0$ this gives the upper bound in
\eqref{pe:max} by taking $x>x_*$ and $\delta$ sufficiently small.
For $0<x\le x_*$ use thresholds increasing to $x$ from below,
since equality at a limsup need not give an exceedance.
The Hausdorff covering bound gives the upper half of
\eqref{pe:spectrum}.

\emph{Many disjoint trials.}
Fix $0<x<x'<x_*$ and numbers
\[
 0<\alpha<1/3-p(x'),\qquad \beta>1/3.
\]
We show that almost surely, for every sufficiently large integer
$n$, every subinterval of $I$ of length $n^{-\alpha}$ contains
a closed interval of radius $n^{-\beta}$ on which
$X_n>x(\log n)^{2/3}$.

Let $s=\lfloor n/(\log n)^A\rfloor$ for a sufficiently large fixed
$A$. At the grid of directions spaced by
$n^{-1/3}(\log n)^{A+B+2}$ use the paths from height $[s\theta]$
to $[n\theta]$, on rows $s$ through $n$, within distance
$n^{2/3}(\log n)^B$ of the line of slope $\theta$ through zero.
The tubes are disjoint since their separation already exceeds
twice their radius at row $s$. For $B$ sufficiently large the
probability that the unconstrained optimizer leaves its tube is
$O(n^{-10})$ per direction, by the full-path bound in
Proposition~\ref{sp:profiles} at the actual chord slope.
The trials asking for centered reward above
$b_\theta n^{1/3} x'(\log n)^{2/3}$ in these tubes are independent,
with probabilities $n^{-p(x')+o(1)}$ uniformly by
Theorem~\ref{md:tail}. Here the duration is $n-s\sim n$ and
the actual slope differs from $\theta$ by $O(1/n)$.
Every interval of length $n^{-\alpha}/4$ contains
$n^{1/3-\alpha+o(1)}$ grid points. A deterministic mesh of such
intervals suffices, using one complete mesh interval in the middle
of each interval of length $n^{-\alpha}$. The probability of
any mesh interval without success is at most
\[
 C n^\alpha\exp(-n^{1/3-\alpha-p(x')+o(1)}),
\]
which is summable.

The initial connections from zero to row $s$ at all grid points
cost at most $O(s^{1/3}\log^2 n)=o(n^{1/3})$ above the tangent,
almost surely for all large $n$, by Proposition~\ref{up:sharp}
with $Q_s\asymp s^{1/3}$ and $A>6$. The probability estimates
for the initial pieces need no independence from one another.
To extend each successful value to the claimed neighborhood,
use the spatial moment estimate in Section~\ref{dl:section} with
reference slope the grid direction. A height change of at most
$n^{1-\beta}+2$ changes the tangent-centered reward in scaled
units by a variable of every fixed moment norm at most
\[
 C_j\left(n^{1/3-\beta}+2n^{-2/3}\right)^{1/2}.
\]
Take $j$ sufficiently large for a summable bound after a union
over $O(n^2)$ pairs. Thus all changes are at most one in scaled
units eventually. The change from the old tangent to the new
shape centering is $O(n^{2/3-2\beta}+n^{-1/3})$ by Taylor's
formula. Uniform continuity and positivity of $b_\theta$ and
$x'>x$ give the asserted intervals.

\emph{Dimension and the critical value.}
The interval assertion gives the matching lower bound in
\eqref{pe:max}. We include the dimension argument. Work on an
outcome with the interval assertion and fix $0<d<\alpha/\beta$.
Construct a nested set with generation lengths $r_j=2n_j^{-\beta}$
and spacings at least $R_j=n_j^{-\alpha}$, choosing $n_j$ as
large as necessary after the preceding generation. Inside each
parent of length $r_{j-1}$ use alternating intervals of length
$R_j$ to select at least $c r_{j-1}/R_j$ children, each with
the claimed high values at $n_j$. Start with $I$ and split mass
equally at each branching. By $R_j=o(r_j^d)$ we can arrange
that each child's mass is at most $C_I r_j^d$, since its mass is
at most $C R_j/r_{j-1}$ times that of its parent. For a test
interval of length $r_j\le r\le r_{j-1}$, at most two parents
and $C(1+r/R_j)$ children meet it. Below $R_j$ use the child
mass bound. Above $R_j$ its mass is at most
$C C_I r r_{j-1}^{d-1}\le C C_I r^d$. The resulting probability
on the intersection thus implies dimension at least $d$ by
summing over interval covers. Let $d,\alpha,\beta,x'$ approach
their respective endpoints to obtain $1-3p(x)$.

Use countably many rational parameters and compact intervals with
rational endpoints throughout, then use monotonicity and inner
and outer intervals. Finally for each rational $0<x<x_*$ and
each integer cutoff, the union of the interiors of high intervals
after that cutoff is open and dense in $I$. Intersecting these
open dense sets proves the critical assertion by Baire's theorem.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and/or steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.


\begin{thebibliography}{99}
\bibitem{GH} S.~Ganguly and M.~Hegde,
\emph{Optimal tail exponents in general last passage percolation
via bootstrapping \& geodesic geometry}.
\href{https://arxiv.org/abs/2007.03594v2}{arXiv:2007.03594v2}.
\bibitem{BBBK} J.~Baslingker, R.~Basu, S.~Bhattacharjee and
M.~Krishnapur, \emph{Optimal tail estimates in $\beta$-ensembles
and applications to last passage percolation}.
\href{https://arxiv.org/abs/2405.12215v1}{arXiv:2405.12215v1}.
\bibitem{GL} AI-generated text, unverified.
\emph{The directed landscape for last-passage percolation with general vertex weights}.
Produced with AI agents run by A.~Bou-Rabee, Z.~Yang and L.~Zhang.
\href{https://github.com/nitromannitol/KPZ-universality/blob/03678af5ccfd8534f85d65e880a67eff2eee708a/lpp-general/paper.pdf}{Version of 18 December 2026}.
\bibitem{KZ} \emph{Strong KPZ universality for directed polymers
and last-passage percolation}. Investigation directed by
H.-G.~Kwak and Y.~Zong.
\href{https://github.com/hyunggilkwak581-ship-it/Strong-KPZ-Universality/blob/688a83ddcdcfef58000adbeb1171a5b23d041332/Polymer_DLPP.pdf}{Version of 19 December 2026}.
\bibitem{DZ} D.~Dauvergne and L.~Zhang,
\emph{Characterization of the directed landscape from the KPZ fixed point}.
\href{https://arxiv.org/abs/2412.13032v3}{arXiv:2412.13032v3}.
\bibitem{DVtail} L.~Dumaz and B.~Vir\'ag,
\emph{The right tail exponent of the Tracy--Widom-$\beta$ distribution}.
\href{https://arxiv.org/abs/1102.4818v1}{arXiv:1102.4818v1}.
\bibitem{DOV} D. Dauvergne, J. Ortmann and B. Vir\'ag,
\emph{The directed landscape}, Acta Math. 229 (2022), 201--285.
\bibitem{P} S. Armstrong's planar first-passage project,
\emph{Fluctuations and curvature in planar first-passage percolation},
\href{https://github.com/scottnarmstrong/FPP-fluctuations/blob/963cdb40fa18cdf38e3c0b30d5dfa6d30d15770d/paper/planar/planar.pdf}{research draft}, 2026.
\bibitem{L} S. Armstrong's planar first-passage project,
\emph{From planar first-passage percolation to the directed landscape},
\href{https://github.com/scottnarmstrong/FPP-fluctuations/blob/963cdb40fa18cdf38e3c0b30d5dfa6d30d15770d/paper/landscape/landscape.pdf}{research draft}, 2026.
\bibitem{JRS} C. Janjigian, F. Rassoul-Agha and T. Sepp\"al\"ainen,
\emph{Differentiability of the shape function in the planar corner growth model},
\href{https://arxiv.org/abs/2611.33433v1}{arXiv:2611.33433v1}, 2026.
\bibitem{KMT} J. Koml\'os, P. Major and G. Tusn\'ady,
\emph{An approximation of partial sums of independent RV's, and the sample DF. II},
Z. Wahrscheinlichkeitstheorie verw. Gebiete 34 (1976), 33--58.
\bibitem{Rost} H. Rost,
\emph{Non-equilibrium behaviour of a many particle process.
Density profile and local equilibria}, Z. Wahrscheinlichkeitstheorie verw. Gebiete 58 (1981), 41--53.
\end{thebibliography}
\end{document}